\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=27mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0.08,0.21,0.42}
\definecolor{linkred}{rgb}{0.46,0.09,0.09}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Non-vanishing and low-lying zeros of standard L-functions at arbitrary level},
  pdfauthor={Yueke Hu and Xin Wang}]{hyperref}

\numberwithin{equation}{section}
\numberwithin{table}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\sD}{\mathscr{D}}
\newcommand{\sS}{\mathscr{S}}
\newcommand{\fL}{\mathfrak{L}}
\newcommand{\fM}{\mathfrak{M}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\SU}{\mathrm{SU}}
\newcommand{\UU}{\mathrm{U}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\cont}{\mathrm{cont}}
\newcommand{\absm}{\mathrm{abs}}
\newcommand{\Pl}{\mathrm{Pl}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\sph}{\mathrm{sph}}
\newcommand{\Wh}{\mathrm{Wh}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\add}{\mathrm{add}}
\newcommand{\unit}{\mathrm{unit}}
\newcommand{\glob}{\mathrm{glob}}
\newcommand{\pr}{\mathrm{pr}}

\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\htop}{ht}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\renewcommand{\Re}{\Rea}
\renewcommand{\Im}{\Ima}

\newcommand{\gr}{\Gamma_{\R}}

\allowdisplaybreaks[1]

\begin{document}

\title[Non-vanishing and low-lying zeros at arbitrary level]{Non-vanishing and low-lying zeros of\\ standard $L$-functions at arbitrary level}

\author{Yueke Hu}
\address{Yau Mathematical Sciences Center, Tsinghua University, Beijing 100084, China}
\email{yhumath@tsinghua.edu.cn}

\author{Xin Wang}
\address{Yau Mathematical Sciences Center, Tsinghua University, Beijing 100084, China}
\email{wang\_xin@tsinghua.edu.cn}

\date{}

\begin{abstract}
Fix $m\ge 4$. For cuspidal automorphic representations $\Pi$ of $\PGL_m(\A_{\Q})$ that are spherical at infinity and have finite conductor $Q$, we prove unconditionally that $L(1/2,\Pi)\neq 0$ for a Whittaker-weighted proportion of at least $1/2-o(1)$ as $Q\to\infty$ through arbitrary positive integers. We construct local test functions that act as the identity on the local newvector and reduce the contribution of oldforms uniformly in the conductor exponent, and bound the continuous spectrum via the Kuznetsov formula in lower rank with prescribed central character. Assuming the generalized Riemann hypothesis for standard $L$-functions of unitary cuspidal representations of $\GL_d(\A_{\Q})$ spherical at infinity ($1\le d\le m$), we obtain the one-level density predicted by unitary symmetry for real even Schwartz functions with Fourier support in $(-m,m)$, yielding a weighted non-vanishing proportion of at least $1-1/m-o(1)$.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

We study the central values and low-lying zeros of standard $L$-functions in the family of cuspidal automorphic representations of $\PGL_m$ over $\Q$ having exact finite conductor $Q$, with no restriction on the prime factorization of $Q$ or on the local ramification types, and with no further average over $Q$.

Two obstacles arise when applying the Kuznetsov trace formula to this family. At a prime power $p^e\Vert Q$, the usual level projector retains all oldforms coming from smaller conductors, whose relative contribution need not be small when $p$ is fixed and $e$ is large. Moreover, the Whittaker coefficients of Eisenstein series introduce reciprocals of Rankin--Selberg $L$-values on the line $\Re s=1$. We resolve the first difficulty by constructing local test functions that act as the identity on the local newvector and act as strict contractions on the space of oldforms, uniformly in $e$ for fixed $p$, and we handle the continuous spectrum via the Kuznetsov formula in lower rank with prescribed central character. Both inputs are unconditional; we use them in the moment evaluation and again in the proof of the one-level density.

\subsection{Main results}\label{subsec:main-results}

Let $\A=\A_{\Q}$ and $G=\PGL_m$ with $m\ge 4$ fixed. Let $N$ be the standard upper-triangular unipotent subgroup of $G$ and $K_\infty=\PO(m)$. Write $[G]=G(\Q)\backslash G(\A)$ and $[N]=N(\Q)\backslash N(\A)$. Let $\psi=\prod_v\psi_v$ be the standard additive character of $\Q\backslash\A$ with $\psi_\infty(x)=e(x)=e^{2\pi ix}$, and let $\psi$ also denote the character of $N(\A)$ trivial on $N(\Q)$ given by
\[
  \psi(u)=\psi\!\left(\sum_{j=1}^{m-1}u_{j,j+1}\right), \qquad u=(u_{jk})\in N(\A).
\]
For an automorphic form $\varphi$ on $[G]$, its global Whittaker function is defined by
\begin{equation}\label{eq:global-whittaker}
  W_\varphi(y)=\int_{[N]}\varphi(uy)\ov{\psi(u)}\dd u, \qquad y\in G(\A).
\end{equation}

For each integer $Q\ge 1$, let $\cF_m(Q)$ denote the set of irreducible unitary cuspidal automorphic representations $\Pi=\bigotimes'_v\Pi_v$ of $\GL_m(\A)$ with trivial central character, $\Pi_\infty$ spherical, and exact finite conductor $C(\Pi)=Q$ (Definition~\ref{def:conductor-newform}). We regard them as representations of $G(\A)$. In each $\Pi\in\cF_m(Q)$ choose an $L^2([G])$-unit vector $\varphi_\Pi$ on the line spanned by the tensor product of the local newvectors at all finite places and the spherical vector at infinity. Write $L(s,\Pi)$ for the finite standard $L$-function of $\Pi$, normalized so that the functional equation relates $s$ to $1-s$.

Fix $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$, set $g^*(x)=\ov{g(x^{-1})}$, and assume that
\begin{equation}\label{eq:Bg-pos}
  \cB(g)=\int_{N(\R)}(g*g^*)(u)\ov{\psi_\infty(u)}\dd u > 0.
\end{equation}
Denote right translation on $L^2([G])$ by $R$ and the spherical transform of $g$ by $\cS g$ (Section~\ref{subsec:arch-sph}). With $\nu_\Pi$ denoting the archimedean $L$-function parameters of $\Pi_\infty$, we attach to each $\Pi\in\cF_m(Q)$ the nonnegative Whittaker weight
\begin{equation}\label{eq:harmonic-weight}
  \omega_g(\Pi)=|W_{R_\infty(g)\varphi_\Pi}(1)|^2 = |\cS g(\nu_\Pi)|^2\,|W_{\varphi_\Pi}(1)|^2,
\end{equation}
which is independent of the choice of phase of $\varphi_\Pi$.

\begin{theorem}\label{thm:main}
Let $m\ge 4$ be fixed, and let $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ satisfy~\eqref{eq:Bg-pos}. As $Q\to\infty$ through arbitrary positive integers,
\begin{equation}\label{eq:main-bound}
  \sum_{\substack{\Pi\in\cF_m(Q)\\ L(1/2,\Pi)\neq 0}} \omega_g(\Pi)
  \;\ge\; \left(\frac{1}{2}-o(1)\right)\sum_{\Pi\in\cF_m(Q)} \omega_g(\Pi).
\end{equation}
\end{theorem}

\begin{remark}\label{rem:main}
\textup{(i)} The substitution $u\mapsto u^{-1}$ and $(g*g^*)^*=g*g^*$ show that $\cB(g)\in\R$. Since $N(\R)\cap K_\infty=\{1\}$, taking $g$ nonnegative, nonzero, and supported sufficiently close to $K_\infty$ ensures that $g*g^*\ge 0$, $(g*g^*)(1)>0$, and $\Re\psi_\infty>0$ on $N(\R)\cap\supp(g*g^*)$, giving~\eqref{eq:Bg-pos}.

\smallskip
\textup{(ii)} By Corollary~\ref{cor:mass},
\[
  \sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi) = \cB(g)D_m(Q) + o(I_m(Q)), \qquad
  D_m(Q) \asymp_m I_m(Q) = Q^{m-1}\prod_{p\mid Q}\frac{1-p^{-m}}{1-p^{-1}},
\]
where the product $D_m(Q)$ is defined in Section~\ref{subsec:pos-approx}. The weight~\eqref{eq:harmonic-weight} retains the local factors $\beta_e(\Pi_p)$ at $p^e\Vert Q$. At each $p^e\Vert Q$, no further condition is imposed on $\Pi_p$ beyond $c(\Pi_p)=e$ and triviality of the central character, and no condition is imposed on root numbers.
\end{remark}

For $Q$ sufficiently large and any function $Y$ integrable with respect to~\eqref{eq:harmonic-weight}, we write
\begin{equation}\label{eq:expectation}
  \E_{Q,g}[Y] = \frac{\displaystyle\sum_{\Pi\in\cF_m(Q)} \omega_g(\Pi)Y(\Pi)}{\displaystyle\sum_{\Pi\in\cF_m(Q)} \omega_g(\Pi)}.
\end{equation}
The denominator is positive for large $Q$ by Remark~\ref{rem:main}(ii).

Suppose that GRH holds for $L(s,\Pi)$. Write its nontrivial zeros as $\rho_\Pi=1/2+i\gamma_\Pi$ with $\gamma_\Pi\in\R$, counted with multiplicity. For $Q\ge 2$ and a continuous function $\phi$ of rapid decay on $\R$, set
\begin{equation}\label{eq:zero-stat}
  \cZ_\Pi(\phi) = \sum_{\gamma_\Pi}\phi\!\left(\frac{\gamma_\Pi\log Q}{2\pi}\right), \qquad
  \wh\phi(u) = \int_{\R}\phi(x)e(-ux)\dd x.
\end{equation}
If $\wh\phi\in C_c^\infty(\R)$, Fourier inversion gives an entire extension of $\phi$; in this case~\eqref{eq:zero-stat} may be used without assuming GRH, with $\gamma_\Pi=(\rho_\Pi-1/2)/i$.

\begin{theorem}\label{thm:density}
Let $m$ and $g$ be as in Theorem~\ref{thm:main}. For each $1\le d\le m$, assume GRH for the standard $L$-functions of unitary cuspidal automorphic representations of $\GL_d(\A)$ with spherical archimedean component and arbitrary unitary central character. Then for every real even Schwartz function $\phi\in\sS(\R)$ with $\supp\wh\phi\subset(-m,m)$,
\begin{equation}\label{eq:one-level}
  \lim_{Q\to\infty}\E_{Q,g}[\cZ_\Pi(\phi)] = \wh\phi(0).
\end{equation}
\end{theorem}

For this range of Fourier support,~\eqref{eq:one-level} agrees with the prediction for a family of unitary symmetry type. Choosing nonnegative test functions whose Fourier transforms are supported in $(-m,m)$ yields the following consequences.

\begin{corollary}\label{cor:order}
Under the hypotheses of Theorem~\ref{thm:density},
\begin{equation}\label{eq:avg-order}
  \limsup_{Q\to\infty}\E_{Q,g}\!\left[\ord_{s=1/2} L(s,\Pi)\right] \le \frac{1}{m}.
\end{equation}
\end{corollary}

\begin{corollary}\label{cor:grh-nonvanishing}
Under the hypotheses of Theorem~\ref{thm:density},
\begin{equation}\label{eq:grh-nonvan}
  \sum_{\substack{\Pi\in\cF_m(Q)\\ L(1/2,\Pi)\neq 0}} \omega_g(\Pi)
  \;\ge\; \left(1-\frac{1}{m}-o(1)\right)\sum_{\Pi\in\cF_m(Q)} \omega_g(\Pi).
\end{equation}
\end{corollary}

A noteworthy feature of Corollary~\ref{cor:grh-nonvanishing} is that the lower bound for the weighted proportion of non-vanishing central values improves with the rank. Although the number of Bruhat cells grows with $m$, a single support argument (Theorem~\ref{thm:trace}) excludes all non-identity double cosets in the Kuznetsov formula for the prime powers $p^j\le Q^\sigma$ occurring in the explicit formula, for any fixed $\sigma<m$. Since we normalize the zeros by $\log Q$ in every rank, this gives the range $(-m,m)$ for the Fourier support and hence, under GRH, the lower bound $1-1/m$. By contrast, the mollified mean square in Theorem~\ref{thm:main} also requires the range $ad=o(Q^2)$, whose exponent is independent of $m$, leaving the unconditional lower bound at $1/2$ for every $m\ge 4$.

\begin{remark}\label{rem:barrier}
\textup{(i)} The lower degrees $d<m$ enter through the inducing data of the continuous spectrum. The results announced in~\cite{Anon,OAI} cover the form of GRH used in Theorem~\ref{thm:density}.

\smallskip
\textup{(ii)} The constant $1/m$ in~\eqref{eq:avg-order} is optimal for the argument using only~\eqref{eq:one-level} and nonnegative test functions whose Fourier transforms are supported in $(-m,m)$. Indeed, by Poisson summation the measure $m^{-1}\sum_{k\in\Z}\delta_{k/m}$ integrates to $\wh\phi(0)$ against every such $\phi$ while assigning mass $1/m$ to the origin. Any improvement by this argument would require a larger Fourier support.
\end{remark}

\subsection{Motivation and earlier work}\label{subsec:context}

The present work grew out of a question concerning the proportion of non-vanishing central values in the families of Rankin--Selberg $L$-functions associated with $\UU_{n+1}\times\UU_n$ studied by Hu and Nelson~\cite{HN23}. In the analogous problem for general linear groups (see also~\cite{HN25} for subconvexity in the level aspect), taking an Eisenstein series induced from characters of the diagonal torus on the smaller group leads, by multiplicativity, to a product of standard $L$-functions of twists of $\Pi$. In separate unpublished work, we study this problem in the depth aspect for thin families of cuspidal representations of $\GL_m$ with a prescribed supercuspidal component at a fixed prime, showing that the harmonic proportion of nonzero central values is at least $1/2$ for $m\ge 4$ and at least $4/9$ for $m=3$.

In the present paper we restrict to $m\ge 4$ and consider the full family of arbitrary exact finite conductor $Q$, imposing no restriction on the prime factorization of $Q$ or on the local ramification types. Because no local supercuspidal condition is imposed, we must bound the contribution of the continuous spectrum and distinguish newforms of conductor $Q$ from oldforms of smaller conductor. For earlier results on central non-vanishing in the level or spectral aspect, see~\cite{Duk,IS,WXW} for $m=2$ (compare also~\cite{MV} for Dirichlet characters),~\cite{HLX,WW} for $m=3$, and~\cite{Tsu} for simultaneous non-vanishing in general rank.

For the level aspect of the Kuznetsov formula we refer to Blomer, Buttcane, and Maga~\cite{BBM} and Blomer~\cite{Blo}. Hu~\cite{Hu18} studied the choice of local vectors in the depth aspect, and~\cite{Hu24} constructed refined Petersson and Kuznetsov trace formulae with prescribed local ramifications. Here we impose no local restriction beyond $c(\Pi_p)=v_p(Q)$ at each prime $p\mid Q$; we fix a compactly supported test function at infinity and give a necessary condition for a non-identity Bruhat cell to contribute. For low-lying zeros, see~\cite{GK} for $m=3$, Jana~\cite{Jan} for families ordered by the archimedean conductor in general rank, and Shin and Templier~\cite{ST} for families on reductive groups. In Theorem~\ref{thm:density}, it is the finite conductor $Q$ that tends to infinity while the archimedean test function remains fixed.

\subsection{Outline of the proofs}\label{subsec:outline}

Both main theorems rest on the exact orthogonality relation~\eqref{eq:trace} in two ranges. In Section~\ref{sec:trace} we insert two spherical Hecke operators away from a finite set of primes $S$ into the Kuznetsov formula, represented at each $p\notin S$ by homogeneous symmetric polynomials in the Satake parameters of degrees $v_p(a)$ and $v_p(d)$, respectively. If a double coset $N(\Q)twN(\Q)$ with $w\neq 1$ contributes, inspecting the last row of a matrix and its inverse forces
\[
  \frac{Q}{D}\ll a^{1/m}d^{1-1/m}, \qquad \frac{Q}{D}\ll d^{1/m}a^{1-1/m},
\]
where $D$ bounds the denominators introduced at the finitely many modified primes in $S$. Consequently only the identity orbit survives whenever $ad=o((Q/D)^2)$, or whenever $d=1$ and $a=o((Q/D)^m)$. This gives an exact identity for the positive spectral measure $\mu_{g,\mathbf{b}}$ in~\eqref{eq:parseval-measure} on the full generic spectrum.

To isolate $\cF_m(Q)$ without sacrificing positivity, we suppress oldforms in Section~\ref{sec:old}. At a prime power $p^e\Vert Q$, we assemble the natural level-raising maps from level $p^{e-1}$ to level $p^e$ into a single operator $\cD$ whose image is the space of oldforms. When $c(\pi)=e$, the operator $\cG_{p,e}=\cD\cD^*$ vanishes on the new line; when $c(\pi)<e$, using the character expansion in the Kirillov model (Lemma~\ref{lem:kirillov}) provides a right inverse to $\cD$ whose norm is bounded uniformly in $e$, giving a uniform positive lower bound for $\cG_{p,e}$ on the space of oldforms at level $p^e$. Taking a convolution power of $E_{p,e}-C_{m,p}^{-1}\cG_{p,e}$ at primes $p\le P_0$, while noting that oldforms already contribute $O_m(p^{1-m}I_{m,p}(e))$ at larger primes, yields a positive measure $\mu_{Q;P_0,J}$ satisfying~\eqref{eq:old-main}--\eqref{eq:old-tail}.

In Section~\ref{sec:cont} we show unconditionally that the continuous spectrum contributes $o(I_m(Q))$. After restricting archimedean parameters to a compact set away from the hyperplanes $\nu_i=\nu_j$, a second moment over primes produces a lower bound for a sum of Rankin--Selberg coefficients outside an exceptional set of small measure. Mellin inversion with a nonnegative weight translates this into a lower bound for a residue at $s=1$, which implies that the cuspidal constituents can be partitioned into two nonempty groups with $|L(1,\pi_i\times\wt\pi_j)|\ge Q^{-\kappa}$ across the partition. Applying the Kuznetsov formula in lower rank with prescribed central character (Lemma~\ref{lem:lowerrank}) to each group completes the estimate and gives the asymptotic formula for the total weight at conductor $Q$ in Corollary~\ref{cor:mass}.

In Section~\ref{sec:mollifier} we construct the mollifier $M_w$ by smoothly truncating the Dirichlet series for $1/L^{(2Q)}(s,\Pi)$ at $Q^\theta$, where $0<\theta<1/2$ (Definition~\ref{def:mollifier}). We set $Z_w(\Pi)=M_w(\Pi)L^{(2Q)}(1/2,\Pi)$. Using the partial $L$-function removes the $Q^{o(1)}$ loss in our mean-square bound near the central point (compare~\eqref{eq:ms-full} and~\eqref{eq:ms-circ}). The idea of removing ramified Euler factors in the mollification argument to avoid losses arising from a varying set of ramified primes already appears in Yang~\cite[\S9.2 and (9.31)]{Yang26}, who obtained a uniform positive proportion of non-vanishing central values for class group $L$-functions over CM fields without any restriction on the number of ramified primes.



We use the identity $2(\Re Z_w)^2=|Z_w|^2+\Re(Z_w^2)$. For the averages of $Z_w$ and $Z_w^2$ we apply~\eqref{eq:trace} with $P_2=1$ and $a\le Q^{2+3\eta+2\theta}=o(Q^m)$, whereas for the mean square we use the functional equation and apply~\eqref{eq:trace} in the range $ad\le Q^{1+\eta+2\theta}=o(Q^2)$. Evaluating the limiting $\SU(m)$ integrals in Section~\ref{sec:mollifier} and controlling the dual terms near the central point in Section~\ref{sec:mean-square} yields the three moments $1,1,1+J_w$ with respect to~\eqref{eq:avg-def} in Section~\ref{sec:moments}. The polynomial $P_\Pi(s)$ cancels the possible poles of the inducing $L$-functions, and Lemma~\ref{lem:deweight} removes the resulting weight $(P_\Pi^*)^2$ by approximating $1/P^*$ uniformly by spherical transforms.

Finally, in Section~\ref{sec:density} the explicit formula involves prime powers $p^j\le Q^\sigma$ ($\sigma<m$) with $P_2=1$ in~\eqref{eq:trace}. The only nonzero Haar average of $\tr(U^j)$ ($j\ge 1$) on $\SU(m)$ occurs at $j=m$, whose contribution is negligible for $m\ge 4$. To pass from $\mu_{Q;P_0,J}$ to $\cF_m(Q)$ for test functions $\phi$ that need not be nonnegative, we bound the second moment of the sum over zeros via a nonnegative majorant of $|\phi|$ with Fourier support in $(-b,b)$ ($b<1$); only the second moment estimate for this majorant requires the range $ad=o(Q^2)$.

\subsection*{Use of AI tools}

The original ideas of this paper are due to the authors. AI tools (chatGPT-6.3 Astra) assisted with calculations, provided candidate proofs for parts of the arguments, and checked bibliographic references. 

\section{Preliminaries and notation}\label{sec:prelim}

\subsection{Conventions and integral transforms}\label{subsec:conv}

Throughout the paper $m\ge 4$ is fixed. Implied constants may depend on $m$ and on the fixed measure normalizations; all other dependencies are indicated by subscripts. We write $X\ll Y$ or $X=O(Y)$ if $|X|\le CY$, and $X\asymp Y$ if $X\ll Y\ll X$ for nonnegative quantities. In $o$-estimates, $Q\to\infty$ with auxiliary parameters held fixed unless stated otherwise. Inner products are linear in the first variable. We write
\[
  \gr(s)=\pi^{-s/2}\Gamma(s/2), \qquad
  \int_{(c)} \phi(s)\dd s = \int_{c-i\infty}^{c+i\infty} \phi(s)\dd s,
\]
with the vertical contour oriented upwards. We reserve $\cS h$ for the spherical transform, $\wh\phi$ for the Fourier transform in~\eqref{eq:zero-stat}, and
\[
  \check f(x)=\int_{\R}f(u)e(ux)\dd u, \qquad
  \fL f(z)=\int_{\R}f(x)e^{zx}\dd x, \qquad
  \fM\Phi(s)=\int_0^\infty\Phi(x)x^s\frac{\dd x}{x}
\]
for the inverse Fourier, bilateral Laplace, and Mellin transforms, respectively, in their domains of convergence.

\subsection{Groups, subgroups, and measures}\label{subsec:groups}

For $1\le q\le m$, write $G_q=\GL_q$ with center $Z_q$, and let $B_q=A_q N_q$ be the standard upper-triangular Borel subgroup of $G_q$, with diagonal torus $A_q$ and upper-triangular unipotent radical $N_q$. At a finite prime $p$, the modular character of $B_q(\Q_p)$ is
\[
  \delta_{B_q}(\diag(t_1,\ldots,t_q))
  = \prod_{1\le i<j\le q}|t_i/t_j|_p
  = \prod_{i=1}^q |t_i|_p^{q+1-2i}.
\]
In $G=\PGL_m$ we omit the subscript $m$ and write $B=AN$. For $q\ge 2$, we embed $G_{q-1}$ in the mirabolic subgroup of $G_q$ via $h\mapsto\diag(h,1)$; in the main case $q=m$ we write $H=\GL_{m-1}$, $A_H=A_{m-1}$, and $N_H=N_{m-1}$.

\begin{definition}\label{def:compact}
\textup{(i)} At infinity, take the standard maximal compact subgroups $\OO(q)\subset G_q(\R)$ and $K_\infty=\OO(m)/\{\pm I_m\}=\PO(m)\subset G(\R)$.

\smallskip
\textup{(ii)} At a finite prime $p$, write $\wt K_{q,p}=G_q(\Z_p)$, $K_H=\GL_{m-1}(\Z_p)$, and let $K_p$ be the image of $\wt K_{m,p}$ in $G(\Q_p)$. For $e\ge 1$, set
\begin{align*}
  \wt K_{q,0}(p^e) &= \{k\in\wt K_{q,p} : k_{qj}\in p^e\Z_p\ (1\le j<q)\},\\
  \wt K_{q,1}(p^e) &= \{k\in\wt K_{q,0}(p^e) : k_{qq}\equiv 1\pmod{p^e}\},
\end{align*}
and for $e=0$ set $\wt K_{q,0}(1)=\wt K_{q,1}(1)=\wt K_{q,p}$. Denote the images of $\wt K_{m,i}(p^e)$ in $G(\Q_p)$ by $K_i(p^e)$ ($i=0,1$). These two images coincide: for $e=0$ this is immediate from the definition, while for $e\ge 1$ every $k\in\wt K_{m,0}(p^e)$ has $k_{mm}\in\Z_p^\times$, so $k_{mm}^{-1}k\in\wt K_{m,1}(p^e)$.

\smallskip
\textup{(iii)} Set $I_{q,p}(0)=1$. For $e\ge 1$, counting primitive rows modulo $p^e$ up to scaling by units gives
\begin{equation}\label{eq:index-local}
  I_{q,p}(e) = [\wt K_{q,p} : \wt K_{q,0}(p^e)]
  = \frac{p^{qe}-p^{q(e-1)}}{p^e-p^{e-1}}
  = p^{(q-1)e}\frac{1-p^{-q}}{1-p^{-1}}.
\end{equation}
For $Q\in\Z_{\ge 1}$, put $I_q(Q)=\prod_{p^e\Vert Q} I_{q,p}(e)$. The level-$p^e$ projector on $G(\Q_p)$ is
\begin{equation}\label{eq:projector}
  E_{p,e} = I_{m,p}(e)\1_{K_0(p^e)}.
\end{equation}
From~\eqref{eq:index-local} we have
\begin{equation}\label{eq:index-ratio}
  I_{q,p}(e-1)\le p^{1-q} I_{q,p}(e) \quad (e\ge 1), \qquad
  I_q(Q/p)\le p^{1-q} I_q(Q) \quad (p\mid Q).
\end{equation}
\end{definition}

\begin{definition}\label{def:measures}
\textup{(i)} At a finite prime $p$, take $\psi_p(x)=e(-\{x\}_p)$, where $\{x\}_p\in\Q/\Z$ denotes the $p$-adic fractional part; thus $\psi_p$ is trivial on $\Z_p$ and nontrivial on $p^{-1}\Z_p$. At each place $v$, set $\psi_v(u)=\psi_v(\sum_{j=1}^{q-1}u_{j,j+1})$ on $N_q(\Q_v)$. Their product on $N_q(\A)$ is trivial on $N_q(\Q)$.

\smallskip
\textup{(ii)} On $\R$ take Lebesgue measure, and on $\Q_p$ take the self-dual additive measure giving $\Z_p$ volume $1$. On $N_q$ take the product measure over strictly upper-triangular entries, so that $\vol(N_q(\Z_p))=\vol([N_q])=1$.

\smallskip
\textup{(iii)} Normalize Haar measures on $G_q(\Q_p)$ and $G(\Q_p)$ so that $\vol(\wt K_{q,p})=\vol(K_p)=1$. Explicitly, with the product additive measure $\dd_{\add}h$ on $M_q(\Q_p)$,
\begin{equation}\label{eq:glq-haar}
  \dd h = \left(\prod_{j=1}^q\zeta_p(j)\right)|\det h|_p^{-q}\dd_{\add}h, \qquad
  \zeta_p(s)=(1-p^{-s})^{-1}.
\end{equation}
On $Z_q(\Q_p)\simeq\Q_p^\times$ take the multiplicative Haar measure giving $\Z_p^\times$ volume $1$. Thus the image of $\wt K_{q,0}(p^e)$ modulo the center has volume $I_{q,p}(e)^{-1}$, and $E_{p,e}^*=E_{p,e}=E_{p,e}*E_{p,e}$. Write $\dd\mu_{\Pl,p}$ for the associated Plancherel measure on the tempered dual of $G(\Q_p)$~\cite[Theorem~VIII.1.1 and Remark~VIII.1.3]{Wal}; almost every representation for $\dd\mu_{\Pl,p}$ is generic.

\smallskip
\textup{(iv)} At infinity fix Haar measures compatible with Iwasawa integration as in~\cite{JN}. On adelic groups take product measures, and on homogeneous spaces take induced quotient measures. In the spectral decomposition with fixed central character use the probability Haar measure on the compact group $\Q^\times\backslash\A^1$, where $\A^1=\{z\in\A^\times:|z|_{\A}=1\}$. Write
\[
  R(f)\varphi(x)=\int f(y)\varphi(xy)\dd y, \quad
  (f_1*f_2)(x)=\int f_1(y)f_2(y^{-1}x)\dd y, \quad
  f^*(x)=\ov{f(x^{-1})}.
\]
For functions transforming by inverse central characters (as in Lemma~\ref{lem:lowerrank}), integrals are taken modulo the center. For $t_\lambda=p^\lambda=\diag(p^{\lambda_1},\ldots,p^{\lambda_q})$ ($\lambda\in\Z^q$), Iwasawa integration yields
\begin{equation}\label{eq:iwasawa-mass}
  \vol\!\left(N_q(\Q_p)\backslash N_q(\Q_p)t_\lambda\wt K_{q,p}\right) = \delta_{B_q}(t_\lambda)^{-1}.
\end{equation}
\end{definition}

\subsection{Generic representations and \texorpdfstring{$L$}{L}-functions}\label{subsec:spectrum}

We use the spectral decomposition of M{\oe}glin--Waldspurger~\cite{MW}. Representations in the residual spectrum of $\GL_q$ have vanishing nondegenerate Whittaker coefficients~\cite[Proposition~2.1]{JL}, and unfolding the Whittaker coefficient of an Eisenstein series requires generic inducing data. Thus the spectrum contributing to our formulae consists of unitary isobaric sums formed by normalized parabolic induction,
\begin{equation}\label{eq:isobaric}
  \Pi = \pi_1\boxplus\cdots\boxplus\pi_k, \qquad
  \pi_i = \sigma_i|\det|_{\A}^{it_i} \quad (1\le i\le k),
\end{equation}
whose terms $\pi_i$ we call the cuspidal constituents of $\Pi$.
In rank $q$ with prescribed unitary central character $\omega$ trivial on $\R_{>0}$, each $\sigma_i$ is an irreducible unitary cuspidal automorphic representation of $G_{n_i}(\A)$ whose central character is trivial on the positive real center, and
\[
  \sum_{i=1}^k n_i = q, \qquad t_i\in\R, \qquad
  \sum_{i=1}^k n_i t_i = 0, \qquad \prod_{i=1}^k\omega_{\sigma_i} = \omega.
\]
We take $q=m$ and $\omega=1$ on $[G]$. Here $k=1$ corresponds to the cuspidal spectrum (with $t_1=0$), while $k\ge 2$ corresponds to the continuous spectrum. The notation $\dd\Pi$ incorporates summation over discrete inducing data, Lebesgue measure on the hyperplane $\sum n_i t_i=0$ with the spectral normalization, and the Weyl group factors; on the cuspidal spectrum it is counting measure. If $\Pi_\infty$ is spherical, restriction to $\OO(q)$ and Frobenius reciprocity for $\prod_i\OO(n_i)$ imply that every $\pi_{i,\infty}$ is spherical, and in particular $\omega_{\sigma_i,\infty}=1$.

\begin{definition}\label{def:conductor-newform}
Let $\pi=\bigotimes'_v\pi_v$ be an irreducible unitary generic representation of $G_q(\A)$ as in~\eqref{eq:isobaric}.

\smallskip
\textup{(i)} Its conductor exponent at $p$ is $c(\pi_p)=\min\{e\ge 0 : \pi_p^{\wt K_{q,1}(p^e)}\neq 0\}$. Write $C(\pi_p)=p^{c(\pi_p)}$ for the local conductor and $C(\pi)=\prod_p C(\pi_p)$ for the finite conductor.

\smallskip
\textup{(ii)} In the Whittaker model $\cW(\pi_p,\psi_p)$, the new line is $\pi_p^{\wt K_{q,1}(p^{c(\pi_p)})}$. By the newform theorem of Jacquet, Piatetski-Shapiro, and Shalika (see~\cite[\S3]{Hum} and~\cite{Miy}), this line is one-dimensional and contains a unique vector $W_{\pi_p}^\circ$ with $W_{\pi_p}^\circ(1)=1$ (the local newvector). Vectors in $\pi_p^{\wt K_{q,1}(p^e)}$ for $e>c(\pi_p)$ are oldforms.

\smallskip
\textup{(iii)} Write the local standard $L$-factor as
\[
  L_p(s,\pi_p)=\prod_{j=1}^q(1-\alpha_j(\pi_p)p^{-s})^{-1},
\]
padding by zeros if the inverse factor has degree less than $q$. When $\pi_p$ is unramified, the $\alpha_j(\pi_p)$ are its Satake parameters.

\smallskip
\textup{(iv)} If $\pi_\infty$ is spherical, let $\nu_\pi=(\nu_1,\ldots,\nu_q)\in\C^q/S_q$ be its archimedean $L$-function parameters, given by $L_\infty(s,\pi_\infty)=\prod_{j=1}^q\gr(s+\nu_j)$. Unitarity gives $\{\ov{\nu_j}\}=\{-\nu_j\}$ as multisets, and triviality of the central character on $\R_{>0}$ gives $\sum_j\nu_j=0$. Define the spectral height
\begin{equation}\label{eq:height}
  \htop_q(\nu) = 1 + \sum_{r=1}^q \left|\sum_{j=1}^q \nu_j^r\right|^2
  = 1 + \sum_{r=1}^q (-1)^r\left(\sum_{j=1}^q \nu_j^r\right)^2.
\end{equation}
The right-hand side is a symmetric polynomial in $\nu$, and Newton's identities yield $1+\max_j|\nu_j|\ll_q \htop_q(\nu)^{q/2}$. We write $\htop=\htop_m$.
\end{definition}

For $e\ge 1$, every $k\in\wt K_{q,0}(p^e)$ has $k_{qq}\in\Z_p^\times$ and $k_{qq}^{-1}k\in\wt K_{q,1}(p^e)$, so $k$ acts on $\pi_p^{\wt K_{q,1}(p^e)}$ by $\omega_{\pi_p}(k_{qq})$ and central units congruent to $1\pmod{p^e}$ act trivially. For $e=0$ all central units act trivially on spherical vectors. Hence $c(\omega_{\pi_p})\le c(\pi_p)$, and when $\omega_{\pi_p}=1$ the two fixed spaces coincide.

\begin{lemma}\label{lem:reeder}
Let $\pi_p$ be an irreducible generic representation of $G_q(\Q_p)$ with $c=c(\pi_p)$.

\smallskip
\textup{(i)} For every integer $e\ge 0$,
\begin{equation}\label{eq:reeder}
  \dim \pi_p^{\wt K_{q,1}(p^e)} =
  \begin{cases}
    \displaystyle\binom{e-c+q-1}{q-1}, & e\ge c,\\[6pt]
    0, & e<c.
  \end{cases}
\end{equation}

\smallskip
\textup{(ii)} For an isobaric representation $\Pi$ as in~\eqref{eq:isobaric}, $c(\Pi_p)=\sum_{i=1}^k c(\pi_{i,p})$ and $C(\Pi)=\prod_{i=1}^k C(\pi_i)$.
\end{lemma}
\begin{proof}
Part~(i) is Reeder's formula~\cite{Ree} (see also~\cite[Theorem~3.7]{Hum}). Part~(ii) follows from the identification of $c(\Pi_p)$ with the exponent of the standard epsilon factor and multiplicativity under normalized parabolic induction~\cite[Theorems~3.9 and~3.10]{Hum} (and in rank one from the definition of the conductor of a character).
\end{proof}

\begin{lemma}\label{lem:ramanujan}
There exists $\delta_m\in(0,1/2)$ such that for all representations of rank at most $m$ in~\eqref{eq:isobaric} and their inducing constituents,
\begin{equation}\label{eq:lrs}
  |\alpha_j(\pi_p)|\le p^{1/2-\delta_m}, \qquad
  |\Re\nu_j(\pi_\infty)|\le \tfrac{1}{2}-\delta_m, \qquad
  |\alpha_\ell(\pi_p\times\pi'_p)|\le p^{1-2\delta_m},
\end{equation}
where the middle bound holds for spherical archimedean components and the third refers to the parameters of the local Rankin--Selberg $L$-factor $L_p(s,\pi_p\times\pi'_p)$ (padded by zeros). The bounds at finite places also hold for tempered local representations.
\end{lemma}
\begin{proof}
Apply the bounds towards the generalized Ramanujan conjecture of Luo--Rudnick--Sarnak~\cite{LRS} and their local forms~\cite[\S3, (3.2), (3.3), (3.7)]{HT} to each cuspidal constituent and pair. Twisting by $|\det|^{it}$ ($t\in\R$) preserves absolute values, and tempered local parameters have modulus at most $1$.
\end{proof}

\begin{lemma}\label{lem:primebound}
For every fixed $\alpha>0$, as $Q\to\infty$,
\begin{equation}\label{eq:primebound}
  \sum_{p\mid 2Q}\frac{\log p}{p^\alpha} = o_\alpha(\log Q).
\end{equation}
\end{lemma}
\begin{proof}
For any fixed $Y\ge 2$, the sum is at most $\sum_{p\le Y}p^{-\alpha}\log p + Y^{-\alpha}\log(2Q)$. Dividing by $\log Q$ and letting $Q\to\infty$ and then $Y\to\infty$ gives~\eqref{eq:primebound}.
\end{proof}

\begin{definition}\label{def:L-notation}
Write
\begin{equation}\label{eq:SQ}
  S_Q = \{p : p\mid 2Q\}.
\end{equation}
For a generic representation $\Pi$ of rank $m$ as in~\eqref{eq:isobaric}, spherical at infinity and with $C(\Pi)\mid Q$, introduce the following functions.

\smallskip
\textup{(i)} For $\Re s>1$,
\begin{align}
  L(s,\Pi) &= \prod_p L_p(s,\Pi_p), &
  L^{(2Q)}(s,\Pi) &= \prod_{p\notin S_Q}L_p(s,\Pi_p) = \sum_{(n,2Q)=1}\frac{\lambda_\Pi(n)}{n^s}, \label{eq:L-series}\\
  L^{(2Q)}(s,\Pi)^{-1} &= \sum_{(n,2Q)=1}\frac{\mu_\Pi(n)}{n^s}. \label{eq:L-inv-series}
\end{align}
Thus $\mu_\Pi$ is the Dirichlet inverse of $\lambda_\Pi$ on integers coprime to $2Q$.

\smallskip
\textup{(ii)} Centering at $s=1/2$, put
\begin{equation}\label{eq:centered-L}
\begin{aligned}
  \cL_\Pi(s) &= L(1/2+s,\Pi), &
  B_\Pi(s) &= \prod_{p\in S_Q} L_p(1/2+s,\Pi_p)^{-1},\\
  \cL_\Pi^\circ(s) &= B_\Pi(s)\cL_\Pi(s) = L^{(2Q)}(1/2+s,\Pi).
\end{aligned}
\end{equation}

\smallskip
\textup{(iii)} Define the archimedean and finite ratios appearing in the functional equation by
\begin{equation}\label{eq:G-R-ratios}
  G_\Pi(v) = \prod_{j=1}^m\frac{\gr(1/2+v-\nu_j)}{\gr(1/2-v+\nu_j)}, \qquad
  R_\Pi(v) = \frac{B_\Pi(-v)}{B_{\wt\Pi}(v)}.
\end{equation}

\smallskip
\textup{(iv)} To cancel possible poles coming from degree-one constituents, define
\begin{equation}\label{eq:P-poly}
  P_\Pi(s) = \prod_{j=1}^m\bigl((1/2-s)^2-\nu_j^2\bigr), \qquad
  P_\Pi^* = P_\Pi(0) = \prod_{j=1}^m(1/4-\nu_j^2).
\end{equation}
\end{definition}

\subsection{The Whittaker inner product}\label{subsec:whittaker-norm}

We work with two local normalizations: the invariant inner product on the Whittaker model (convenient for restriction to the mirabolic subgroup) and the normalized local norm in~\eqref{eq:norm-norm}, which at an unramified finite place gives norm $1$ to the spherical Whittaker function with $W^\circ(1)=1$.

\begin{definition}\label{def:local-norms}
Let $\pi$ be an irreducible unitary generic representation of $G_q(\Q_v)$.

\smallskip
\textup{(i)} For $W\in\cW(\pi,\psi_v)$ and $q\ge 2$, define the invariant norm
\begin{equation}\label{eq:raw-norm}
  \|W\|_{0,v}^2 = \int_{N_{q-1}(\Q_v)\backslash G_{q-1}(\Q_v)} |W(\diag(h,1))|^2\dd\dot h,
\end{equation}
and write $\langle\cdot,\cdot\rangle_{0,v}$ for the associated inner product~\cite[\S3.5]{JN}. For $q=1$ set $\|W\|_{0,v}=|W(1)|$.

\smallskip
\textup{(ii)} At a finite prime $p$, define the normalized local norm by
\begin{equation}\label{eq:norm-norm}
  \|W\|_\pi^2 = \frac{\zeta_p(q)}{L_p(1,\pi\times\wt\pi)}\|W\|_{0,p}^2.
\end{equation}
At infinity set $\|W\|_{\pi_\infty}=\|W\|_{0,\infty}$.

\smallskip
\textup{(iii)} For $e\ge c(\pi)$, let $\cB_e^0$ and $\cB_e$ be orthonormal bases of $\pi^{\wt K_{q,1}(p^e)}$ for $\|\cdot\|_{0,p}$ and $\|\cdot\|_\pi$, respectively, and define
\[
  \beta_e^0(\pi) = \sum_{W\in\cB_e^0}|W(1)|^2, \qquad
  \beta_e(\pi) = \sum_{W\in\cB_e}|W(1)|^2 = \frac{L_p(1,\pi\times\wt\pi)}{\zeta_p(q)}\beta_e^0(\pi).
\]
\end{definition}

\begin{lemma}\label{lem:eval}
Suppose $\pi$ is as in Definition~\ref{def:local-norms} at a finite prime $p$ and satisfies~\eqref{eq:lrs} (including the bound for $\pi\times\wt\pi$). Then for all $e\ge c(\pi)$,
\begin{equation}\label{eq:beta-bounds}
  (1-p^{-2\delta_m})^{q^2} \le \beta_e^0(\pi) \le 1, \qquad
  \beta_e(\pi) = \exp\!\bigl(O_m(p^{-2\delta_m})\bigr).
\end{equation}
If $c(\pi)=0$, then $\beta_0(\pi)=1$. Moreover, for $e>c(\pi)$,
\begin{equation}\label{eq:beta-ratio}
  1 \le \frac{\beta_e(\pi)}{\beta_{e-1}(\pi)} \le (1-p^{-2\delta_m})^{-q^2}.
\end{equation}
\end{lemma}
\begin{proof}
For $q=1$, we have $\beta_e^0(\pi)=\beta_e(\pi)=1$ since $L_p(1,\pi\times\wt\pi)=\zeta_p(1)$. Assume $q\ge 2$. Every vector in $\pi^{\wt K_{q,1}(p^e)}$ is invariant under $\diag(\wt K_{q-1,p},1)$, whose coset in~\eqref{eq:raw-norm} has volume $1$ by~\eqref{eq:iwasawa-mass}; hence $\|W\|_{0,p}^2\ge |W(1)|^2$, giving $\beta_e^0(\pi)\le 1$.

Let $W^\circ$ be the local newvector with $W^\circ(1)=1$ and write $\alpha=\alpha(\pi)$. For dominant $\lambda\in\Z^{q-1}$, Miyauchi's formula~\cite[Theorem~4.1 and Corollary~4.4]{Miy} states that $W^\circ(\diag(t_\lambda,1))=0$ unless $\lambda_{q-1}\ge 0$, in which case
\[
  W^\circ(\diag(t_\lambda,1)) = \delta_{B_q}(\diag(t_\lambda,1))^{1/2}s_\lambda(\alpha),
\]
where $s_\lambda$ is the Schur polynomial. For nondominant $\lambda$, the value $W^\circ(\diag(t_\lambda,1))$ vanishes by left $(N_{q-1}(\Q_p),\psi_p)$-equivariance and right $\wt K_{q-1,p}$-invariance. By~\eqref{eq:iwasawa-mass}, the Cauchy identity, and $\delta_{B_q}(\diag(t_\lambda,1))/\delta_{B_{q-1}}(t_\lambda)=p^{-|\lambda|}$,
\begin{align}
  \|W^\circ\|_{0,p}^2
  &= \sum_{\ell(\lambda)\le q-1} p^{-|\lambda|}|s_\lambda(\alpha)|^2 \notag\\
  &\le \sum_{\ell(\lambda)\le q} p^{-|\lambda|}s_\lambda(\alpha)s_\lambda(\ov\alpha)
   = \prod_{i,j=1}^q(1-p^{-1}\alpha_i\ov{\alpha_j})^{-1}
   \le (1-p^{-2\delta_m})^{-q^2}. \label{eq:miyauchi-norm}
\end{align}
Since $W^\circ\in\pi^{\wt K_{q,1}(p^e)}$, we have $\beta_e^0(\pi)\ge \|W^\circ\|_{0,p}^{-2}$. Combining this with~\eqref{eq:norm-norm} and~\eqref{eq:lrs} yields~\eqref{eq:beta-bounds}.

If $c(\pi)=0$, then $|\prod_i\alpha_i|=1$. Every partition $\lambda$ with $\ell(\lambda)\le q$ can be written uniquely as $\lambda=\mu+(k,\ldots,k)$ with $k=\lambda_q\ge 0$ and $\ell(\mu)\le q-1$, contributing $p^{-qk-|\mu|}|s_\mu(\alpha)|^2$. Summing over $k\ge 0$ gives $\zeta_p(q)\|W^\circ\|_{0,p}^2=L_p(1,\pi\times\wt\pi)$, whence $\|W^\circ\|_\pi=1$ and $\beta_0(\pi)=1$. Finally, $\pi^{\wt K_{q,1}(p^{e-1})}\subset\pi^{\wt K_{q,1}(p^e)}$ and the common factor in~\eqref{eq:norm-norm} cancels in the ratio, so~\eqref{eq:beta-bounds} implies~\eqref{eq:beta-ratio}.
\end{proof}

\begin{definition}\label{def:global-factor}
For $\Pi$ in~\eqref{eq:isobaric} with pairwise inequivalent constituents $\pi_i$, set
\begin{equation}\label{eq:A-Pi}
  \cA(\Pi) = d_{\mathbf{n}}\prod_{i=1}^k\Res_{s=1}L(s,\pi_i\times\wt\pi_i)
  \prod_{1\le i<j\le k}|L(1,\pi_i\times\wt\pi_j)|^2,
\end{equation}
where $d_{\mathbf{n}}>0$ depends only on the measures and the partition $\mathbf{n}=(n_1,\ldots,n_k)$ of $q$. The residue equals $L(1,\pi_i,\Ad)$ for $n_i\ge 2$ and $1$ for $n_i=1$; the set of inducing data for which $\pi_i\simeq\pi_j$ for some $i\neq j$ has spectral measure zero. We use the same formula after a common unitary twist, which leaves every factor invariant.

When $\Pi_\infty$ is spherical with trivial central character, let $W_\nu^{\unit}$ be the spherical vector of unit norm in~\eqref{eq:raw-norm}, and for $h\in C_c^\infty(Z_q(\R)\backslash G_q(\R)/\OO(q))$ set
\[
  b_h(\nu) = |(\Pi_\infty(h)W_\nu^{\unit})(1)|^2.
\]
For bi-$K_\infty$-invariant $g$ in rank $m$, we have $b_g(\nu)=|\cS g(\nu)|^2|W_\nu^{\unit}(1)|^2$.
\end{definition}

\begin{proposition}\label{prop:global-norm}
Let $\omega$ be a unitary Hecke character trivial on $\R_{>0}$ (taking $\omega=1$ on $[G]$).

\smallskip
\textup{(i)} For a factorizable Whittaker vector $W=W_\infty\otimes\bigotimes_p W_p$ as in Definition~\ref{def:global-factor} with central character $\omega$,
\[
  \|W\|_{\glob}^2 = \cA(\Pi)\|W_\infty\|_{0,\infty}^2\prod_p\|W_p\|_{\Pi_p}^2,
\]
where the left-hand side is the squared Petersson norm in the cuspidal case and the squared norm of the inducing vector in the Eisenstein case.

\smallskip
\textup{(ii)} On $[G]$, the spectral measure $\mu_Q$ of Definition~\ref{def:admissible}(iii) (given by~\eqref{eq:parseval-measure} with the standard level projectors) is supported on generic $\Pi$ spherical at infinity with $C(\Pi)\mid Q$, and equals
\begin{equation}\label{eq:muQ-explicit}
  \dd\mu_Q(\Pi) = \frac{b_g(\nu_\Pi)}{\cA(\Pi)}\left(\prod_{p^e\Vert Q}\beta_e(\Pi_p)\right)\dd\Pi.
\end{equation}
If a finite projector $E_{p,e}$ is replaced by $b_p$ satisfying $\Pi_p(b_p)=\Pi_p(E_{p,e})\Pi_p(b_p)\Pi_p(E_{p,e})$, then $\beta_e(\Pi_p)$ is replaced by $\sum_{W\in\cB_e}|(\Pi_p(b_p)W)(1)|^2$ (including modified primes with $e=0$).
\end{proposition}
\begin{proof}
For $q=1$, part~(i) follows directly from Definition~\ref{def:local-norms} and counting measure on characters. Assume $q\ge 2$. The local normalization in~\eqref{eq:norm-norm} matches~\cite[\S3.5, (6)]{JN}, and the global comparison~\cite[(24), (25), Lemma~4.1]{JN} gives $\|W\|_{\glob}^2=\cA(\Pi)\|W_\infty\|_{0,\infty}^2\prod_p\|W_p\|_{\Pi_p}^2$ with
\[
  \cA(\Pi) = d_{\mathbf{n}}\lim_{s\to 1}(s-1)^k L(s,\Pi\times\wt\Pi)
  = d_{\mathbf{n}}\prod_{i=1}^k\Res_{s=1}L(s,\pi_i\times\wt\pi_i)
    \prod_{1\le i<j\le k}|L(1,\pi_i\times\wt\pi_j)|^2,
\]
where $d_{\mathbf{n}}>0$ is independent of $\Pi$ (using $\Res_{s=1}\zeta(s)=1$).

For a prescribed central character $\omega$ trivial on $\R_{>0}$, we work first on $G_q(\Q)\backslash G_q(\A)^1$, where $G_q(\A)^1=\ker|\det|_{\A}$. The compact group $\Q^\times\backslash\A^1$ acts by central translations; with probability Haar measure, the orthogonal projection onto the $\omega$-isotypic subspace is
\[
  (\mathsf{P}_\omega F)(x) = \int_{\Q^\times\backslash\A^1} F(zx)\ov{\omega(z)}\dd z.
\]
On the hyperplane $\sum_{i=1}^k n_i t_i=0$, the central character of the induced representation is $\prod_{i=1}^k\omega_{\sigma_i}$, so $\mathsf{P}_\omega$ retains precisely the inducing data with $\prod_{i=1}^k\omega_{\sigma_i}=\omega$. On each retained summand, the relation between the global and local norms is unchanged; in particular, $d_{\mathbf{n}}$ is independent of $\cond(\omega)$, proving~(i).

For~(ii), choosing local orthonormal bases for the normalized norms and multiplying each pure tensor by $\cA(\Pi)^{-1/2}$ produces an orthonormal basis in the spectral realization. Summing $|W_{R(b)\varphi}(1)|^2$ over this basis factors into $b_g(\nu_\Pi)$ at infinity, $\beta_e(\Pi_p)$ at $p^e\Vert Q$, and $\beta_0(\Pi_p)=1$ at unramified places outside $Q$. The modified case follows identically.
\end{proof}

By Lemma~\ref{lem:eval} and Lemma~\ref{lem:primebound}, uniformly for $C(\Pi)\mid Q$,
\begin{equation}\label{eq:beta-global}
  Q^{-o(1)} \le \prod_{p^e\Vert Q}\beta_e(\Pi_p) \le Q^{o(1)}.
\end{equation}

\subsection{Spherical transforms at infinity}\label{subsec:arch-sph}

\begin{definition}\label{def:omega-sph}
Let $\Omega_{\sph,q}$ be the closed subset of $\C^q/S_q$ parametrizing spherical unitary representations of $G_q(\R)$ with trivial central character on $\R_{>0}$ and $|\Re\nu_j|\le 1/2-\delta_m$, endowed with the quotient topology. Write $\Omega_{\sph}=\Omega_{\sph,m}$.

\smallskip
\textup{(i)} For $h\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$, let $\cS h(\nu)$ denote the scalar by which $\Pi_\infty(h)$ acts on the spherical line of parameter $\nu\in\Omega_{\sph}$.

\smallskip
\textup{(ii)} For a symmetric polynomial $F$ on $\C^m$, restrict $F$ to $\sum_{j=1}^m\nu_j=0$, take the corresponding central element of the universal enveloping algebra under the Harish-Chandra isomorphism, and denote by $D_F$ its transpose under the principal anti-automorphism $X\mapsto -X$. Then $D_F g$ is again bi-$K_\infty$-invariant, $\supp(D_F g)\subseteq\supp g$, and $\cS(D_F g)=F\cdot\cS g$. Put
\begin{equation}\label{eq:BF}
  \cB_F(g) = \int_{N(\R)}\bigl((D_F g)*g^*\bigr)(u)\ov{\psi_\infty(u)}\dd u.
\end{equation}
\end{definition}

Conjugating by $\diag(1,-1,1,-1,\ldots)\in K_\infty$ negates the superdiagonal entries while preserving Haar measure and bi-$K_\infty$-invariant integrands, so $\ov{\psi_\infty}$ may be replaced by $\psi_\infty$ in~\eqref{eq:Bg-pos} and~\eqref{eq:BF}.

\begin{lemma}\label{lem:sw}
The spherical transforms of $C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ form a dense $*$-subalgebra of $C_0(\Omega_{\sph})$ for the supremum norm.
\end{lemma}
\begin{proof}
The spherical transform sends convolution to multiplication and involution to complex conjugation. For every integer $r\ge 1$, unitarity gives
\[
  \htop(\nu)^r|\cS h(\nu)| = |\cS(D_{\htop^r}h)(\nu)| \le \|D_{\htop^r}h\|_{L^1(G(\R))},
\]
so $\cS h\in C_0(\Omega_{\sph})$ by~\eqref{eq:height}. A bi-$K_\infty$-invariant approximate identity near $K_\infty$ has transforms tending pointwise to $1$, so there is no common zero. If $\nu\neq\nu'$ in $\Omega_{\sph}$, choose $h$ with $\cS h(\nu)\neq 0$; if $\cS h(\nu)=\cS h(\nu')$, some power sum $p_r(\nu)=\sum_j\nu_j^r$ ($1\le r\le m$) separates them, and then $\cS(D_{p_r}h)$ separates them. The locally compact Stone--Weierstrass theorem concludes the proof.
\end{proof}

\section{The Kuznetsov formula and exact orthogonality}\label{sec:trace}

We vary the local test functions at finitely many primes dividing $Q$ while retaining the last-row congruence condition up to a bounded denominator for both a matrix and its inverse. These two conditions constrain the two Hecke indices asymmetrically: both are needed for the mean square, while the first alone yields a longer range when only one Hecke operator is present.

\begin{definition}\label{def:admissible}
Let $Q\ge 1$, and let $S$ be a finite set of primes containing all prime divisors of $Q$. For each $p\in S$, choose $b_p\in C_c^\infty(G(\Q_p))$ and set $f_p=b_p*b_p^*$. Write $\mathbf{b}=(b_p)_{p\in S}$.

\smallskip
\textup{(i)} Given a tuple $\mathbf{h}=(h_p)_{p\in S}$ of nonnegative integers, we call $(S,\mathbf{b},\mathbf{h})$ admissible of level $Q$ if every element of $\supp f_p$ admits a representative $x\in G_m(\Q_p)$ with $v_p(\det x)=0$ such that, for both $y=x$ and $y=x^{-1}$,
\begin{equation}\label{eq:local-support}
  p^{h_p}y\in M_m(\Z_p), \qquad p^{h_p}y_{mj}\in p^{v_p(Q)}\Z_p \quad (1\le j<m).
\end{equation}
Set $D(\mathbf{h})=\prod_{p\in S} p^{h_p}$. The standard projectors $b_p=E_{p,v_p(Q)}$ satisfy~\eqref{eq:local-support} with $h_p=0$ and $D(\mathbf{h})=1$.

\smallskip
\textup{(ii)} Let $P_1$ be a polynomial in the Satake parameters at finitely many primes outside $S$, symmetric at each prime. Denote by $H_{P_1}\in\bigotimes'_{p\notin S}\cH(G(\Q_p),K_p)$ the spherical Hecke function acting by $P_1(\Pi)$ on the spherical line outside $S$; in particular $H_1=\bigotimes_{p\notin S}\1_{K_p}$.

\smallskip
\textup{(iii)} For $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$, set $b_{g,\mathbf{b},P_1}=g\otimes\bigotimes_{p\in S}b_p\otimes H_{P_1}$, and define
\begin{equation}\label{eq:poincare}
  \Psi_{g,\mathbf{b},P_1}(y) = \int_{[N]}\sum_{\gamma\in G(\Q)} b_{g,\mathbf{b},P_1}(x^{-1}\gamma y)\ov{\psi(x)}\dd x.
\end{equation}
On the generic spectrum of $[G]$, define the positive spectral measure
\begin{equation}\label{eq:parseval-measure}
  \dd\mu_{g,\mathbf{b}}(\Pi) = \sum_{\varphi\in\cB_\Pi}|W_{R(b_{g,\mathbf{b},1})\varphi}(1)|^2\dd\Pi,
\end{equation}
where $\cB_\Pi$ is an orthonormal basis in the spectral realization of $\Pi$. When $b_p=E_{p,v_p(Q)}$ for all $p\in S$, we write $\mu_Q=\mu_{g,\mathbf{b}}$ (which is independent of enlarging $S$).

\smallskip
\textup{(iv)} The local orbital integral at the identity is
\begin{equation}\label{eq:local-orbital}
  \cO_p(f) = \int_{N(\Q_p)} f(u)\psi_p(u)\dd u, \qquad f\in C_c^\infty(G(\Q_p)).
\end{equation}
In particular, $\cO_p(E_{p,e})=I_{m,p}(e)$, since $N(\Q_p)\cap K_0(p^e)=N(\Z_p)$ has volume $1$ and $\psi_p$ is trivial there.

\smallskip
\textup{(v)} Let $\E_*^{(S)}$ denote expectation with respect to the product Haar probability measure on $\prod_{p\notin S}\SU(m)$, where polynomials as in~(ii) are evaluated at the eigenvalues of the corresponding matrices. This notation does not assume temperedness of automorphic representations at unramified places.
\end{definition}

\begin{lemma}\label{lem:pretrace}
Suppose $g,g_1\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ satisfy $\cS g_1=\Phi\,\cS g$ on $\Omega_{\sph}$ for a continuous function $\Phi$ (for instance $g_1=D_F g$ with $\Phi=F$, or $g_1=g*h$ with $\Phi=\cS h$). For admissible data $(S,\mathbf{b},\mathbf{h})$ and $P_1,P_2$ as in Definition~\ref{def:admissible}, the functions $\Psi_{g_1,\mathbf{b},P_1}$ and $\Psi_{g,\mathbf{b},P_2}$ lie in $C_c^\infty([G])$, and
\begin{align}
  \int \Phi(\nu_\Pi)P_1(\Pi)\ov{P_2(\Pi)}\dd\mu_{g,\mathbf{b}}(\Pi)
  &= \langle\Psi_{g_1,\mathbf{b},P_1},\Psi_{g,\mathbf{b},P_2}\rangle_{L^2([G])} \notag\\
  &= \int_{[N]\times[N]}\sum_{\gamma\in G(\Q)}
     \bigl(b_{g_1,\mathbf{b},P_1}*b_{g,\mathbf{b},P_2}^*\bigr)(x^{-1}\gamma y)\ov{\psi(x)}\psi(y)\dd x\dd y. \label{eq:parseval}
\end{align}
\end{lemma}
\begin{proof}
Let $C$ be a compact set of representatives for $[N]$. For $b=b_{g_1,\mathbf{b},P_1}$, the rational sum in~\eqref{eq:poincare} is locally finite and $\Psi_{g_1,\mathbf{b},P_1}$ is supported on the image of $C\supp b$ in $[G]$; the same holds for $\Psi_{g,\mathbf{b},P_2}$. Unfolding against the complex conjugate of a spectral vector $\varphi$ gives
\[
  \langle\Psi_{g_1,\mathbf{b},P_1},\ov\varphi\rangle
  = \int_{[G]}\Psi_{g_1,\mathbf{b},P_1}(y)\varphi(y)\dd y
  = \int_{[N]}(R(b)\varphi)(x)\ov{\psi(x)}\dd x
  = W_{R(b)\varphi}(1).
\]
For the continuous spectrum one first pairs against smooth wave packets as in~\cite{MW} and~\cite[\S\S4.2, 4.5]{JN}. Representations in the residual spectrum have vanishing nondegenerate Whittaker coefficients~\cite[Proposition~2.1]{JL}, and unfolding an Eisenstein series in the region of absolute convergence retains only the open Bruhat cell, which factors through the Whittaker coefficients of the cuspidal constituents; by continuation we restrict to~\eqref{eq:isobaric}. There the spherical operators supply $\Phi(\nu_\Pi)$ and $P_1(\Pi)$ relative to $b_{g,\mathbf{b},1}$. Since complex conjugation is antiunitary, Parseval's identity yields the first equality in~\eqref{eq:parseval}, with absolute integrability by Cauchy--Schwarz.

For the second equality, unfold the rational sum from the second factor in the inner product over $[G]$. Substituting $y=zw$ evaluates the inner $G(\A)$-integral to $(b_{g_1,\mathbf{b},P_1}*b_{g,\mathbf{b},P_2}^*)(x^{-1}\gamma z)$, and integrating over $(x,z)\in[N]\times[N]$ proves~\eqref{eq:parseval}.
\end{proof}

By the Bruhat decomposition, the double cosets $N(\Q)\gamma N(\Q)$ in $G(\Q)$ are represented by $\gamma=tw$ with $t=\diag(t_1,\ldots,t_m)\in A(\Q)$ and $w$ a permutation matrix ($we_k=e_{w(k)}$).

\begin{lemma}\label{lem:bruhat}
Let $f\in C_c^\infty(G(\A))$, and let $\cJ_\gamma(f)$ denote the contribution of the rational double coset $N(\Q)\gamma N(\Q)$ to
\[
  \cJ(f) = \int_{[N]\times[N]}\sum_{\gamma'\in G(\Q)} f(x^{-1}\gamma' y)\ov{\psi(x)}\psi(y)\dd x\dd y.
\]
Put $N_w = N\cap w^{-1}Nw$.

\smallskip
\textup{(i)} We have $\cJ_\gamma(f)=0$ unless the compatibility condition
\begin{equation}\label{eq:relevant}
  \psi(\gamma s\gamma^{-1}) = \psi(s) \qquad (s\in N_w(\A))
\end{equation}
holds, in which case
\begin{equation}\label{eq:unfolded}
  \cJ_\gamma(f) = \int_{N_w(\A)\backslash N(\A)}
  \left(\int_{N(\A)} f(u\gamma v)\psi(u)\dd u\right)\psi(v)\dd\dot v,
\end{equation}
with absolute convergence.

\smallskip
\textup{(ii)} Under~\eqref{eq:relevant}, the maximal increasing runs of $(w(1),\ldots,w(m))$ are intervals of consecutive integers occurring in strictly decreasing order, and $t$ is constant on each run. In particular, $w=1$ forces $\gamma=1$ in $G(\Q)$.

\smallskip
\textup{(iii)} If~\eqref{eq:relevant} holds and $w\neq 1$, then $i=w^{-1}(m)<m$ and $j=w(m)<m$. For any lift $\gamma=tw\in G_m(\Q)$ and $x=u\gamma v$ with $u,v\in N(\A)$,
\begin{equation}\label{eq:row-pivots}
  x_{mi} = t_m, \qquad (x^{-1})_{mj} = t_j^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
The right action $\gamma\cdot(u_1,u_2)=u_1^{-1}\gamma u_2$ of $N(\Q)\times N(\Q)$ has stabilizer $S_\gamma=\{(\gamma s\gamma^{-1},s):s\in N_w\}$. Since $\sum_{\gamma'\in G(\Q)}|f(x^{-1}\gamma'y)|$ is bounded on compact sets of representatives of $[N]\times[N]$, unfolding the orbit gives the absolutely convergent integral
\[
  \int_{S_\gamma(\Q)\backslash(N(\A)\times N(\A))} f(x^{-1}\gamma y)\ov{\psi(x)}\psi(y)\dd x\dd y.
\]
Writing $(x,y)=(\gamma s\gamma^{-1}x', sy')$ leaves $x^{-1}\gamma y$ unchanged while multiplying the integrand by $\ov{\psi(\gamma s\gamma^{-1})}\psi(s)$. Integrating over $s\in N_w(\Q)\backslash N_w(\A)$ (of volume $1$) yields $0$ unless~\eqref{eq:relevant} holds. Setting $u=(x')^{-1}$ and $v=y'$ gives~\eqref{eq:unfolded}: indeed, replacing $v$ by $sv$ and substituting $u'=u\gamma s\gamma^{-1}$ in the inner integral multiplies the inner integral times $\psi(v)$ by $\ov{\psi(\gamma s\gamma^{-1})}\psi(s)=1$, so the outer integrand descends to $N_w(\A)\backslash N(\A)$.

If $w(r)<w(r+1)$, taking $s=I_m+\xi E_{r,r+1}\in N_w(\A)$ gives
\[
  \gamma s\gamma^{-1} = I_m + \xi t_{w(r)}t_{w(r+1)}^{-1}E_{w(r),w(r+1)}.
\]
Validity of~\eqref{eq:relevant} for all $\xi\in\A$ forces $w(r+1)=w(r)+1$ and $t_{w(r)}=t_{w(r+1)}$. Adjacent runs $[a,b]$ and $[a',b']$ are disjoint with $b>a'$, forcing $a>b'$, which proves~(ii).

If $w\neq 1$, there are at least two runs; $m$ ends the first run and $w(m)$ ends the last, so $i,j<m$. In row $m$ of $tw$, the sole nonzero entry is $t_m$ in column $i$. Left multiplication by $u\in N(\A)$ fixes row $m$ and right multiplication by $v\in N(\A)$ preserves its leftmost nonzero entry, giving $x_{mi}=t_m$. Applying the same remark to $x^{-1}=v^{-1}w^{-1}t^{-1}u^{-1}$ proves~\eqref{eq:row-pivots}.
\end{proof}

\begin{lemma}\label{lem:hecke-lifts}
\textup{(i)} At a finite prime $p$, for each $1\le r\le m$ the $r$-th elementary symmetric polynomial $e_r$ corresponds in $\cH(G(\Q_p),K_p)$ to
\begin{equation}\label{eq:ej-hecke}
  H_{e_r} = p^{-r(m-r)/2}\1_{K_p\diag(pI_r,I_{m-r})K_p}.
\end{equation}
The same formula holds on $G_m(\Q_p)$ with $K_p$ replaced by $\wt K_{m,p}$.

\smallskip
\textup{(ii)} Let $a,d\in\Z_{\ge 1}$ be coprime to all primes in $S$. Suppose $P_1,P_2$ are symmetric polynomials in the Satake parameters outside $S$ that are homogeneous of degrees $v_p(a)$ and $v_p(d)$ at each $p\notin S$ (before imposing $\prod_{i=1}^m\alpha_{p,i}=1$). Then at every $p\notin S$, every element of the $p$-component of $\supp(H_{P_1}*H_{P_2}^*)$ admits a lift $x_p=A_p B_p^{-1}\in G_m(\Q_p)$ with $A_p,B_p\in M_m(\Z_p)$, $v_p(\det A_p)=v_p(a)$, and $v_p(\det B_p)=v_p(d)$. In particular, $dx_p, ax_p^{-1}\in M_m(\Z_p)$.
\end{lemma}
\begin{proof}
Representatives for $\wt K_{m,p}\diag(pI_r,I_{m-r})\wt K_{m,p}/\wt K_{m,p}$ may be chosen upper triangular with diagonal $p^{\1_I}$ ($I\subset\{1,\ldots,m\}$, $|I|=r$), with strictly upper-triangular entries in positions $(u,v)$ ($u\in I$, $v\notin I$) running modulo $p$ and all other off-diagonal entries $0$. There are $N(I)=\sum_{u\in I}(m-u)-r(r-1)/2$ free entries. Acting on the unramified spherical vector $\Phi_\alpha(utk)=\delta_{B_m}(t)^{1/2}\prod_u\alpha_u^{v_p(t_u)}$, each $I$ contributes
\[
  p^{N(I)}\delta_{B_m}(p^{\1_I})^{1/2}\prod_{u\in I}\alpha_u
  = p^{N(I)-\frac{1}{2}\sum_{u\in I}(m+1-2u)}\prod_{u\in I}\alpha_u
  = p^{r(m-r)/2}\prod_{u\in I}\alpha_u.
\]
Summing over $I$ proves~(i) (including $r=m$). Expanding $P_1,P_2$ in monomials $\prod_r e_r^{\beta_r}$ with $\sum r\beta_r=v_p(a)$ or $v_p(d)$, taking convolutions, and applying the adjugate formula proves~(ii).
\end{proof}

\begin{proposition}\label{prop:geom}
Let $(S,\mathbf{b},\mathbf{h})$ be admissible of level $Q$, put $D=D(\mathbf{h})$, and take $P_1,P_2,a,d$ as in Lemma~\ref{lem:hecke-lifts}(ii). Fix $g_1,g\in C_c^\infty(G(\R))$ (extending the tensor notation of Definition~\ref{def:admissible}(iii) to these functions). If a double coset $N(\Q)twN(\Q)$ with $w\neq 1$ contributes to $\cJ(b_{g_1,\mathbf{b},P_1}*b_{g,\mathbf{b},P_2}^*)$, then
\begin{equation}\label{eq:geom-bounds}
  \frac{Q}{D}\ll_{g_1,g} a^{1/m}d^{1-1/m}, \qquad
  \frac{Q}{D}\ll_{g_1,g} d^{1/m}a^{1-1/m},
\end{equation}
where the implied constants depend only on a compact set containing $(\supp g_1)(\supp g)^{-1}$. In particular, $ad\gg_{g_1,g}(Q/D)^2$, and when $d=1$ we have $a\gg_{g_1,g}(Q/D)^m$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:bruhat}, some $\gamma=tw$ with $w\neq 1$ satisfies~\eqref{eq:relevant}, and there exist $u,v\in N(\A)$ such that $u\gamma v\in\supp(b_{g_1,\mathbf{b},P_1}*b_{g,\mathbf{b},P_2}^*)$. Choose a rational lift $\wt\gamma\in G_m(\Q)$. By~\eqref{eq:local-support} at $p\in S$ and Lemma~\ref{lem:hecke-lifts}(ii) at $p\notin S$, at every finite prime $p$ the matrix $u_p\wt\gamma v_p$ is a scalar multiple of a lift of determinant valuation $v_p(a/d)$. Hence $v_p(\det\wt\gamma)\equiv v_p(a/d)\pmod m$ for all primes $p$, so $|\det\wt\gamma|/(a/d)$ is an $m$-th power in $\Q_{>0}$. Rescaling by a single rational scalar produces a lift $\gamma=tw\in G_m(\Q)$ with $|\det\gamma|=a/d$, so that at each finite prime $p$ the lift $u_p\gamma v_p$ differs from the chosen local lift by a scalar in $\Z_p^\times$.

With $i,j<m$ as in~\eqref{eq:row-pivots},~\eqref{eq:local-support} gives $p^{h_p}t_m, p^{h_p}t_j^{-1}\in p^{v_p(Q)}\Z_p$ for $p\in S$, while Lemma~\ref{lem:hecke-lifts}(ii) gives $dt_m, at_j^{-1}\in\Z_p$ for $p\notin S$. Thus
\[
  dDt_m,\; aDt_j^{-1}\in Q\Z\setminus\{0\}.
\]
At infinity, $(a/d)^{-1/m}u_\infty\gamma v_\infty$ has absolute determinant $1$ and projects into $\supp(g_1*g^*)\subseteq(\supp g_1)(\supp g)^{-1}$. The preimage of the latter compact set in $\{M\in G_m(\R):|\det M|=1\}$ is compact (being a two-to-one cover). Applying~\eqref{eq:row-pivots} yields
\[
  \frac{Q}{dD}\le |t_m|\ll_{g_1,g}(a/d)^{1/m}, \qquad
  \frac{Q}{aD}\le |t_j^{-1}|\ll_{g_1,g}(d/a)^{1/m},
\]
which gives~\eqref{eq:geom-bounds}. Multiplying the two inequalities, or setting $d=1$ in the first, yields the final assertions.
\end{proof}

When $g_1=D_F g$, we may take the compact set $(\supp g)(\supp g)^{-1}$ independently of $F$; when $g_1=g*h$ for a fixed $h$, we may take $(\supp g)(\supp h)(\supp g)^{-1}$.

For the identity orbit $\gamma=1$, since $N_1=N$,~\eqref{eq:unfolded} gives $\cJ_1(f)=\int_{N(\A)}f(u)\psi(u)\dd u$. For pure tensors $P_1$ and $P_2$, the contribution of the identity orbit factors over the places; the general case follows by sesquilinearity. At infinity, for bi-$K_\infty$-invariant functions we may replace $\psi_\infty$ by $\ov{\psi_\infty}$; at $p\in S$ the factor is $\cO_p(f_p)$; at $p\notin S$ we evaluate it by the next lemma.

\begin{lemma}\label{lem:compact}
At a finite prime $p$, for symmetric polynomials $P_1,P_2$ in the local Satake parameters,
\begin{equation}\label{eq:compact-orbital}
  \cO_p(H_{P_1}*H_{P_2}^*) = \int_{\SU(m)} P_1(z)\ov{P_2(z)}\dd z,
\end{equation}
where $\dd z$ is Haar probability measure on $\SU(m)$.
\end{lemma}
\begin{proof}
Working over $\Q_p$, define $(\cW H)(y)=\int_{N(\Q_p)}H(uy)\psi_p(u)\dd u$. Expanding the convolution and integrating first over $N(\Q_p)$ gives
\[
  \cO_p(H_{P_1}*H_{P_2}^*) = \int_{N(\Q_p)\backslash G(\Q_p)} (\cW H_{P_1})(y)\ov{(\cW H_{P_2})(y)}\dd\dot y.
\]
Left $(N(\Q_p),\psi_p^{-1})$-equivariance and right $K_p$-invariance restrict $\cW H_{P_1}$ to representatives $t_\lambda=\diag(p^{\lambda_1},\ldots,p^{\lambda_m})$ with $\lambda_1\ge\cdots\ge\lambda_m=0$. For $z\in\SU(m)$, let $W_z$ be the spherical $(N(\Q_p),\psi_p)$-Whittaker function whose Satake parameters are the eigenvalues of $z$ and $W_z(1)=1$. Unfolding without conjugation gives
\[
  \int_{N(\Q_p)\backslash G(\Q_p)}(\cW H_{P_1})(y)W_z(y)\dd\dot y
  = \int_{G(\Q_p)}H_{P_1}(y)W_z(y)\dd y = P_1(z).
\]
By the Casselman--Shalika formula~\cite{CS} and~\eqref{eq:iwasawa-mass}, $W_z(t_\lambda)=\delta_B(t_\lambda)^{1/2}s_\lambda(z)$ and the coset $N(\Q_p)t_\lambda K_p$ has mass $\delta_B(t_\lambda)^{-1}$, so
\[
  P_1(z) = \sum_{\lambda_1\ge\cdots\ge\lambda_m=0} \delta_B(t_\lambda)^{-1/2}(\cW H_{P_1})(t_\lambda)\,s_\lambda(z),
\]
a finite sum. Orthonormality of the irreducible characters $s_\lambda$ on $\SU(m)$ proves~\eqref{eq:compact-orbital}.
\end{proof}

\begin{theorem}\label{thm:trace}
Let $(S,\mathbf{b},\mathbf{h})$ be admissible of level $Q$ with $D=D(\mathbf{h})$, and let $P_1,P_2,a,d$ be as in Lemma~\ref{lem:hecke-lifts}(ii). Fix $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ and a symmetric polynomial $F$ on $\C^m$. There exists a constant $C_g>0$, depending only on $g$ and $m$, such that whenever
\begin{equation}\label{eq:trace-range}
  \frac{Q}{D} > C_g\min\bigl\{a^{1/m}d^{1-1/m},\, d^{1/m}a^{1-1/m}\bigr\},
\end{equation}
we have
\begin{equation}\label{eq:trace}
  \int F(\nu_\Pi)P_1(\Pi)\ov{P_2(\Pi)}\dd\mu_{g,\mathbf{b}}(\Pi)
  = \cB_F(g)\left(\prod_{p\in S}\cO_p(f_p)\right)\E_*^{(S)}[P_1\ov{P_2}].
\end{equation}
In particular, for bounded $D$ this identity holds termwise whenever $ad=o(Q^2)$, or whenever $d=1$ and $a=o(Q^m)$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:pretrace} with $g_1=D_F g$. Taking $C_g$ to be the maximum of the two implied constants in~\eqref{eq:geom-bounds} for the compact set $(\supp g)(\supp g)^{-1}$, Proposition~\ref{prop:geom} eliminates all non-identity orbits under~\eqref{eq:trace-range}, while~\eqref{eq:BF} and Lemma~\ref{lem:compact} evaluate the identity orbit.
\end{proof}

\begin{corollary}\label{cor:heightmass}
For every fixed integer $r\ge 0$ and all $Q\ge 1$,
\begin{equation}\label{eq:heightmass}
  \int \htop(\nu_\Pi)^r\dd\mu_Q(\Pi) \ll_{r,g} I_m(Q).
\end{equation}
\end{corollary}
\begin{proof}
By~\eqref{eq:height}, $\htop^r$ agrees with a symmetric polynomial on $\Omega_{\sph}$. Taking $a=d=D=1$ in Theorem~\ref{thm:trace} gives $\int\htop(\nu_\Pi)^r\dd\mu_Q(\Pi)=\cB_{\htop^r}(g)I_m(Q)$ for all sufficiently large $Q$. For the finitely many smaller $Q$, the integral is finite by Lemma~\ref{lem:pretrace} with $g_1=D_{\htop^r}g$ and $P_1=P_2=1$.
\end{proof}

\section{Local test functions and the contribution of oldforms}\label{sec:old}

The operator $\pi(E_{p,e})$ projects onto $V_e$, retaining oldforms arising from smaller conductors. For large $p$, the contribution of oldforms to $\cO_p(E_{p,e})$ is $O_m(p^{1-m}I_{m,p}(e))$. For small $p$, we assemble the level-raising maps from level $p^{e-1}$ to level $p^e$ defined below into a single map $\cD:\bigoplus_{j=0}^{m-1}V_{e-1}\to V_e$, whose image is the space of oldforms at level $p^e$, so that on $V_e$ the test function $\cG_{p,e}$ acts by the positive self-adjoint operator $\cD\cD^*$. If $c(\pi)=e$, then $V_{e-1}=0$ and $\cG_{p,e}$ vanishes on the new line. If $c(\pi)<e$, we use the character expansion in the Kirillov model (Lemma~\ref{lem:kirillov}) to construct in Lemma~\ref{lem:gap} a right inverse to $\cD$ with norm bounded in terms of $m$ and $p$ alone under~\eqref{eq:lrs}, yielding a positive lower bound for $\cG_{p,e}|_{V_e}$ uniform in $e$.

\subsection{Level-raising operators and the Kirillov model}\label{subsec:old-operator}

Throughout Sections~\ref{subsec:old-operator}--\ref{subsec:local-plancherel}, we fix a finite prime $p$ and work locally on $G(\Q_p)$, writing $l=m-1$, $H=\GL_l$, $K_H=\GL_l(\Z_p)$, and $V_e=\pi^{K_1(p^e)}=\pi^{K_0(p^e)}$ for any representation $\pi$ of $G(\Q_p)$.

\begin{definition}\label{def:old-filter}
\textup{(i)} Embedding $H(\Q_p)$ into $G(\Q_p)$ via $\iota(h)=\diag(h,1)$, regard the measures
\begin{equation}\label{eq:Tj}
  T_{p,j}(h)\dd h = p^{-j(l-j)/2}\1_{K_H\diag(p^{-1}I_j,I_{l-j})K_H}(h)\dd h, \qquad 0\le j\le l,
\end{equation}
as compactly supported Radon measures on $G(\Q_p)$. In particular, $T_{p,0}$ is Haar probability measure on $\iota(K_H)$. We use the same notation for a measure and its convolution action on $\pi$.

\smallskip
\textup{(ii)} For each integer $e\ge 1$, define the self-adjoint test function
\begin{equation}\label{eq:Gpe}
  \cG_{p,e} = E_{p,e}*\left(\sum_{j=0}^l T_{p,j}*E_{p,e-1}*T_{p,j}^*\right)*E_{p,e}.
\end{equation}

\smallskip
\textup{(iii)} Put $C_{m,p}=\sum_{j=0}^l\|T_{p,j}\|_{\TV}^2>0$, where $\|T_{p,j}\|_{\TV}=\int_{H(\Q_p)}T_{p,j}(h)\dd h$. For each integer $J\ge 1$, define the bi-$K_0(p^e)$-invariant test functions
\begin{equation}\label{eq:filter}
  b_{p,e}^{(J)} = \bigl(E_{p,e}-C_{m,p}^{-1}\cG_{p,e}\bigr)^{*J}, \qquad
  f_{p,e}^{(J)} = b_{p,e}^{(J)}*(b_{p,e}^{(J)})^* = \bigl(E_{p,e}-C_{m,p}^{-1}\cG_{p,e}\bigr)^{*2J}.
\end{equation}
The last equality follows from $E_{p,e}^*=E_{p,e}$ and $\cG_{p,e}^*=\cG_{p,e}$.
\end{definition}

\begin{lemma}\label{lem:level-raise}
Let $e,J\ge 1$.

\smallskip
\textup{(i)} For every smooth representation $\pi$ of $G(\Q_p)$ and every $0\le j\le l$, we have $T_{p,j}V_{e-1}\subset V_e$.

\smallskip
\textup{(ii)} Every element of $\supp f_{p,e}^{(J)}$ admits a lift $x\in G_m(\Q_p)$ with $v_p(\det x)=0$ satisfying~\eqref{eq:local-support} for both $y=x$ and $y=x^{-1}$ with $v_p(Q)=e$ and $h_p=2J$.
\end{lemma}
\begin{proof}
Every $k=\left(\begin{smallmatrix}A&v\\ p^e w&d\end{smallmatrix}\right)\in\wt K_{m,0}(p^e)$ has $d\in\Z_p^\times$ and $A\in K_H$ (since $e\ge 1$), and factors as
\[
  k = \begin{pmatrix}I_l & vd^{-1}\\ 0 & 1\end{pmatrix}
      \begin{pmatrix}A-vd^{-1}p^e w & 0\\ 0 & d\end{pmatrix}
      \begin{pmatrix}I_l & 0\\ d^{-1}p^e w & 1\end{pmatrix}.
\]
The middle matrix lies in $\iota(K_H)$ modulo the center. Thus $K_0(p^e)$ is generated by $\iota(K_H)$ and the upper and lower block unipotent matrices $n^+(u)=\left(\begin{smallmatrix}I_l&u\\ 0&1\end{smallmatrix}\right)$ and $n^-(p^e w)=\left(\begin{smallmatrix}I_l&0\\ p^e w&1\end{smallmatrix}\right)$ with $u,w$ integral. Any vector in $T_{p,j}V_{e-1}$ is fixed by $\iota(K_H)$. For $h\in\supp T_{p,j}$, both $h^{-1}$ and $ph$ lie in $M_l(\Z_p)$, so
\[
  \iota(h)^{-1}n^+(u)\iota(h) = n^+(h^{-1}u), \qquad
  \iota(h)^{-1}n^-(p^e w)\iota(h) = n^-(p^{e-1}w(ph))
\]
both belong to $K_0(p^{e-1})$, proving~(i).

For~(ii), the set $M_e=\{M\in M_m(\Z_p):M_{mj}\in p^e\Z_p\ (1\le j<m)\}$ is a subring of $M_m(\Z_p)$ containing $\wt K_{m,0}(p^e)$. An element of $\supp\cG_{p,e}$ lifts to $x_1=k_1\iota(h_1)k_0\iota(h_2)k_2$ with $k_1,k_2\in\wt K_{m,0}(p^e)$, $k_0\in\wt K_{m,0}(p^{e-1})$, and $h_1,h_2^{-1}\in\supp T_{p,j}$. Here $v_p(\det h_1)=-j$ and $v_p(\det h_2)=j$, so $v_p(\det x_1)=0$, and $ph_1, h_2\in M_l(\Z_p)$ gives $px_1\in M_m(\Z_p)$. Writing $k_0=\left(\begin{smallmatrix}A_0&v_0\\ p^{e-1}w_0&d_0\end{smallmatrix}\right)$ and $(p^e w_1,d_1)$ for the last row of $k_1$, before right multiplication by $k_2$ the bottom row is
\[
  \bigl(p^{e-1}(w_1(ph_1)A_0 h_2+d_1 w_0 h_2),\; p^{e-1}w_1(ph_1)v_0+d_1 d_0\bigr)\in p^{e-1}\Z_p^l\times\Z_p.
\]
Right multiplication by $k_2$ preserves $p^{e-1}\Z_p^l\times\Z_p$, so $px_1\in M_e$. Since $\cG_{p,e}^*=\cG_{p,e}$, also $px_1^{-1}\in M_e$. Expanding~\eqref{eq:filter}, every element of $\supp f_{p,e}^{(J)}$ is a product of at most $2J$ factors from $\supp\cG_{p,e}$ and factors in $\wt K_{m,0}(p^e)\subset M_e$. Closure of $M_e$ under multiplication yields $p^{2J}x, p^{2J}x^{-1}\in M_e$ with $v_p(\det x)=0$.
\end{proof}

\begin{lemma}\label{lem:kirillov}
Let $\pi$ be a generic irreducible unitary representation of $G(\Q_p)$ of conductor exponent $c=c(\pi)$ satisfying~\eqref{eq:lrs}, identified with $\cW(\pi,\psi_p)$.

\smallskip
\textup{(i)} For $W\in\pi^{\iota(K_H)}$, define
\begin{equation}\label{eq:kirillov}
  (\cT W)(z) = \sum_{\substack{\lambda\in\Z^l\\ \lambda_1\ge\cdots\ge\lambda_l}}
  \delta_{B_l}(p^\lambda)^{-1/2} W(\diag(p^\lambda,1))\,s_\lambda(z), \qquad z\in\UU(l),
\end{equation}
where $s_\lambda(z)=(\det z)^{\lambda_l}s_{\lambda-\lambda_l(1,\ldots,1)}(z)$. The series converges in $L^2(\UU(l),\dd z)$ (for Haar probability measure $\dd z$), and $\cT$ is an isometry for $\|\cdot\|_{0,p}$.

\smallskip
\textup{(ii)} For every $W\in\pi^{\iota(K_H)}$ and $0\le j\le l$,
\[
  \cT(T_{p,j}W)(z) = e_j(z)\,(\cT W)(z),
\]
where $e_j(z)$ is the $j$-th elementary symmetric polynomial in the eigenvalues of $z$ (with $e_0=1$).

\smallskip
\textup{(iii)} Write $\alpha=(\alpha_1,\ldots,\alpha_m)$ for the parameters of $L_p(s,\pi)$ and set
\[
  \Upsilon_\pi(z) = \prod_{i=1}^m\prod_{b=1}^l (1-p^{-1/2}\alpha_i z_b)^{-1}.
\]
Both $\Upsilon_\pi$ and $\Upsilon_\pi^{-1}$ are bounded on $\UU(l)$ in terms of $m$ and $p$ alone. For every integer $t\ge 0$, setting $\cR_t=\{\lambda\in\Z^l : t\ge\lambda_1\ge\cdots\ge\lambda_l\ge 0\}$, we have
\begin{equation}\label{eq:rectangle}
  \cT V_{c+t} = \Upsilon_\pi\cdot\Span\{s_\lambda : \lambda\in\cR_t\}.
\end{equation}
\end{lemma}
\begin{proof}
Restricting $W$ to $H(\Q_p)$ via $h\mapsto W(\iota(h))$, left $(N_H(\Q_p),\psi_p)$-equivariance and right $K_H$-invariance restrict support to dominant weights $\lambda_1\ge\cdots\ge\lambda_l$ (retaining $\lambda_l$ since scalar matrices in $H$ do not act trivially under $\iota$). By~\eqref{eq:iwasawa-mass} and~\eqref{eq:raw-norm},
\[
  \|W\|_{0,p}^2 = \sum_{\lambda_1\ge\cdots\ge\lambda_l}\delta_{B_l}(p^\lambda)^{-1}|W(\diag(p^\lambda,1))|^2,
\]
and orthonormality of the irreducible characters $s_\lambda$ on $\UU(l)$ proves~(i).

For~(ii), assume first that $h\mapsto W(\iota(h))$ has compact support modulo $N_H(\Q_p)$. Let $W_{z,\psi_p^{-1}}$ be the normalized spherical $(N_H(\Q_p),\psi_p^{-1})$-Whittaker function on $H(\Q_p)$ with parameters the eigenvalues of $z$. By Casselman--Shalika~\cite{CS}, $W_{z,\psi_p^{-1}}(p^\lambda)=\delta_{B_l}(p^\lambda)^{1/2}s_\lambda(z)$ for dominant $\lambda$, so
\[
  (\cT W)(z) = \int_{N_H(\Q_p)\backslash H(\Q_p)} W(\iota(h))\,W_{z,\psi_p^{-1}}(h)\dd\dot h.
\]
Replacing $W$ by $T_{p,j}W$ and changing variables $h'=hg$ moves the normalized Hecke operator attached to the inverse double coset $K_H\diag(pI_j,I_{l-j})K_H$ onto $W_{z,\psi_p^{-1}}$, whose eigenvalue is $e_j(z)$ by Lemma~\ref{lem:hecke-lifts}(i) in rank $l$ (and trivially for $j=0$). For general $W\in\pi^{\iota(K_H)}$, truncating the restriction to finitely many double cosets in~\eqref{eq:kirillov} produces elements of the Kirillov model~\cite[\S3.5]{JN} (averaged over $K_H$) approximating $W$ in $\|\cdot\|_{0,p}$; boundedness of convolution by $T_{p,j}$ and multiplication by $e_j$ extends~(ii) by continuity.

For~(iii),~\eqref{eq:lrs} gives $(1+p^{-\delta_m})^{-ml}\le |\Upsilon_\pi(z)|\le (1-p^{-\delta_m})^{-ml}$. For the local newvector $W^\circ\in V_c$ with $W^\circ(1)=1$, Miyauchi's formula~\cite[Theorem~4.1]{Miy} and the Cauchy identity yield
\[
  (\cT W^\circ)(z) = \sum_{\ell(\lambda)\le l} p^{-|\lambda|/2}s_\lambda(\alpha)s_\lambda(z) = \Upsilon_\pi(z).
\]
For $\lambda\in\cR_t$, the dual Jacobi--Trudi identity $s_\lambda=\det(e_{\lambda'_i-i+j})_{1\le i,j\le\lambda_1}$ (with $e_0=1$ and $e_k=0$ for $k<0$ or $k>l$) expresses $s_\lambda$ as a polynomial of degree at most $t$ in $e_0,\ldots,e_l$. By~(ii) and Lemma~\ref{lem:level-raise}(i), applying the corresponding operators to $W^\circ$ shows that $\Upsilon_\pi s_\lambda\in\cT V_{c+t}$. Since $\Upsilon_\pi$ has no zeros, these $|\cR_t|=\binom{t+l}{l}$ functions are linearly independent, and Lemma~\ref{lem:reeder}(i) gives $\dim V_{c+t}=\binom{t+l}{l}$, establishing~\eqref{eq:rectangle}.
\end{proof}

\begin{lemma}\label{lem:gap}
There exists a constant $0<c_{m,p}\le C_{m,p}$ depending only on $m$ and $p$ with the following properties.

\smallskip
\textup{(i)} On every unitary representation of $G(\Q_p)$, $0\le\cG_{p,e}\le C_{m,p}E_{p,e}$. If $\pi$ is generic irreducible unitary with $c(\pi)=e$, then $\cG_{p,e}$ vanishes on $\pi$.

\smallskip
\textup{(ii)} If $\pi$ is as in Lemma~\ref{lem:kirillov} and $c(\pi)<e$, then
\begin{equation}\label{eq:gap}
  c_{m,p}\Id \le \cG_{p,e}\big|_{V_e} \le C_{m,p}\Id.
\end{equation}

\smallskip
\textup{(iii)} Set $\rho_{m,p}=1-c_{m,p}/C_{m,p}\in[0,1)$. On every unitary representation, $0\le f_{p,e}^{(J)}\le E_{p,e}$. On $V_e$, the operator $f_{p,e}^{(J)}$ acts as $\Id$ when $c(\pi)=e$ and has operator norm at most $\rho_{m,p}^{2J}$ under the hypotheses of~\textup{(ii)}.
\end{lemma}
\begin{proof}
In~\eqref{eq:Gpe}, the $j$-th summand is $B_j B_j^*$ with $B_j=E_{p,e}T_{p,j}E_{p,e-1}$, and $\|B_j B_j^*\|\le\|T_{p,j}\|_{\TV}^2$. When $c(\pi)=e$, $V_{e-1}=0$, proving~(i).

For~(ii), set $t=e-c(\pi)\ge 1$ and work with $\|\cdot\|_{0,p}$ (which differs from $\|\cdot\|_\pi$ by a scalar). By Lemma~\ref{lem:level-raise}(i), the map
\[
  \cD:\bigoplus_{j=0}^l V_{e-1}\longrightarrow V_e, \qquad
  (v_0,\ldots,v_l)\longmapsto\sum_{j=0}^l T_{p,j}v_j
\]
has adjoint $\cD^*v=(E_{p,e-1}T_{p,j}^*v)_{0\le j\le l}$ and satisfies $\cG_{p,e}|_{V_e}=\cD\cD^*$. Set $\cW_r=\Span\{s_\lambda:\lambda\in\cR_r\}$. Applying $\cT$ and dividing by $\Upsilon_\pi$, it suffices to construct a bounded linear map $\wt\cR:\cW_t\to\bigoplus_{j=0}^l\cW_{t-1}$ with $\sum_{j=0}^l e_j(\wt\cR f)_j=f$ and norm bounded solely in terms of $l$.

Denote inclusion into the $j$-th summand by $\iota_j$. If $\lambda_1<t$, set $\wt\cR s_\lambda=\iota_0(s_\lambda)$. Otherwise, let $b\in\{1,\ldots,l\}$ be the number of positive parts of $\lambda$ and put $\mu=\lambda-(1^b)\in\cR_{t-1}$. By Pieri's rule,
\[
  e_b s_\mu = s_\lambda + \sum_{\lambda'\neq\lambda} s_{\lambda'},
\]
where $\lambda'$ runs over partitions obtained from $\mu$ by adding a vertical strip of size $b$ in at most $l$ rows. Every such $\lambda'$ lies in $\cR_t$, and the unique strip contained in the first $b$ rows recovers $\lambda$, so every $\lambda'\neq\lambda$ either has $\lambda'_1<t$ or has $\lambda'_1=t$ and more than $b$ positive parts. Descending induction on $b$ therefore defines
\[
  \wt\cR s_\lambda = \iota_b(s_\mu) - \sum_{\lambda'\neq\lambda}\wt\cR s_{\lambda'},
\]
which satisfies $\sum_{j=0}^l e_j(\wt\cR s_\lambda)_j=s_\lambda$. The recursion terminates in at most $l$ steps, with at most $\binom{l}{b}\le 2^l$ branches per step and each coordinate changing by at most $1$ per step. Thus a matrix entry between $\lambda$ and $(j,\nu)$ in the orthonormal Schur bases is nonzero only when $|\lambda_i-\nu_i|\le l$ for every $i$, and is $O_l(1)$. By Schur's test, $\|\wt\cR\|_{\op}\le K_l$ uniformly in $t$.

With $M_{\Upsilon_\pi}$ denoting multiplication by $\Upsilon_\pi$, the map $\cR=\cT^{-1}M_{\Upsilon_\pi}\wt\cR M_{\Upsilon_\pi}^{-1}\cT$ is a right inverse to $\cD$ satisfying $\|\cR\|_{\op}\le\|\Upsilon_\pi\|_\infty\|\Upsilon_\pi^{-1}\|_\infty K_l\le c_{m,p}^{-1/2}$ by Lemma~\ref{lem:kirillov}(iii). For every $v\in V_e$,
\[
  \|v\|_{0,p}^2 = \langle v,\cD\cR v\rangle_{0,p} = \langle\cD^*v,\cR v\rangle_{0,p}
  \le \|\cD^*v\|_{0,p}\|\cR\|_{\op}\|v\|_{0,p},
\]
whence $\langle\cG_{p,e}v,v\rangle_{0,p}=\|\cD^*v\|_{0,p}^2\ge c_{m,p}\|v\|_{0,p}^2$, proving~\eqref{eq:gap}. Applying~\eqref{eq:filter} on $V_e$ and its orthogonal complement gives~(iii).
\end{proof}

\subsection{A local Whittaker integral and Plancherel inversion}\label{subsec:local-plancherel}

To evaluate $\cO_p(f_{p,e}^{(J)})$, we use a uniform truncated version of the Lapid--Mao local Whittaker identity~\cite[Lemma~4.4]{LM}, since the same truncation must hold simultaneously for every representation in the Plancherel integral.

\begin{lemma}\label{lem:local-whittaker}
Set
\[
  \kappa_{m,p} = \prod_{j=1}^{m-1}(1-p^{-j})^{-1}, \qquad
  S(i,j) = \sum_{s=i}^{j-1} 4^s.
\]
For each integer $R\ge 1$, define
\[
  N(R) = \{u\in N(\Q_p) : u_{ij}\in p^{-RS(i,j)}\Z_p \text{ for } 1\le i<j\le m\}.
\]
For every generic irreducible unitary representation $\pi$ of $G(\Q_p)$, every $e\ge 0$, every $W\in V_e\subset\cW(\pi,\psi_p)$, and every $R\ge 1$,
\begin{equation}\label{eq:local-whittaker}
  \int_{N(R)} \langle\pi(u)W,W\rangle_{0,p}\ov{\psi_p(u)}\dd u = \kappa_{m,p}|W(1)|^2.
\end{equation}
\end{lemma}
\begin{proof}
Since $S(i,k)+S(k,j)=S(i,j)$ for $i<k<j$, $N(R)$ is a compact open subgroup of $N(\Q_p)$. Let $N_r(R)$ denote its upper-left $r\times r$ block. For $1\le r\le l$ and integers $a\ge 0$, put
\[
  W_r(h) = W(\diag(h,I_{m-r})), \qquad
  I_{r,a} = \int_{N_r(\Q_p)\backslash G_r(\Q_p)} |W_r(h)|^2|\det h|_p^{-a}\dd\dot h,
\]
and let $\mathbf{e}_r=(0,\ldots,0,1)\in\Q_p^r$. Write $u\in N_{r+1}(R)$ as $u=\left(\begin{smallmatrix}u'&v\\ 0&1\end{smallmatrix}\right)$ with $u'\in N_r(R)$ and $v_i\in p^{-RS(i,r+1)}\Z_p$. Assuming $I_{r,a}<\infty$, consider
\begin{equation}\label{eq:Jra}
  J_{r,a} = \int_{N_{r+1}(R)}\left(\int_{N_r(\Q_p)\backslash G_r(\Q_p)}
  W_r(hu')\ov{W_r(h)}\psi_p((\mathbf{e}_r h-\mathbf{e}_r)v)|\det h|_p^{-a}\dd\dot h\right)
  \ov{\psi_p(u')}\dd u'\dd v.
\end{equation}
At $r=l$, we have $I_{l,0}=\|W\|_{0,p}^2<\infty$, and $\diag(h,1)u=\left(\begin{smallmatrix}I_l&hv\\ 0&1\end{smallmatrix}\right)\diag(hu',1)$ shows that the left-hand side of~\eqref{eq:local-whittaker} equals $J_{l,0}$. We prove that $J_{r,a}=(1-p^{-r})^{-1}J_{r-1,a+1}$ and $I_{r-1,a+1}<\infty$ for $r\ge 2$.

Right translation by $u'$ preserves $\dd\dot h$ and $|\det h|_p^{-a}$, so Cauchy--Schwarz bounds the integral of the absolute value of the inner integrand in~\eqref{eq:Jra} by $I_{r,a}$. Integrating first in $v$ yields $\prod_{i=1}^r p^{RS(i,r+1)}$ times the indicator of
\begin{equation}\label{eq:y-ball}
  y = \mathbf{e}_r h \in \mathbf{e}_r + \prod_{i=1}^r p^{RS(i,r+1)}\Z_p,
\end{equation}
whose additive volume is the reciprocal of that factor. When $r=1$,~\eqref{eq:y-ball} says $h=t\in 1+p^{4R}\Z_p$, so $|t|_p=1$ and $\diag(t,I_{m-1})$ fixes $W$; since $\dd^\times t=(1-p^{-1})^{-1}|t|_p^{-1}\dd t$ by~\eqref{eq:glq-haar}, this gives $J_{1,a}=(1-p^{-1})^{-1}|W(1)|^2$.

Now suppose $r\ge 2$. Write $y=(v_0,t)$ with $t\in 1+p^{R4^r}\Z_p$, and set $s_y=\left(\begin{smallmatrix}I_{r-1}&0\\ v_0&t\end{smallmatrix}\right)$. The decomposition
\[
  h = \begin{pmatrix}I_{r-1}&x\\ 0&1\end{pmatrix}\begin{pmatrix}h'&0\\ 0&1\end{pmatrix}s_y
  = \begin{pmatrix}h'+xv_0 & xt\\ v_0 & t\end{pmatrix}
\]
has additive Jacobian $|t|_p^{r-1}$ and $\det h=t\det h'$. By~\eqref{eq:glq-haar}, factoring out $x$ and $N_{r-1}$ gives
\begin{equation}\label{eq:haar-step}
  \dd\dot h = (1-p^{-r})^{-1}|\det h'|_p^{-1}|t|_p^{-1}\dd\dot h'\dd y.
\end{equation}
In the quotient integral we may take $x=0$, since $W_r(h)$ and $W_r(hu')$ acquire the same factor $\psi_p(x_{r-1})$ which cancels upon conjugation. Restricting $I_{r,a}<\infty$ to $y\in\mathbf{e}_r+p\Z_p^r$ (where $s_y\in\wt K_{r,p}$ fixes $W$ and $|t|_p=1$) yields $I_{r-1,a+1}<\infty$. Under~\eqref{eq:y-ball}, every entry of $s_y-I_r$ lies in $p^{R4^r}\Z_p$, while the entries of $(u')^{\pm 1}$ lie in $p^{-R\sum_{s=1}^{r-1}4^s}\Z_p$. Since $4^r-2\sum_{s=1}^{r-1}4^s=(4^r+8)/3>1$, both $s_y$ and $(u')^{-1}s_y u'$ lie in $\wt K_{r,p}$ and hence fix $W$ for every $e$. Thus, with $x=0$, $W_r(h)=W_{r-1}(h')$ and $W_r(hu')=W_r(\diag(h',1)u')$, independent of $y$. Integrating over~\eqref{eq:y-ball} cancels the volume from $v$, and~\eqref{eq:haar-step} yields $J_{r,a}=(1-p^{-r})^{-1}J_{r-1,a+1}$. Iterating down to $r=1$ gives~\eqref{eq:local-whittaker}.
\end{proof}

\begin{lemma}\label{lem:local-mass}
For $e\ge 1$, define
\begin{equation}\label{eq:dpe-def}
  d_{p,e} = \kappa_{m,p}\int_{c(\pi)=e}\beta_e^0(\pi)\dd\mu_{\Pl,p}(\pi).
\end{equation}

\smallskip
\textup{(i)} We have $d_{p,e}\gg_m I_{m,p}(e)$ and
\[
  0 \le I_{m,p}(e) - d_{p,e} \le \kappa_{m,p}I_{m,p}(e-1) \ll_m p^{1-m}I_{m,p}(e).
\]

\smallskip
\textup{(ii)} For every integer $J\ge 1$,
\begin{equation}\label{eq:local-diff}
  0 \le \cO_p\bigl(f_{p,e}^{(J)}\bigr) - d_{p,e} \le \rho_{m,p}^{2J}I_{m,p}(e).
\end{equation}
\end{lemma}
\begin{proof}
For $f\in\{E_{p,e}, f_{p,e}^{(J)}\}$, choose $R\ge\max(1,2J)$ so that $\supp f\cap N(\Q_p)\subset N(R)$ (using Lemma~\ref{lem:level-raise}(ii)). By the group Plancherel formula~\cite[Theorem~VIII.1.1]{Wal}, $f(u)=\int\tr(\pi(u^{-1})\pi(f))\dd\mu_{\Pl,p}(\pi)$. Since $0\le\pi(f)\le\pi(E_{p,e})$, we have $|\tr(\pi(u^{-1})\pi(f))|\le\dim V_e$, whose Plancherel integral equals $E_{p,e}(1)=I_{m,p}(e)<\infty$. Integrating against $\psi_p(u)$ over $N(R)$, interchanging integrals, substituting $u\mapsto u^{-1}$, diagonalizing $\pi(f)$ in a $\|\cdot\|_{0,p}$-orthonormal eigenbasis $\{W\}$ of $V_e$ with eigenvalues $\lambda_W(\pi(f))$, and invoking Lemma~\ref{lem:local-whittaker} yields
\begin{equation}\label{eq:local-inv}
  \cO_p(f) = \kappa_{m,p}\int\sum_W \lambda_W(\pi(f))|W(1)|^2\dd\mu_{\Pl,p}(\pi).
\end{equation}

For $f=E_{p,e}$, we have $\cO_p(E_{p,e})=I_{m,p}(e)$ and $\lambda_W=1$. Separating $c(\pi)=e$ from $c(\pi)<e$ and using $\beta_e^0(\pi)\le 1\le\dim V_{e-1}$ for $c(\pi)<e$ (Lemma~\ref{lem:eval}) gives
\[
  0 \le I_{m,p}(e)-d_{p,e}
  = \kappa_{m,p}\int_{c(\pi)<e}\beta_e^0(\pi)\dd\mu_{\Pl,p}(\pi)
  \le \kappa_{m,p}I_{m,p}(e-1) \ll_m p^{1-m}I_{m,p}(e)
\]
by~\eqref{eq:index-ratio}. For the lower bound in~(i), Lemma~\ref{lem:reeder}(i) gives $\dim V_e/\dim V_{e-1}=(e-c+m-1)/(e-c)\le m$ whenever $c=c(\pi)<e$, so
\[
  \int_{c(\pi)=e}\dd\mu_{\Pl,p}(\pi)
  \ge I_{m,p}(e) - mI_{m,p}(e-1)
  \ge (1-mp^{1-m})I_{m,p}(e) \ge \tfrac{1}{2}I_{m,p}(e)
\]
as $m\ge 4$ and $p\ge 2$. Since $\kappa_{m,p}\ge 1$ and $\beta_e^0(\pi)\ge (1-p^{-2\delta_m})^{m^2}\gg_m 1$ by Lemma~\ref{lem:eval}, we obtain $d_{p,e}\gg_m I_{m,p}(e)$.

Finally, for $f=f_{p,e}^{(J)}$, tempered representations satisfy~\eqref{eq:lrs}, so Lemma~\ref{lem:gap}(iii) gives $\lambda_W=1$ for $c(\pi)=e$ and $0\le\lambda_W\le\rho_{m,p}^{2J}$ for $c(\pi)<e$. Inserting this into~\eqref{eq:local-inv} gives $0\le\cO_p(f_{p,e}^{(J)})-d_{p,e}\le\rho_{m,p}^{2J}(I_{m,p}(e)-d_{p,e})$, proving~\eqref{eq:local-diff}.
\end{proof}

\subsection{Approximation to the spectrum of conductor \texorpdfstring{$Q$}{Q}}\label{subsec:pos-approx}

\begin{definition}\label{def:filtered-measure}
Fix $P_0\ge 2$ and an integer $J\ge 1$. For $S_Q$ as in~\eqref{eq:SQ}, define $\mathbf{b}^{(P_0,J)}=(b_p^{(P_0,J)})_{p\in S_Q}$ by
\[
  b_p^{(P_0,J)} = \begin{cases}
    b_{p,v_p(Q)}^{(J)}, & p\le P_0 \text{ and } p\mid Q,\\
    E_{p,v_p(Q)}, & \text{otherwise}.
  \end{cases}
\]
Write $f_p^{(P_0,J)}=b_p^{(P_0,J)}*(b_p^{(P_0,J)})^*$ and $\mu_{Q;P_0,J}=\mu_{g,\mathbf{b}^{(P_0,J)}}$ as in~\eqref{eq:parseval-measure}. Set
\begin{equation}\label{eq:Dm-E}
  D_m(Q) = \prod_{p^e\Vert Q} d_{p,e}, \qquad
  E(P_0,J) = \sum_{p\le P_0}\rho_{m,p}^{2J} + \sum_{p>P_0} p^{1-m}.
\end{equation}
\end{definition}

By Lemma~\ref{lem:level-raise}(ii), $(S_Q,\mathbf{b}^{(P_0,J)},\mathbf{h})$ is admissible of level $Q$ with $h_p=2J$ for $p\le P_0$, $p\mid Q$ and $h_p=0$ otherwise, so $D(\mathbf{h})\le(\prod_{p\le P_0}p)^{2J}$ independently of $Q$. Moreover, Lemma~\ref{lem:local-mass}(i) and $\sum_p p^{1-m}<\infty$ ($m\ge 4$) give $D_m(Q)\asymp_m I_m(Q)$ uniformly in $Q$.

\begin{proposition}\label{prop:old}
Fix $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$, $P_0\ge 2$, and $J\ge 1$.

\smallskip
\textup{(i)} On the generic spectrum, $0\le\mu_{Q;P_0,J}\le\mu_Q$, with equality on $\{C(\Pi)=Q\}$.

\smallskip
\textup{(ii)} For a fixed symmetric polynomial $F$ nonnegative on $\Omega_{\sph}$ and all sufficiently large $Q$ (depending on $g,P_0,J$),
\begin{align}
  \int F(\nu_\Pi)\dd\mu_{Q;P_0,J}(\Pi)
  &= \cB_F(g)D_m(Q) + O_{g,F,m}\bigl(I_m(Q)E(P_0,J)\bigr), \label{eq:old-main}\\
  \int_{C(\Pi)<Q} F(\nu_\Pi)\dd\mu_{Q;P_0,J}(\Pi)
  &\ll_{g,F,m} I_m(Q)E(P_0,J), \label{eq:old-tail}
\end{align}
where the implied constants are independent of $P_0$ and $J$.
\end{proposition}
\begin{proof}
For $p^e\Vert Q$ with $p\le P_0$, write $\pi=\Pi_p$ and represent $W\mapsto W(1)$ on $V_e$ by $\ell_e$ for the inner product of~\eqref{eq:norm-norm}, so $\|\ell_e\|_\pi^2=\beta_e(\pi)$. The local factor in Proposition~\ref{prop:global-norm}(ii) becomes
\[
  \sum_{W\in\cB_e}|(\pi(b_{p,e}^{(J)})W)(1)|^2
  = \|\pi(b_{p,e}^{(J)})^*\ell_e\|_\pi^2
  = \langle\pi(f_{p,e}^{(J)})\ell_e,\ell_e\rangle_\pi.
\]
By Lemma~\ref{lem:gap}(iii), this lies in $[0,\beta_e(\pi)]$, equals $\beta_e(\pi)$ when $c(\pi)=e$, and is at most $\rho_{m,p}^{2J}\beta_e(\pi)$ when $c(\pi)<e$, proving~(i).

For~\eqref{eq:old-main}, apply Theorem~\ref{thm:trace} with $P_1=P_2=1$ (valid once $Q/D(\mathbf{h})$ exceeds a threshold depending only on $g$). Setting $x_p=\cO_p(f_p^{(P_0,J)})/I_{m,p}(e)$ and $y_p=d_{p,e}/I_{m,p}(e)$ for $p^e\Vert Q$,~\eqref{eq:local-inv} and Lemma~\ref{lem:gap} give $0\le y_p\le x_p\le 1$, while Lemma~\ref{lem:local-mass} gives $x_p-y_p\le\rho_{m,p}^{2J}$ for $p\le P_0$ and $x_p-y_p\ll_m p^{1-m}$ for $p>P_0$. Telescoping gives $0\le\prod_{p\mid Q}x_p-\prod_{p\mid Q}y_p\le\sum_{p\mid Q}(x_p-y_p)\ll_m E(P_0,J)$, and multiplying by $\cB_F(g)I_m(Q)$ yields~\eqref{eq:old-main} (the extra prime $2$ when $2\nmid Q$ contributes $1$).

For~\eqref{eq:old-tail}, if $C(\Pi)<Q$, then $c(\Pi_p)<e$ for some $p^e\Vert Q$. When $p\le P_0$, we have $\dd\mu_{Q;P_0,J}\le\rho_{m,p}^{2J}\dd\mu_Q$ on $\{c(\Pi_p)<e\}$; since $0\le F(\nu)\ll_{F,m}\htop(\nu)^{k_F}$ for some integer $k_F\ge 0$, Corollary~\ref{cor:heightmass} bounds this part by $O_{g,F,m}(\rho_{m,p}^{2J}I_m(Q))$. When $p>P_0$, Proposition~\ref{prop:global-norm}(ii) and~\eqref{eq:beta-ratio} give $\dd\mu_{Q;P_0,J}\le\dd\mu_Q\ll_m\dd\mu_{Q/p}$ on $\{c(\Pi_p)<e\}$, whose contribution is $O_{g,F,m}(I_m(Q/p))=O_{g,F,m}(p^{1-m}I_m(Q))$ by Corollary~\ref{cor:heightmass} and~\eqref{eq:index-ratio}. Summing over $p\mid Q$ proves~\eqref{eq:old-tail}.
\end{proof}

\section{The continuous spectrum and the total weight at conductor \texorpdfstring{$Q$}{Q}}\label{sec:cont}

Fix $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$. We bound the contribution of the continuous spectrum with respect to $\mu_Q$, which suffices for every choice of $(P_0,J)$ since $0\le\mu_{Q;P_0,J}\le\mu_Q$. The obstruction is the presence of the factors $|L(1,\pi_i\times\wt\pi_j)|^{-2}$ in~\eqref{eq:A-Pi}--\eqref{eq:muQ-explicit}. We partition the inducing data into two nonempty sets so that $|L(1,\pi_i\times\wt\pi_j)|\ge Q^{-\kappa}$ for indices in different sets; each corresponding reciprocal square is then at most $Q^{2\kappa}$, while the factors with both indices in the same set enter $\cA(\Sigma_a)$ for the associated isobaric sum $\Sigma_a$.

\subsection{The archimedean parameters}\label{subsec:arch-params}

\begin{lemma}\label{lem:no-collision}
For every fixed $T>0$,
\begin{equation}\label{eq:no-collision}
  \lim_{\Delta\downarrow 0}\limsup_{Q\to\infty}
  \frac{1}{I_m(Q)}\int_{\substack{\htop(\nu_\Pi)\le T\\ \min_{i\neq j}|\nu_i-\nu_j|\le\Delta}}
  \dd\mu_Q(\Pi) = 0.
\end{equation}
\end{lemma}
\begin{proof}
Denote by $\eta_Q$ the pushforward of $I_m(Q)^{-1}\mu_Q$ under $\Pi\mapsto\nu_\Pi$. Given a test function $h\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$, apply Lemma~\ref{lem:pretrace} with $g_1=g*h$, $P_1=P_2=1$, and local test functions $E_{p,v_p(Q)}$ at the finite places. The support of $g_1*g^*$ is contained in the compact set $(\supp g)(\supp h)(\supp g)^{-1}$, so Proposition~\ref{prop:geom} leaves only the identity orbit for $Q$ sufficiently large in terms of $g$ and $h$, yielding
\begin{equation}\label{eq:etaQ-limit}
  \int_{\Omega_{\sph}}\cS h(\nu)\dd\eta_Q(\nu)
  = \int_{N(\R)}(g*h*g^*)(u)\ov{\psi_\infty(u)}\dd u.
\end{equation}
Set $W_g(y)=\int_{N(\R)}g(uy)\ov{\psi_\infty(u)}\dd u$, which is right $K_\infty$-invariant and compactly supported modulo $N(\R)$. Unfolding the right-hand side of~\eqref{eq:etaQ-limit} gives $\langle W_{g*h}, W_g\rangle$ in $L^2(N(\R)\backslash G(\R),\psi_\infty)^{K_\infty}$. Writing $h^\iota(t)=h(t^{-1})$, we have $W_{g*h}=R(h^\iota)W_g$ with spherical multiplier $\cS(h^\iota)(\nu)=\cS h(-\nu)$. Let $\lambda_g$ be the spectral measure of $W_g$ in the spherical Whittaker Plancherel formula~\cite[Theorem~6.3 and Corollary~6.4]{Wall} (using $G(\R)=G(\R)^0 K_\infty$ and $N(\R)\subset G(\R)^0$), and set $\mu_{\Wh,g}=(-\mathrm{id})_*\lambda_g$. Then~\eqref{eq:etaQ-limit} equals $\int\cS h(-\nu)\dd\lambda_g(\nu)=\int\cS h(\nu)\dd\mu_{\Wh,g}(\nu)$, where $\mu_{\Wh,g}$ is a finite positive measure of total mass $\|W_g\|_2^2=\cB(g)$ that is absolutely continuous with respect to Lebesgue measure on $(i\R)_0^m/S_m$, with $(i\R)_0^m=\{\nu\in(i\R)^m:\sum_j\nu_j=0\}$.

Since $\eta_Q(\Omega_{\sph})=\cB(g)$ for large $Q$, Lemma~\ref{lem:sw} implies $\int\phi\dd\eta_Q\to\int\phi\dd\mu_{\Wh,g}$ for every $\phi\in C_0(\Omega_{\sph})$. For the compact set
\[
  \cK_{T,\Delta} = \bigl\{\nu\in\Omega_{\sph} : \htop(\nu)\le T,\ \min_{i\neq j}|\nu_i-\nu_j|\le\Delta\bigr\},
\]
approximating $\1_{\cK_{T,\Delta}}$ from above in $C_0(\Omega_{\sph})$ gives $\limsup_{Q\to\infty}\eta_Q(\cK_{T,\Delta})\le\mu_{\Wh,g}(\cK_{T,\Delta})$. As $\Delta\downarrow 0$, the sets $\cK_{T,\Delta}$ decrease to a subset of the union of the hyperplanes $\nu_i=\nu_j$, which has $\mu_{\Wh,g}$-measure $0$.
\end{proof}

\subsection{A lower bound for a residue}\label{subsec:residue}

\begin{lemma}\label{lem:primesum}
Put $X_0=Q^{1/4}$, $\cP_Q=\{p\notin S_Q : X_0<p\le 2X_0\}$, $M_Q=|\cP_Q|$, and
\[
  D_\Pi(s) = L^{(2Q)}(s,\Pi\times\wt\Pi) = \sum_{n\ge 1}a_\Pi(n)n^{-s} \qquad (\Re s>1).
\]

\smallskip
\textup{(i)} For $Q$ sufficiently large, $M_Q\asymp X_0/\log X_0$ and
\begin{equation}\label{eq:primesum-var}
  \int\left|\sum_{p\in\cP_Q}\bigl(|\lambda_\Pi(p)|^2-1\bigr)\right|^2\dd\mu_Q(\Pi)
  \ll_g I_m(Q)M_Q.
\end{equation}
In particular, $\cE_{\pr}(Q)=\{\Pi : \sum_{p\in\cP_Q}|\lambda_\Pi(p)|^2<M_Q/2\}$ satisfies $\mu_Q(\cE_{\pr}(Q))\ll_g I_m(Q)/M_Q$.

\smallskip
\textup{(ii)} For every fixed integer $b\ge 1$ and all sufficiently large $Q$, if $\Pi\notin\cE_{\pr}(Q)$, then $a_\Pi(n)\ge 0$ for all $n\ge 1$ and, with $Y=X_0^b$,
\begin{equation}\label{eq:aPi-lower}
  \sum_{Y\le n\le 2^b Y} a_\Pi(n) \gg_b \frac{Y}{(\log Q)^b}.
\end{equation}
\end{lemma}
\begin{proof}
The estimate for $M_Q$ follows from the prime number theorem since $|S_Q|\ll\log Q$. Expanding~\eqref{eq:primesum-var}, every term has Hecke indices $a,d\le 4X_0^2$, so $ad\le 16Q=o(Q^2)$, and Theorem~\ref{thm:trace} applies termwise. Since $\E_*^{(S_Q)}[|\tr U_p|^2]=1$, off-diagonal pairs $p_1\neq p_2$ vanish while diagonal terms contribute $O_m(1)$, giving~\eqref{eq:primesum-var}. Chebyshev's inequality bounds $\mu_Q(\cE_{\pr}(Q))$.

At every $p\notin S_Q$, unitarity and the Cauchy identity give $a_\Pi(p^j)=\sum_{|\lambda|=j}|s_\lambda(\alpha(\Pi_p))|^2\ge 0$ and $a_\Pi(p)=|\lambda_\Pi(p)|^2$, so $a_\Pi(n)\ge 0$ by multiplicativity. By~\eqref{eq:lrs}, $|\lambda_\Pi(p)|^2\le m^2(2X_0)^{1-2\delta_m}=o(M_Q)$ on $\cP_Q$. Selecting $b$ distinct primes successively in $\cP_Q$ leaves sum at least $M_Q/3$ at each step; their product lies in $[Y,2^b Y]$ with $b!$ orderings, yielding $\sum_{Y\le n\le 2^b Y}a_\Pi(n)\ge (M_Q/3)^b/b!$.
\end{proof}

\begin{lemma}\label{lem:residue-lower}
Fix $T,\Delta>0$. There exists an integer $b=b(m)\ge 1$ such that for all sufficiently large $Q$, if $\Pi=\boxplus_{i=1}^k\pi_i$ lies in the continuous spectrum with $C(\Pi)\mid Q$, $\Pi\notin\cE_{\pr}(Q)$, and
\begin{equation}\label{eq:good-arch}
  \htop(\nu_\Pi)\le T, \qquad |\nu_i-\nu_j|\ge\Delta \quad (i\neq j),
\end{equation}
then there exists a nonnegative $\Phi_\Pi\in C_c^\infty(0,\infty)$ whose Mellin transform $\fM\Phi_\Pi$ cancels every pole of $L(s,\Pi\times\wt\Pi)$ on $\Re s=1$ other than $s=1$, satisfies $|(\fM\Phi_\Pi)^{(j)}(1)|\ll_{T,\Delta,m,j}1$, and satisfies, with $Y=Q^{b/4}$,
\begin{equation}\label{eq:res-lower}
  \Res_{s=1}\bigl(D_\Pi(s)Y^s\fM\Phi_\Pi(s)\bigr)
  \gg_{T,\Delta,m} \frac{Y}{(\log Q)^b}.
\end{equation}
\end{lemma}
\begin{proof}
Write $\pi_i=\sigma_i|\det|^{it_i}$ as in~\eqref{eq:isobaric}. If $\sigma_i\simeq\sigma_j$ with $i\neq j$, the multisets of archimedean $L$-function parameters of $\pi_i$ and $\pi_j$ satisfy $\nu_{\pi_j}=\nu_{\pi_i}+i(t_j-t_i)$, so~\eqref{eq:good-arch} forces $\Delta\le |t_j-t_i|\ll_m T^{m/2}$. In $L(s,\Pi\times\wt\Pi)=\prod_{i,j}L(s+i(t_i-t_j),\sigma_i\times\wt\sigma_j)$, the constituents $\pi_i$ are pairwise inequivalent by~\eqref{eq:good-arch}, so the pole at $s=1$ has order $k$ by~\cite[Lemma~4.1]{JN} (order at most $k$ suffices below), and the set $\cT$ of nonzero differences $t_j-t_i$ with $\sigma_i\simeq\sigma_j$ satisfies $|\cT|\le k(k-1)$ and $|\tau|\ge\Delta$ for every $\tau\in\cT$.

For $b$ to be chosen, fix a nonnegative $\Phi\in C_c^\infty(0,\infty)$ with $\Phi\ge 1$ on $[1,2^b]$, and set
\[
  \fM\Phi_\Pi(s) = \fM\Phi(s)\prod_{\tau\in\cT}\bigl(1+\exp(\pi(s-1)/|\tau|)\bigr)^{k^2}.
\]
Each pole $1+i\tau$ ($\tau\in\cT$) is canceled with multiplicity at least $k^2$. Expanding the product produces at most $2^{m^4}$ terms $e^{a(s-1)}\fM\Phi(s)$ (with $0\le a\le \pi m^4/\Delta$ and one term having $a=0$), each being the Mellin transform of $e^{-a}\Phi(xe^{-a})\ge 0$. Hence $\Phi_\Pi\ge\Phi$, $|(\fM\Phi_\Pi)^{(j)}(1)|\ll_{T,\Delta,m,j}1$, and $|\fM\Phi_\Pi(s)|\le 2^{m^4}|\fM\Phi(s)|$ on $\Re s\le 1$.

Mellin inversion and shifting to $\Re s=1-\delta_m$ gives
\begin{equation}\label{eq:mellin-shift}
  \sum_{n\ge 1}a_\Pi(n)\Phi_\Pi(n/Y)
  = \Res_{s=1}\bigl(D_\Pi(s)Y^s\fM\Phi_\Pi(s)\bigr)
    + \frac{1}{2\pi i}\int_{(1-\delta_m)} D_\Pi(s)Y^s\fM\Phi_\Pi(s)\dd s.
\end{equation}
By Lemma~\ref{lem:reeder}(ii) and~\cite[(3.10), (3.13)]{HT}, convexity gives $|L(s,\Pi\times\wt\Pi)|\ll_{T,m} Q^{A_m}(1+|\Im s|)^{B_m}$ on $\Re s=1-\delta_m$ with $A_m,B_m$ independent of $b$, while the omitted inverse Euler factors over $S_Q$ are bounded by $\prod_{p\in S_Q}(1+p^{-\delta_m})^{m^2}=Q^{o(1)}$ by Lemmas~\ref{lem:ramanujan}--\ref{lem:primebound}. Rapid decay of $\fM\Phi$ bounds the contour integral by $O_{T,\Delta,b,m}(Y^{1-\delta_m}Q^{A_m+o(1)})$. Choosing $b=\lfloor 4(A_m+1)/\delta_m\rfloor+1$ gives $Y^{\delta_m}>Q^{A_m+1}$, so~\eqref{eq:aPi-lower} yields~\eqref{eq:res-lower}.
\end{proof}

\begin{lemma}\label{lem:partition}
Fix $T,\Delta>0$ and $0<\kappa<1/(4m^2)$. For all sufficiently large $Q$ and every $\Pi=\boxplus_{i=1}^k\pi_i$ satisfying the hypotheses of Lemma~\ref{lem:residue-lower}, there exists a nonempty proper subset $I\subset\{1,\ldots,k\}$ such that
\begin{equation}\label{eq:cross-lower}
  |L(1,\pi_i\times\wt\pi_j)| \ge Q^{-\kappa} \qquad (i\in I,\ j\in I^c).
\end{equation}
Consequently, writing $\Sigma_1=\boxplus_{i\in I}\pi_i$ and $\Sigma_2=\boxplus_{j\in I^c}\pi_j$,
\begin{equation}\label{eq:A-split}
  \cA(\Pi)^{-1} \ll_m Q^{2\kappa m^2}\cA(\Sigma_1)^{-1}\cA(\Sigma_2)^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Connect $i\neq j$ by an edge whenever $|L(1,\pi_i\times\wt\pi_j)|<Q^{-\kappa}$ (a symmetric relation by unitarity). Suppose for contradiction that this graph on $\{1,\ldots,k\}$ is connected; then it has at least $k-1$ edges, contributing at least $2(k-1)$ factors of size $<Q^{-\kappa}$ in the ordered product over $i\neq j$.

With $Y$ and $\Phi_\Pi$ from Lemma~\ref{lem:residue-lower}, put
\begin{align*}
  F_0(s) &= (s-1)^k D_\Pi(s)Y^s\fM\Phi_\Pi(s)\\
  &= Y^s\fM\Phi_\Pi(s)\prod_{p\in S_Q}L_p(s,\Pi_p\times\wt\Pi_p)^{-1}
    \prod_i\bigl((s-1)L(s,\pi_i\times\wt\pi_i)\bigr)\prod_{i\neq j}L(s,\pi_i\times\wt\pi_j).
\end{align*}
On the disc $|s-1|\le 2/\log Q$, every pole $1+i\tau$ ($\tau\in\cT$) lies at distance at least $\Delta/2$ for large $Q$; the finite product over $S_Q$ is $Q^{o(1)}$ by~\eqref{eq:lrs}--\eqref{eq:primebound}, and each regularized diagonal factor and off-diagonal factor is holomorphic and $O_{T,\Delta,m}(Q^{o(1)})$ by~\cite[(3.13)]{HT}. Cauchy's integral formula on $|s-1|=2/\log Q$ bounds the $j$-th derivative of each factor at $s=1$ by $O_{T,\Delta,m,j}((\log Q)^j Q^{o(1)})$.

The residue in~\eqref{eq:res-lower} equals $F_0^{(k-1)}(1)/(k-1)!$. Every term in the Leibniz expansion differentiates at most $k-1$ factors, leaving at least $2(k-1)-(k-1)=k-1$ off-diagonal factors $L(s,\pi_i\times\wt\pi_j)$ with $|L(1,\pi_i\times\wt\pi_j)|<Q^{-\kappa}$ undifferentiated, while derivatives of $Y^s$ cost at most $Y(\log Y)^{k-1}$. Hence the residue is $O_{T,\Delta,m}(YQ^{-\kappa+o(1)})$, contradicting~\eqref{eq:res-lower}. Taking $I$ to be a connected component yields~\eqref{eq:cross-lower}, and~\eqref{eq:A-Pi} gives~\eqref{eq:A-split} since $2|I||I^c|\le 2m^2$.
\end{proof}

\subsection{A bound in lower rank with prescribed central character}\label{subsec:lower-rank}

The two isobaric sums $\Sigma_1,\Sigma_2$ in Lemma~\ref{lem:partition} have inverse central characters. To bound their contributions separately, we establish a spectral mass bound in lower rank with prescribed central character, uniform in that character.

\begin{lemma}\label{lem:lowerrank}
Let $1\le q<m$, $T'>0$, $\eps>0$, and let $\omega$ be a unitary Hecke character of $\Q^\times\backslash\A^\times$ with $\omega_\infty=1$. On the full generic spectrum of $G_q(\A)$ with central character $\omega$ and spherical archimedean component, uniformly in $\omega$ and $C\ge 1$,
\begin{equation}\label{eq:lowerrank}
  \int_{\substack{C(\Sigma)=C\\ \htop_q(\nu_\Sigma)\le T'}} \frac{\dd\Sigma}{\cA(\Sigma)}
  \ll_{m,T',\eps} C^{q-1+\eps},
\end{equation}
where $\dd\Sigma$ is the spectral measure in~\eqref{eq:isobaric} prior to inserting Whittaker weights.
\end{lemma}
\begin{proof}
For $q=1$, the sole representation is $\omega$ and $\cA(\omega)=d_{(1)}$. Assume $q\ge 2$. By Definition~\ref{def:conductor-newform}, we may assume $\cond(\omega)\mid C$. In the local convolutions below we integrate over $Z_q(\Q_v)\backslash G_q(\Q_v)$ with the quotient measures of Section~\ref{subsec:groups} (giving the image of $\wt K_{q,p}$ volume $1$); the central characters of the two factors cancel in the integrands.

At each finite prime $p$, put $e=v_p(C)$, $K_e=\wt K_{q,0}(p^e)$, $K_e^1=\wt K_{q,1}(p^e)$, and let $\ov K_e$ be the image of $K_e$ modulo $Z_q(\Q_p)$. Define a character $\chi_{p,e}$ of $K_e$ by $\chi_{p,e}(k)=1$ when $e=0$ and $\chi_{p,e}(k)=\omega_p(k_{qq})$ when $e\ge 1$; for $e\ge 1$ this is a character since $k_{qq}\in\Z_p^\times$, $(kk')_{qq}\equiv k_{qq}k'_{qq}\pmod{p^e}$, and $c(\omega_p)\le e$. In both cases $\chi_{p,e}(zI_q)=\omega_p(z)$ for $z\in\Z_p^\times$. Define $b_p$ supported on $Z_q(\Q_p)K_e$ by
\[
  b_p(zk) = I_{q,p}(e)\omega_p(z)^{-1}\chi_{p,e}(k)^{-1}, \qquad z\in\Q_p^\times,\ k\in K_e.
\]
Agreement on $\Z_p^\times$ ensures well-definedness; $b_p$ is smooth, compactly supported modulo $Z_q(\Q_p)$, and transforms under $Z_q(\Q_p)$ by $\omega_p^{-1}$. On any unitary representation $\pi_p$ of $G_q(\Q_p)$ with central character $\omega_p$, since $\vol(\ov K_e)=I_{q,p}(e)^{-1}$,
\[
  \pi_p(b_p) = I_{q,p}(e)\int_{\ov K_e}\chi_{p,e}(k)^{-1}\pi_p(k)\dd\dot k = P_{\pi_p^{K_e^1}},
\]
as $K_e=\Z_p^\times K_e^1$ with $\chi_{p,e}|_{K_e^1}=1$ when $e\ge 1$ and $K_0=K_0^1=\wt K_{q,p}$ when $e=0$. Moreover, $b_p^*=b_p=b_p*b_p^*$. If $u\in N_q(\Q_p)\cap Z_q(\Q_p)K_e$, then $v_p(\det u)=0$ forces $u\in N_q(\Z_p)\subset K_e^1$, whence $\int_{N_q(\Q_p)}(b_p*b_p^*)(u)\psi_p(u)\dd u=I_{q,p}(e)$, with no loss depending on $\cond(\omega)$.

At the real place, let $W_\nu^\circ$ be the completed Jacquet--Whittaker function in the spherical case~\cite[\S\S2.1--2.3, (27)]{BHM}, which is continuous in $\nu$ locally uniformly in the group variable. By Stade's formula~\cite[(33)]{BHM}, Iwasawa integration, and $\{\ov{\nu_a}\}=\{-\nu_a\}$, initially for $\Re z$ large,
\begin{equation}\label{eq:stade}
  \int_{N_{q-1}(\R)\backslash G_{q-1}(\R)}|W_\nu^\circ(\diag(h,1))|^2|\det h|^{z-1}\dd\dot h
  = c_q\frac{\prod_{a,b=1}^q\gr(z+\nu_a-\nu_b)}{\gr(qz)}, \qquad c_q>0.
\end{equation}
The right-hand side is holomorphic on $\Re z>1-2\delta_m$ by~\eqref{eq:lrs}. The portion of the integral with $|\det h|\ge 1$ is entire by convergence for large $\Re z$, while the portion with $|\det h|\le 1$ is the Laplace transform of a positive measure in $t=-\log|\det h|$; because a finite real abscissa of convergence of the Laplace transform of a positive measure is necessarily a singularity,~\eqref{eq:stade} converges and holds at $z=1$. Thus $\|W_\nu^\circ\|_{0,\infty}$ is continuous and strictly positive on the compact set $\cK=\{\nu\in\Omega_{\sph,q}:\htop_q(\nu)\le T'\}$. Set $W_\nu^{\unit}=W_\nu^\circ/\|W_\nu^\circ\|_{0,\infty}$. For each $\nu_0\in\cK$, choose $x_0$ with $W_{\nu_0}^{\unit}(x_0)\neq 0$, integrate against a nonnegative smooth function of integral $1$ supported near $x_0$ modulo $Z_q(\R)$, and average it over $\OO(q)$ on the right. This produces $h\in C_c^\infty(Z_q(\R)\backslash G_q(\R)/\OO(q))$ with $(\pi_\nu(h)W_\nu^{\unit})(1)=\int_{Z_q(\R)\backslash G_q(\R)}h(x)W_\nu^{\unit}(x)\dd\dot x$ bounded away from $0$ near $\nu_0$. By compactness there exist $h_1,\ldots,h_s$, depending only on $q,T'$ and~\eqref{eq:lrs}, such that $\sum_{j=1}^s b_{h_j}(\nu)\gg_{m,T'}1$ on $\cK$. Since right $\OO(q)$-invariance gives $\pi_\infty(h_j)=\pi_\infty(h_j)P_{\OO(q)}$, only the spherical vector contributes to the sum over an orthonormal basis at the real place, which is therefore $b_{h_j}(\nu)$ from Definition~\ref{def:global-factor}.

Globally, put $b^{(j)}=h_j\otimes\bigotimes_p b_p$, $X_q=Z_q(\A)G_q(\Q)\backslash G_q(\A)$, and
\[
  K_j(x,y) = \sum_{\gamma\in Z_q(\Q)\backslash G_q(\Q)} b^{(j)}(x^{-1}\gamma y), \qquad
  \Psi_j(y) = \int_{[N_q]} K_j(x,y)\ov{\psi(x)}\dd x.
\]
Since $\omega|_{\Q^\times}=1$, $K_j$ is well defined and satisfies $K_j(z_1 x,z_2 y)=\omega(z_1)\omega(z_2)^{-1}K_j(x,y)$. Hence $\Psi_j$ transforms by $\omega^{-1}$ under the center, and its support has compact image in $X_q$; in particular, $|\Psi_j|^2$ and $\Psi_j\varphi$ descend to $X_q$ whenever $\varphi$ has central character $\omega$. Unfolding against a spectral vector $\varphi$ of central character $\omega$ gives $\int_{X_q}\Psi_j(y)\varphi(y)\dd y=W_{R(b^{(j)})\varphi}(1)$ (via wave packets for the continuous spectrum). Applying Parseval to the conjugate basis and unfolding as in Lemma~\ref{lem:pretrace} yields
\begin{align*}
  \int_{X_q}|\Psi_j(y)|^2\dd y
  &= \int_{\substack{\omega_\Sigma=\omega,\ C(\Sigma)\mid C\\ \Sigma_\infty\ \text{spherical}}}
     \frac{b_{h_j}(\nu_\Sigma)}{\cA(\Sigma)}\left(\prod_{p^e\Vert C}\beta_e(\Sigma_p)\right)\dd\Sigma\\
  &= \int_{[N_q]\times[N_q]}\sum_{\gamma\in Z_q(\Q)\backslash G_q(\Q)}
     \bigl(b^{(j)}*(b^{(j)})^*\bigr)(x^{-1}\gamma y)\ov{\psi(x)}\psi(y)\dd x\dd y,
\end{align*}
using Proposition~\ref{prop:global-norm}. On the geometric side, we apply the support argument of Proposition~\ref{prop:geom} in rank $q$ with $a=d=1$. Since $b_p$ is supported on $Z_q(\Q_p)K_e$ with $e=v_p(C)$, after passing to the quotient by the center the support condition~\eqref{eq:local-support} holds with $h_p=0$ at every $p\mid C$ (so $D=1$). For a non-identity double coset satisfying~\eqref{eq:relevant}, inspecting the last row of $x$ and the last row of $x^{-1}$ as in~\eqref{eq:row-pivots} yields $C\ll_{q,h_j}1$ by~\eqref{eq:geom-bounds}. For larger $C$, only the identity orbit survives and evaluates to $I_q(C)\int_{N_q(\R)}(h_j*h_j^*)(u)\psi_\infty(u)\dd u\ll_{m,T'}I_q(C)$; for bounded $C$, only finitely many $\omega$ with $\omega_\infty=1$ and $\cond(\omega)\mid C$ exist, so compactness modulo the center gives the same bound. Summing over $j=1,\ldots,s$, restricting the nonnegative spectral integral to $C(\Sigma)=C$ and $\nu_\Sigma\in\cK$, and applying~\eqref{eq:beta-global} in rank $q$ together with~\eqref{eq:index-local}, we obtain for all sufficiently large $C$ (uniformly in $\omega$)
\[
  C^{-\eps/2}\int_{\substack{C(\Sigma)=C\\ \htop_q(\nu_\Sigma)\le T'}}\frac{\dd\Sigma}{\cA(\Sigma)}
  \ll_{m,T'}\sum_{j=1}^s\int_{X_q}|\Psi_j(y)|^2\dd y
  \ll_{m,T'} I_q(C)
  \ll_{m,\eps} C^{q-1+\eps/2}.
\]
The finitely many bounded values of $C$ (and the finitely many corresponding $\omega$) are absorbed into the implied constant, establishing~\eqref{eq:lowerrank}.
\end{proof}

\subsection{Summation over the inducing data}\label{subsec:cont-sum}

\begin{proposition}\label{prop:eis}
For every fixed integer $r\ge 0$, as $Q\to\infty$,
\begin{equation}\label{eq:eis-zero}
  \int_{\cont}\htop(\nu_\Pi)^r\dd\mu_Q(\Pi) = o(I_m(Q)).
\end{equation}
\end{proposition}
\begin{proof}
Fix $T>1$, $\Delta>0$, and $0<\kappa<1/(4m^2)$. By Corollary~\ref{cor:heightmass}, the contribution from $\htop(\nu_\Pi)>T$ is at most $T^{-1}\int\htop(\nu_\Pi)^{r+1}\dd\mu_Q(\Pi)\ll_{r,g} I_m(Q)/T$. On $\htop(\nu_\Pi)\le T$, the complement of~\eqref{eq:good-arch} contributes at most $T^r I_m(Q)\eta_Q(\cK_{T,\Delta})$ (with $\eta_Q,\cK_{T,\Delta}$ as in Lemma~\ref{lem:no-collision}), and $\cE_{\pr}(Q)$ contributes $O_{T,r,g}(I_m(Q)/M_Q)$ by Lemma~\ref{lem:primesum}(i).

On the remaining set, $b_g(\nu_\Pi)$ is bounded by continuity and~\eqref{eq:stade} in rank $m$, and the finite product in~\eqref{eq:muQ-explicit} is at most $Q^{o(1)}$ by~\eqref{eq:beta-global}. Apply Lemma~\ref{lem:partition} and sum over the finitely many partitions of $m$ and choices of $I$ (using positivity). Fix one choice, and let $\Sigma_1,\Sigma_2$ have ranks $q_1\le q_2$ ($q_1+q_2=m$) and conductors $C_1,C_2$ ($C_1 C_2=C(\Pi)\mid Q$). Factoring out a common unitary twist from the constituents of each isobaric sum by setting
\[
  u = \sum_{i\in I}n_i t_i = -\sum_{j\in I^c}n_j t_j, \qquad
  \Sigma_1 = \Sigma_1^0|\det|^{iu/q_1}, \qquad
  \Sigma_2 = \Sigma_2^0|\det|^{-iu/q_2}
\]
defines an invertible linear change of variables on the hyperplane $\sum n_i t_i=0$ with constant Jacobian depending only on the ordered block sizes (and with the ratio of Weyl group factors bounded in terms of $m$). The common twist of each group preserves $C(\Sigma_a)$ and $\cA(\Sigma_a)$ for $a=1,2$. On~\eqref{eq:good-arch}, $|u|\ll_{T,m}1$ and $\htop_{q_a}(\nu_{\Sigma_a^0})\le T'(T,m)$ for $a=1,2$. The central characters $\omega_a=\omega_{\Sigma_a^0}$ are trivial at infinity, satisfy $\omega_1\omega_2=1$, and have $\cond(\omega_a)\mid C_a$, leaving at most $\varphi((C_1,C_2))\le(C_1,C_2)$ pairs. Applying~\eqref{eq:A-split} and Lemma~\ref{lem:lowerrank} to each pair and integrating over the bounded $u$-interval bounds the remaining contribution by
\[
  \ll_{T,\Delta,\kappa,r,g,\eps} Q^{2\kappa m^2+o(1)}
  \sum_{C_1 C_2\mid Q}(C_1,C_2)C_1^{q_1-1+\eps}C_2^{q_2-1+\eps}.
\]
Since $1\le q_1\le q_2$ and $q_1+q_2=m\ge 4$, we have $q_1\le m/2\le m-2$ and $q_2-1\le m-2$, whence $(C_1,C_2)C_1^{q_1-1}C_2^{q_2-1}\le C_1^{q_1}C_2^{q_2-1}\le(C_1 C_2)^{m-2}\le Q^{m-2}$. As there are at most $\tau(Q)^2=Q^{o(1)}$ factorizations, choosing $0<\eps<1-2\kappa m^2$ bounds this contribution by $O_{T,\Delta,\kappa,r,g,\eps}(Q^{m-2+2\kappa m^2+\eps+o(1)})=o(I_m(Q))$. Therefore
\[
  \limsup_{Q\to\infty}\frac{1}{I_m(Q)}\int_{\cont}\htop(\nu_\Pi)^r\dd\mu_Q(\Pi)
  \ll_{r,g} T^{-1} + T^r\limsup_{Q\to\infty}\eta_Q(\cK_{T,\Delta}).
\]
Letting $\Delta\downarrow 0$ via Lemma~\ref{lem:no-collision} and then $T\to\infty$ proves~\eqref{eq:eis-zero}.
\end{proof}

\begin{corollary}\label{cor:mass}
Let $F$ be a fixed symmetric polynomial nonnegative on $\Omega_{\sph}$. As $Q\to\infty$,
\begin{equation}\label{eq:exact-mass}
  \sum_{\Pi\in\cF_m(Q)} F(\nu_\Pi)\omega_g(\Pi) = \cB_F(g)D_m(Q) + o(I_m(Q)).
\end{equation}
In particular, if $\cB(g)>0$, then $\sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)\asymp_{m,g} I_m(Q)$.
\end{corollary}
\begin{proof}
By the local newvector theorem (Definition~\ref{def:conductor-newform}(ii)) and Proposition~\ref{prop:old}(i), $\mu_{Q;P_0,J}$ assigns point mass $\omega_g(\Pi)$ to every $\Pi\in\cF_m(Q)$. On the support of $\mu_{Q;P_0,J}$, the complement of $\cF_m(Q)$ consists of representations with $C(\Pi)<Q$ and the continuous spectrum with $C(\Pi)=Q$. The former contribute at most the bound in~\eqref{eq:old-tail}, and the latter are bounded by $\mu_{Q;P_0,J}\le\mu_Q$, $0\le F(\nu)\ll_{F,m}\htop(\nu)^{k_F}$, and Proposition~\ref{prop:eis}. Equation~\eqref{eq:old-main} therefore yields
\[
  \limsup_{Q\to\infty}\frac{1}{I_m(Q)}
  \left|\sum_{\Pi\in\cF_m(Q)}F(\nu_\Pi)\omega_g(\Pi)-\cB_F(g)D_m(Q)\right|
  \ll_{g,F,m} E(P_0,J).
\]
Letting $J\to\infty$ and then $P_0\to\infty$ proves~\eqref{eq:exact-mass}. Setting $F=1$ and recalling $D_m(Q)\asymp_m I_m(Q)$ gives the final assertion.
\end{proof}

\section{The mollifier and integrals over \texorpdfstring{$\SU(m)$}{SU(m)}}\label{sec:mollifier}

We evaluate the compact group integrals that furnish the main terms in Section~\ref{sec:moments}, keeping track of the primes dividing $2Q$ uniformly as the number of prime divisors of $Q$ varies.

\begin{definition}\label{def:mollifier}
For $Q\ge 2$, write $L=\log Q$ and $x_n=(\log n)/L$. In Sections~\ref{sec:mollifier}--\ref{sec:moments}, a prime on a sum restricts every summation variable to positive integers coprime to $2Q$.

\smallskip
\textup{(i)} Fix $0<\theta<1/2$, and let $w\in C^\infty([0,\infty))$ be a real function supported in $[0,\theta]$ with $w(0)=1$. With $\mu_\Pi$ as in~\eqref{eq:L-inv-series}, define
\begin{equation}\label{eq:mollifier}
  M_w(\Pi) = \sum_n'\frac{\mu_\Pi(n)}{\sqrt{n}}\,w(x_n), \qquad
  J_w = \int_0^\infty w'(x)^2\dd x.
\end{equation}

\smallskip
\textup{(ii)} For $f\in C_c^\infty([0,\infty))$, define
\begin{equation}\label{eq:Df}
  \sD_f(\Pi) = \sum_n'\frac{\lambda_\Pi(n)}{\sqrt{n}}\,f(x_n).
\end{equation}

\smallskip
\textup{(iii)} Choose $\eta>0$ satisfying
\begin{equation}\label{eq:eta-cond}
  8\eta < 1 - 2\theta,
\end{equation}
and fix an even nonnegative function $\rho\in C_c^\infty(-\eta,\eta)$ with $\int_{\R}\rho(y)\dd y=1$. For $a\in\R$, set
\begin{equation}\label{eq:Va}
  V_{a,\rho}(x) = \int_{x-a}^\infty\rho(y)\dd y
  = \frac{1}{2\pi i}\int_{(1)} e^{(a-x)z}\fL\rho(z)\frac{\dd z}{z}.
\end{equation}
Thus $V_{a,\rho}(x)=1$ for $x\le a-\eta$ and $V_{a,\rho}(x)=0$ for $x\ge a+\eta$; the contour integral follows from $\fL V_{a,\rho}(z)=e^{az}\fL\rho(z)/z$ ($\Re z>0$) by integration by parts.
\end{definition}

Under $\E_*^{(S_Q)}$ (Definition~\ref{def:admissible}(v)), we use the same notation $M_w$ and $\sD_f$ with $\mu_\Pi$ and $\lambda_\Pi$ replaced by the multiplicative functions $\mu$ and $\lambda$ on integers coprime to $2Q$ defined by
\begin{equation}\label{eq:haar-gen}
  \sum_{r=0}^\infty\lambda(p^r)t^r = \det(1-tU_p)^{-1}, \qquad
  \sum_{r=0}^m\mu(p^r)t^r = \det(1-tU_p),
\end{equation}
where $(U_p)_{p\notin S_Q}$ are independent Haar-distributed matrices in $\SU(m)$ and $\mu(p^r)=0$ for $r>m$.

\begin{lemma}\label{lem:partial-zeta}
For $\Re z>0$, set
\[
  \cZ_Q(z) = \zeta^{(2Q)}(1+z/L) = \zeta(1+z/L)\prod_{p\mid 2Q}(1-p^{-1-z/L}), \qquad
  L_Q = L\prod_{p\mid 2Q}(1-p^{-1}).
\]

\smallskip
\textup{(i)} For each fixed $z$ with $\Re z>0$, $\cZ_Q(z)/L_Q\to 1/z$ as $Q\to\infty$.

\smallskip
\textup{(ii)} For every fixed $c>0$, uniformly on $\Re z=c$ and for all $Q\ge 2$,
\begin{equation}\label{eq:partial-zeta}
  |\cZ_Q(z)| \ll_c L_Q, \qquad
  |\cZ_Q(z)^{-1}| \ll_c (1+|z|)^2/L_Q.
\end{equation}
\end{lemma}
\begin{proof}
Using $|1-e^{-u}|\le|u|$ for $\Re u\ge 0$ and Lemma~\ref{lem:primebound}, for fixed $z$ we have
\[
  \sum_{p\mid 2Q}\left|\frac{1-p^{-1-z/L}}{1-p^{-1}}-1\right|
  \le \frac{|z|}{L}\sum_{p\mid 2Q}\frac{\log p}{p-1} = o_z(1).
\]
Combined with $\zeta(1+z/L)=L/z+O_z(1)$, this proves~(i). Nonnegativity of Dirichlet coefficients gives $|\cZ_Q(z)|\le\cZ_Q(c)\ll_c L_Q$ by~(i).

For the reciprocal, $\prod_{p\mid 2Q}|1-p^{-1-z/L}|^{-1}\le\prod_{p\mid 2Q}(1-p^{-1})^{-1}=L/L_Q$. Choose $0<c_0<1/2$ so that $|(s-1)\zeta(s)-1|\le 1/2$ for $|s-1|\le c_0$. When $|z|\le c_0 L$, we have $|\zeta(1+z/L)^{-1}|\le 2|z|/L$; when $|z|>c_0 L$, absolute convergence of the Dirichlet series of $1/\zeta$ gives $|\zeta(1+z/L)^{-1}|\le\zeta(1+c/L)\ll_c L\ll |z|^2/L$, proving~\eqref{eq:partial-zeta}.
\end{proof}

\begin{lemma}\label{lem:euler-products}
Fix $c>0$ and let $z,z',u,v,u_j$ lie on $\Re w=c$. Put $t_p(w)=p^{-1/2-w/L}$. For $k=1,2$, define
\begin{align*}
  \cP_Q^{(k)}(z;u_1,\ldots,u_k)
  &= \prod_{p\notin S_Q}\int_{\SU(m)}
     \frac{\prod_{j=1}^k\det(1-t_p(u_j)U)}{\det(1-t_p(z)U)^k}\dd U,\\
  \cP_Q^{\absm}(z,z',u,v)
  &= \prod_{p\notin S_Q}\int_{\SU(m)}
     \frac{\det(1-t_p(u)U)\det(1-t_p(v)\ov U)}{\det(1-t_p(z)U)\det(1-t_p(z')\ov U)}\dd U,
\end{align*}
understood as limits of finite products.

\smallskip
\textup{(i)} Uniformly on $\Re w=c$, $|\cP_Q^{(k)}|\ll_m 1$, and $\cP_Q^{(k)}(z;u_1,\ldots,u_k)\to 1$ as $Q\to\infty$ for fixed arguments.

\smallskip
\textup{(ii)} Uniformly on $\Re w=c$, $|\cP_Q^{\absm}(z,z',u,v)|\ll_{c,m}(1+|z+v|)^2(1+|u+z'|)^2$, and for fixed arguments,
\begin{equation}\label{eq:Pabs-limit}
  \lim_{Q\to\infty}\cP_Q^{\absm}(z,z',u,v) = \frac{(z+v)(u+z')}{(z+z')(u+v)}.
\end{equation}
\end{lemma}
\begin{proof}
Replacing $U$ by $e^{2\pi i/m}U$ shows that the Haar integral of a monomial homogeneous of degree $d_1$ in $U$ and $d_2$ in $\ov U$ vanishes unless $d_1\equiv d_2\pmod m$. Because $m\ge 4$, only bidegrees $(0,0)$ and $(1,1)$ survive up to total degree $2$, with $\int_{\SU(m)}|\tr U|^2\dd U=1$. For $p\notin S_Q$, we have $|t_p(w)|\le p^{-1/2}\le 3^{-1/2}$, and majorizing the determinant and its reciprocal coefficientwise by $(1+x)^m$ and $(1-x)^{-m}$ bounds all terms of total degree $\ge 3$ by $O_m(p^{-3/2})$.

In~(i), no bidegree-$(1,1)$ term appears, so every local integral is $1+O_m(p^{-3/2})$. At any fixed prime $p$, the factor (counting omitted factors as $1$) tends to $1$ for fixed arguments, so dominated convergence yields~(i).

In~(ii), the bidegree-$(1,1)$ term equals $(t_p(z)-t_p(u))(t_p(z')-t_p(v))$, matching the leading correction to $1$ of
\[
  Z_p = \frac{(1-p^{-1-(z+v)/L})(1-p^{-1-(u+z')/L})}{(1-p^{-1-(z+z')/L})(1-p^{-1-(u+v)/L})}.
\]
Since $|Z_p|\asymp 1$, dividing the local integral by $Z_p$ leaves $1+O_m(p^{-3/2})$, whence
\[
  \cP_Q^{\absm}(z,z',u,v) = \frac{\cZ_Q(z+z')\cZ_Q(u+v)}{\cZ_Q(z+v)\cZ_Q(u+z')}\,\cR_Q(z,z',u,v)
\]
with $\cR_Q\ll_m 1$ and $\cR_Q\to 1$ for fixed arguments. Applying Lemma~\ref{lem:partial-zeta} cancels $L_Q$ and yields~(ii).
\end{proof}

\begin{proposition}\label{prop:compactmoments}
Let $\theta,w,\eta,\rho$ be as in Definition~\ref{def:mollifier}.

\smallskip
\textup{(i)} For $k=1,2$ and every fixed $a>\eta$, as $Q\to\infty$,
\begin{equation}\label{eq:compact-hol}
  \E_*^{(S_Q)}\!\left[M_w^k\sum_{n_1,\ldots,n_k}' V_{a,\rho}(x_{n_1}+\cdots+x_{n_k})
  \prod_{i=1}^k\frac{\lambda(n_i)}{\sqrt{n_i}}\right] = 1 + o(1).
\end{equation}

\smallskip
\textup{(ii)} As $Q\to\infty$,
\begin{equation}\label{eq:compact-abs}
  \E_*^{(S_Q)}\!\left[|M_w|^2\sum_{n,n'}'\frac{\lambda(n)\ov{\lambda(n')}}{\sqrt{nn'}}
  V_{1,\rho}(x_n+x_{n'})\right] = \frac{1+J_w}{2} + o(1).
\end{equation}

\smallskip
\textup{(iii)} Replacing $V_{a,\rho}$ in~\eqref{eq:compact-hol} or $V_{1,\rho}$ in~\eqref{eq:compact-abs} by $\partial_a^j V_{a,\rho}$ (evaluated at $a$ or $1$, respectively) yields an expectation that is $O_{j,a,\rho,w,m}(1)$ for every fixed integer $j\ge 1$.

\smallskip
\textup{(iv)} Fix $\xi\in C_c^\infty([0,\infty))$ and a compact interval $I\subset\R$, and set $f_{b,t}(x)=\xi(x)e^{-(b+it)x}$. Uniformly for $Q\ge 2$, $b\in I$, and $t\in\R$,
\begin{equation}\label{eq:compact-short}
  \E_*^{(S_Q)}\!\left[|M_w\sD_{f_{b,t}}|^2\right] \ll_{\xi,w,I,m} (1+|t|)^{B_0}, \qquad B_0=4.
\end{equation}
\end{proposition}
\begin{proof}
Extend $w$ and $\xi$ smoothly with compact support on $\R$, so $\fL w$ and $\fL\xi$ are entire and decay rapidly on every vertical line, with $w(x)=\frac{1}{2\pi i}\int_{(1)}\fL w(u)e^{-ux}\dd u$; the same inversion formula holds for $\xi$, while for $V_{a,\rho}$ we use~\eqref{eq:Va}.

For fixed $Q$, first restrict the prime factors of all summation variables to a finite set $\cP_0$ disjoint from $S_Q$ containing all primes appearing in these finite sums; this leaves the sums unchanged. After Laplace inversion, the restricted series converge absolutely on $\Re w=1$, so~\eqref{eq:haar-gen} allows integrating over each $U_p$ ($p\in\cP_0$) separately. By the local expansions in the proof of Lemma~\ref{lem:euler-products}, for fixed $Q$ the modulus of every resulting finite product is bounded by
\[
  \prod_{p\notin S_Q}\bigl(1 + C_m p^{-1-2/L} + C_m p^{-3/2}\bigr) < \infty,
\]
independently of $\cP_0$ and of the imaginary parts of the integration variables. Letting $\cP_0$ exhaust all primes outside $S_Q$ by dominated convergence expresses~\eqref{eq:compact-hol} as
\[
  \frac{1}{(2\pi i)^{k+1}}\int_{(1)}\cdots\int_{(1)}
  \frac{e^{az}\fL\rho(z)}{z}\left(\prod_{j=1}^k\fL w(u_j)\right)
  \cP_Q^{(k)}(z;u_1,\ldots,u_k)\dd z\dd u_1\cdots\dd u_k.
\]
Letting $Q\to\infty$ under the integrals via Lemma~\ref{lem:euler-products}(i) gives $V_{a,\rho}(0)w(0)^k=1$, proving~(i).

In~(ii), setting $z'=z$ in Lemma~\ref{lem:euler-products}(ii) and using that $w$ is real-valued yields the limit
\[
  \frac{1}{(2\pi i)^3}\int_{(1)}\int_{(1)}\int_{(1)}
  \frac{e^z\fL\rho(z)}{z}\fL w(u)\fL w(v)\frac{(z+v)(u+z)}{2z(u+v)}\dd z\dd u\dd v.
\]
Decomposing
\[
  \frac{(z+v)(u+z)}{2z(u+v)} = \frac{1}{2} + \frac{uv}{2z(u+v)} + \frac{z}{2(u+v)},
\]
the first term gives $V_{1,\rho}(0)w(0)^2/2=1/2$, the third gives $-V_{1,\rho}'(0)\int_0^\infty w(y)^2\dd y/2=0$, and using $z^{-1}=\int_0^\infty e^{-zx}\dd x$, $(u+v)^{-1}=\int_0^\infty e^{-(u+v)y}\dd y$, and $\frac{1}{2\pi i}\int_{(1)}u\fL w(u)e^{-uy}\dd u=-w'(y)$, the middle term yields
\[
  \frac{1}{2}\int_0^\infty V_{1,\rho}(x)\dd x\int_0^\infty w'(y)^2\dd y = \frac{J_w}{2},
\]
since $\int_0^\infty V_{1,\rho}(x)\dd x=\int_{-\eta}^\eta(1+y)\rho(y)\dd y=1$ by evenness and $\eta<1$, proving~(ii).

Differentiating~\eqref{eq:Va} $j$ times in $a$ multiplies the integrand by $z^j$; rapid decay of $\fL\rho$ and Lemma~\ref{lem:euler-products} prove~(iii). For~(iv), the integrand (up to $(2\pi i)^{-4}$) is $\fL w(u)\fL w(v)\fL\xi(z-b-it)\fL\ov\xi(z'-b+it)\cP_Q^{\absm}(z,z',u,v)$. Shifting $z\mapsto z+it$ and $z'\mapsto z'-it$ keeps the two $\xi$-transforms rapidly decaying uniformly for $b\in I$, while Lemma~\ref{lem:euler-products}(ii) costs at most $(1+|t|)^4$ times a polynomial in the four integration variables, establishing~\eqref{eq:compact-short}.
\end{proof}

\section{Functional equations and mean-square bounds on the generic spectrum}\label{sec:mean-square}

To compare the two integrals in~\eqref{eq:Iabs-split}, we need a mean-square bound near the central point for the partial $L$-function $\cL_\Pi^\circ(s)$ that is uniform in $Q$. We first prove~\eqref{eq:ms-full} for $\cL_\Pi(s)$ (with all finite Euler factors included), allowing a loss of $Q^{o(1)}$, then remove this loss for $\cL_\Pi^\circ(s)$ in~\eqref{eq:ms-circ}, and finally bound the contribution of representations with $C(\Pi)\le Q^{1-\sigma}$ in Proposition~\ref{prop:small-cond}.

\begin{definition}\label{def:spec-norm}
For fixed $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ and a measurable function $Y$ on the generic spectrum, define
\[
  \|Y\|_Q = \left(\frac{1}{I_m(Q)}\int |Y(\Pi)|^2\dd\mu_Q(\Pi)\right)^{1/2}.
\]
We abbreviate $\htop=\htop(\nu_\Pi)$ inside this norm.
\end{definition}

\begin{lemma}\label{lem:fe}
Let $\Pi=\pi_1\boxplus\cdots\boxplus\pi_k$ be as in~\eqref{eq:isobaric}, spherical at infinity, with $C=C(\Pi)\mid Q$. With the notation of Definition~\ref{def:L-notation}:

\smallskip
\textup{(i)} The polynomial $P_\Pi$ has real coefficients, $P_{\wt\Pi}=P_\Pi$, and
\begin{equation}\label{eq:Pstar-lower}
  P_\Pi^* = \left|\prod_{j=1}^m\left(\tfrac{1}{2}+\nu_j\right)\right|^2 \gg_m 1, \qquad
  |P_\Pi(s)| \gg_m 1 \quad (|\Re s|\le\delta_m/2).
\end{equation}
Both $P_\Pi\cL_\Pi$ and $P_\Pi\cL_\Pi^\circ$ are entire.

\smallskip
\textup{(ii)} There exists a root number $\epsilon_\Pi$ with $|\epsilon_\Pi|=1$ and $\epsilon_\Pi\epsilon_{\wt\Pi}=1$ such that
\begin{equation}\label{eq:fe}
  \cL_\Pi(-v) = \epsilon_\Pi C^v G_\Pi(v)\cL_{\wt\Pi}(v), \qquad
  \cL_\Pi^\circ(-v) = \epsilon_\Pi C^v G_\Pi(v)R_\Pi(v)\cL_{\wt\Pi}^\circ(v).
\end{equation}

\smallskip
\textup{(iii)} The function $G_\Pi(v)$ is holomorphic for $\Re v>-\delta_m$ and satisfies $G_\Pi(0)G_{\wt\Pi}(0)=1$. For every fixed $c>0$, there exists $K=K(c,m)$ such that
\[
  |G_\Pi(v)| \ll_{c,m} \htop^K(1+|\Im v|)^K \qquad (0\le\Re v\le c),
\]
and on $|\Re v|\le\delta_m/4$ the same bound holds for $G_\Pi'(v)$ with exponent and constant depending only on $m$.
\end{lemma}
\begin{proof}
Since $\{\ov{\nu_j}\}=\{-\nu_j\}$ and $\nu_{\wt\Pi}=-\nu_\Pi$, the polynomial $P_\Pi(s)=\prod_{j=1}^m(\frac{1}{2}-s-\nu_j)(\frac{1}{2}-s+\nu_j)$ has real coefficients and satisfies $P_{\wt\Pi}=P_\Pi$ and the identity for $P_\Pi^*$. By~\eqref{eq:lrs}, every linear factor has real part at least $\delta_m/2$ on $|\Re s|\le\delta_m/2$, proving~\eqref{eq:Pstar-lower}. The only poles of $\cL_\Pi(s)=\prod_{i=1}^k L(\frac{1}{2}+s+it_i,\sigma_i)$ come from degree-one constituents $\pi_i=|\cdot|^{it_i}$, whose pole from $\zeta(\frac{1}{2}+s+it_i)$ is canceled (with multiplicity) by $\frac{1}{2}-s-it_i$ in $P_\Pi(s)$. Since $B_\Pi(s)$ is a Dirichlet polynomial,~(i) follows.

Multiplying the Godement--Jacquet functional equations~\cite{GJ} for the constituents $\pi_i$ and applying Lemma~\ref{lem:reeder}(ii) yields the first identity of~\eqref{eq:fe}; multiplying by $B_\Pi(-v)$ yields the second.

For~(iii), by~\eqref{eq:lrs} the numerator $\gr(\frac{1}{2}+v-\nu_j)$ is holomorphic on $\Re v>-\delta_m$, while the reciprocal of the denominator is entire. Because the two gamma arguments have opposite imaginary parts, Stirling's exponential factors cancel, giving polynomial growth in $\htop$ and $1+|\Im v|$ via $1+\max_j|\nu_j|\ll_m\htop^{m/2}$. On $|\Re v|\le\delta_m/2$ both arguments have real part at least $\delta_m/2$, so Cauchy's integral formula on discs of radius $\delta_m/4$ gives the derivative bound. Finally $G_\Pi(0)G_{\wt\Pi}(0)=1$ follows from $\nu_{\wt\Pi}=-\nu_\Pi$.
\end{proof}

\begin{lemma}\label{lem:bad-euler}
Let $\Pi$ be as in Lemma~\ref{lem:fe} and set $L=\log Q$.

\smallskip
\textup{(i)} For sufficiently large $Q$, $|R_\Pi(v)|\ll_m 1$ on $0\le\Re v\le 5/L$. Moreover, for $v=(1+it)/L$ ($t\in\R$),
\begin{equation}\label{eq:R-prod}
  R_\Pi(v)R_{\wt\Pi}(v) = 1 + o(1)(1+|t|),
\end{equation}
uniformly in $\Pi$ and $t$.

\smallskip
\textup{(ii)} For a fixed integer $a$, write $B_\Pi(v)^a=\sum_{d\ge 1}b_a(d)d^{-v}$ in its half-plane of absolute convergence. Then $b_a(d)=0$ unless all prime factors of $d$ divide $2Q$, and
\begin{equation}\label{eq:ba-sum}
  \sum_{d\ge 1}|b_a(d)|d^{\delta_m/2} \le \prod_{p\mid 2Q}(1-p^{-\delta_m/2})^{-m|a|} = Q^{o(1)}.
\end{equation}
For every fixed $\beta>0$, uniformly for $|\Re v|\le 5/L$ as $Q\to\infty$,
\begin{equation}\label{eq:ba-tail}
  \sum_{d>Q^\beta}|b_a(d)|\,|d^{-v}| \ll Q^{-\beta\delta_m/3+o(1)}.
\end{equation}
\end{lemma}
\begin{proof}
Unitarity gives $B_\Pi(-iy)=\ov{B_{\wt\Pi}(iy)}$ ($y\in\R$), so $|R_\Pi(iy)|=1$. For $Q$ large enough that $5/L\le\delta_m/2$,~\eqref{eq:lrs} gives $|\alpha_j(\Pi_p)p^{-1/2\pm v}|\le p^{-\delta_m/2}$ on $0\le\Re v\le 5/L$ (and likewise for $\wt\Pi$), so Lemma~\ref{lem:primebound} yields
\[
  \left|\frac{R_\Pi'(v)}{R_\Pi(v)}\right| \ll_m \sum_{p\mid 2Q}\frac{\log p}{p^{\delta_m/2}} = o(L).
\]
Integrating horizontally from $i\Im v$ to $v$ shows $\log|R_\Pi(v)|=o(1)$, whence $(R_\Pi R_{\wt\Pi})'(v)=o(L)$ on the strip. Integrating from $0$ to $(1+it)/L$ and using $R_\Pi(0)R_{\wt\Pi}(0)=1$ proves~\eqref{eq:R-prod}.

For~(ii), the local factor $\prod_{j=1}^m(1-\alpha_j(\Pi_p)p^{-1/2}X)^a$ is majorized coefficientwise by $(1-p^{-\delta_m}X)^{-m|a|}$. Setting $X=p^{\delta_m/2}$ and multiplying over $p\mid 2Q$ gives~\eqref{eq:ba-sum} by Lemma~\ref{lem:primebound}. When $5/L\le\delta_m/6$ and $d>Q^\beta$, $|d^{-v}|\le d^{\delta_m/6}\le Q^{-\beta\delta_m/3}d^{\delta_m/2}$, proving~\eqref{eq:ba-tail}.
\end{proof}

\begin{lemma}\label{lem:short-dir}
Let $w,\theta,\eta$ be as in Definition~\ref{def:mollifier}. Fix a smooth real function $\xi$ on $[0,\infty)$ equal to $1$ on $[0,1/2+3\eta]$ and supported in $[0,1/2+4\eta]$, and set $f_{b,t}(x)=\xi(x)e^{-(b+it)x}$. For every fixed integer $r\ge 0$, every $b$ in a fixed compact interval $I\subset\R$, and all $t\in\R$,
\begin{equation}\label{eq:short-dir}
  \|\htop^r M_w\sD_{f_{b,t}}\|_Q,\; \|\htop^r M_w\ov{\sD_{f_{b,t}}}\|_Q
  \ll_{r,g,\xi,w,I,m} (1+|t|)^{B_0}.
\end{equation}
\end{lemma}
\begin{proof}
Expanding $|M_w\sD_{f_{b,t}}|^2$, the two Hecke indices satisfy $a,d\le Q^{1/2+4\eta+\theta}$, so $ad\le Q^{1+8\eta+2\theta}=o(Q^2)$ by~\eqref{eq:eta-cond}. For sufficiently large $Q$, Theorem~\ref{thm:trace} gives
\[
  \|\htop^r M_w\sD_{f_{b,t}}\|_Q^2 = \cB_{\htop^{2r}}(g)\,\E_*^{(S_Q)}[|M_w\sD_{f_{b,t}}|^2],
\]
and Proposition~\ref{prop:compactmoments}(iv) applies (with the second norm equal to the first). For the finitely many smaller $Q$,~\eqref{eq:lrs} and Corollary~\ref{cor:heightmass} suffice.
\end{proof}

\begin{proposition}\label{prop:mean-square}
Let $\theta,w,\eta$ be as in Definition~\ref{def:mollifier} and fix an integer $r\ge 0$. There exists $B_1=B_1(r,m,\eta)>0$ such that for all sufficiently large $Q$, uniformly for $s=(a+it)/L$ with $1\le a\le 2$ and $t\in\R$,
\begin{align}
  \|\htop^r M_w\cL_\Pi(s)\|_Q &\ll_{r,g,w,\eta,m} Q^{o(1)}(1+|t|)^{B_1}, \label{eq:ms-full}\\
  \|\htop^r M_w\cL_\Pi^\circ(s)\|_Q &\ll_{r,g,w,\eta,m} (1+|t|)^{B_1}. \label{eq:ms-circ}
\end{align}
Moreover,~\eqref{eq:ms-full} also holds at $s=0$.
\end{proposition}
\begin{proof}
Fix $\rho$ and $\xi$ (chosen in terms of $\eta$) as in Definition~\ref{def:mollifier} and Lemma~\ref{lem:short-dir}. Repeated integration by parts gives, for every fixed $K>0$,
\begin{equation}\label{eq:Lrho-decay}
  |\fL\rho(Lu)| \ll_{K,\rho} e^{\eta L|\Re u|}(1+L|\Re u|)^K(1+L|\Im u|)^{-K}.
\end{equation}

We first prove~\eqref{eq:ms-full} (including $s=0$ by allowing $a=t=0$). Let $c>2$ be a large constant to be chosen in terms of $\eta$. Shifting the integral $\frac{1}{2\pi i}\int_{(c)}P_\Pi(s+u)\cL_\Pi(s+u)Q^{u/2}\fL\rho(Lu)\frac{\dd u}{u}$ to $\Re u=-c$ (justified by Lemma~\ref{lem:fe}(i), vertical polynomial growth, and~\eqref{eq:Lrho-decay}), substituting $u\mapsto -u$, using evenness of $\rho$, and applying~\eqref{eq:fe} with $v=u-s$ gives
\begin{align}
  P_\Pi(s)\cL_\Pi(s)
  &= \frac{1}{2\pi i}\int_{(c)} P_\Pi(s+u)\cL_\Pi(s+u)Q^{u/2}\fL\rho(Lu)\frac{\dd u}{u} \notag\\
  &\quad + \frac{\epsilon_\Pi}{2\pi i}\int_{(c)} P_\Pi(-v)C(\Pi)^v G_\Pi(v)\cL_{\wt\Pi}(v)
           Q^{-u/2}\fL\rho(Lu)\frac{\dd u}{u}. \label{eq:shift-full}
\end{align}
On $\Re u=c$, write
\[
  \cL_\Pi(s+u) = B_\Pi(s+u)^{-1}\sum_n'\lambda_\Pi(n)n^{-1/2-s-u}, \qquad
  \cL_{\wt\Pi}(v) = B_{\wt\Pi}(v)^{-1}\sum_n'\ov{\lambda_\Pi(n)}n^{-1/2-v},
\]
and split $1=\xi(x_n)+(1-\xi(x_n))$. By~\eqref{eq:lrs}, $|\lambda_\Pi(n)|/\sqrt{n}$ and $|\mu_\Pi(n)|/\sqrt{n}$ are bounded by the $m$-fold divisor function $d_m(n)$, so $|M_w|\le Q^{\theta+o(1)}$. Since $\Re(s+u)\ge c$, $\Re v\ge c-2/L$, $|C(\Pi)^v Q^{-u/2}|\le Q^{c/2}$, and the factors $B^{-1}$ are $O(Q^{o(1)})$ by~\eqref{eq:ba-sum}, Lemma~\ref{lem:fe}(iii) and~\eqref{eq:Lrho-decay} bound the $(1-\xi)$-tails (up to fixed powers of $\htop$, $L$, and $1+|t|$) before multiplying by $M_w$ by
\begin{equation}\label{eq:tail-exp}
  \ll Q^{c(1/2+\eta)+o(1)}\sum_{n>Q^{1/2+3\eta}} d_m(n)n^{-c+2/L}
  \ll Q^{-2\eta c+1/2+3\eta+o(1)}.
\end{equation}
Taking $c$ sufficiently large in terms of $\eta$ makes the norm of the tails (after multiplying by $\htop^r M_w/P_\Pi(s)$) at most $O(Q^{-10}(1+|t|)^{B_1})$ by~\eqref{eq:Pstar-lower} and Corollary~\ref{cor:heightmass}, with $B_1=B_1(r,m,\eta)$ absorbing the $c$-dependence of the gamma exponent in Lemma~\ref{lem:fe}(iii).

For the finite sums weighted by $\xi$, shift both integrals to $\Re u=3/L$ (where $\Re v\ge 1/L$, so $B_\Pi(s+u)^{-1}$, $B_{\wt\Pi}(v)^{-1}$, and $G_\Pi(v)$ are holomorphic). With $u=(3+iy)/L$, the two finite sums are $\sD_{f_1}(\Pi)$ and $\ov{\sD_{f_2}(\Pi)}$, where $f_1(x)=\xi(x)e^{-(3+a+i(y+t))x}$ and $f_2(x)=\xi(x)e^{-(3-a-i(y-t))x}$. On $\Re u=3/L$, $Q^{\Re u/2}$ and $|C(\Pi)^v Q^{-u/2}|$ are $O(1)$ and the factors $B^{-1}$ are $O(Q^{o(1)})$ by~\eqref{eq:ba-sum}. Applying Minkowski's inequality,~\eqref{eq:Pstar-lower}, Lemma~\ref{lem:short-dir} (with increased $r$), and~\eqref{eq:Lrho-decay} gives~\eqref{eq:ms-full}.

For~\eqref{eq:ms-circ} with $1\le a\le 2$, applying the same shift to $P_\Pi\cL_\Pi^\circ$ and using $R_\Pi(v)\cL_{\wt\Pi}^\circ(v)=B_\Pi(-v)\cL_{\wt\Pi}(v)$ gives
\begin{align}
  P_\Pi(s)\cL_\Pi^\circ(s)
  &= \frac{1}{2\pi i}\int_{(c)} P_\Pi(s+u)\cL_\Pi^\circ(s+u)Q^{u/2}\fL\rho(Lu)\frac{\dd u}{u} \notag\\
  &\quad + \frac{\epsilon_\Pi}{2\pi i}\int_{(c)} P_\Pi(-v)C(\Pi)^v G_\Pi(v)B_\Pi(-v)\cL_{\wt\Pi}(v)
           Q^{-u/2}\fL\rho(Lu)\frac{\dd u}{u}. \label{eq:shift-circ}
\end{align}
In the first integral, $B_\Pi(s+u)^{-1}$ is absent, so inserting $\xi$ on $\Re u=c$ and shifting to $\Re u=3/L$ yields the bound directly from~\eqref{eq:short-dir}. In the second integral, we first shift to $\Re u=3/L$ without expanding $\cL_{\wt\Pi}(v)$ into a Dirichlet series (no pole is crossed since $P_\Pi(-v)G_\Pi(v)\cL_{\wt\Pi}(v)=\epsilon_\Pi^{-1}C(\Pi)^{-v}P_\Pi(-v)\cL_\Pi(-v)$ is entire). On this line $\Re v=(3-a)/L\in[1/L,2/L]$, and we truncate $B_\Pi(-v)$ to $B_{\Pi,1}^{[\eta]}(-v)=\sum_{d\le Q^\eta}b_1(d)d^v$; since $\cL_{\wt\Pi}(v)=\ov{\cL_\Pi(\ov v)}$,~\eqref{eq:ba-tail} and~\eqref{eq:ms-full} at $\ov v$ bound the truncation error in norm by $O(Q^{-\eta\delta_m/3+o(1)}(1+|t|)^{B_1})$. Shift the integral with $B_{\Pi,1}^{[\eta]}(-v)$ back to $\Re u=c$ and expand $\cL_{\wt\Pi}(v)=B_{\wt\Pi}(v)^{-1}\cL_{\wt\Pi}^\circ(v)$. Since $|B_{\Pi,1}^{[\eta]}(-v)|\le Q^{\eta c+o(1)}$ by~\eqref{eq:ba-sum}, the tail exponent in~\eqref{eq:tail-exp} becomes $-\eta c+1/2+3\eta+o(1)$, still negligible for large $c=c(\eta)$. Returning to $\Re u=3/L$ with the finite $\xi$-sum, the multiplier on $\ov{\sD_{f_2}(\Pi)}$ is
\[
  \frac{B_{\Pi,1}^{[\eta]}(-v)}{B_{\wt\Pi}(v)}
  = R_\Pi(v) + \frac{B_{\Pi,1}^{[\eta]}(-v)-B_\Pi(-v)}{B_{\wt\Pi}(v)}
  = R_\Pi(v) + O\bigl(Q^{-\eta\delta_m/3+o(1)}\bigr) \ll_m 1
\]
by Lemma~\ref{lem:bad-euler}, so Lemma~\ref{lem:short-dir} yields~\eqref{eq:ms-circ}.
\end{proof}

\begin{proposition}\label{prop:small-cond}
Let $\theta,w,\eta,r$ be as in Proposition~\ref{prop:mean-square} and fix $0<\sigma<1/2-\theta-4\eta$. There exists $B_1=B_1(r,m,\eta,\sigma)>0$ such that for sufficiently large $Q$ and uniformly for $s=(a+it)/L$ with $1\le a\le 2$ and $t\in\R$,
\begin{equation}\label{eq:small-cond}
  \left\|\htop^r M_w\cL_\Pi^\circ(s)\1_{\{C(\Pi)\le Q^{1-\sigma}\}}\right\|_Q
  \ll_{r,g,w,\eta,\sigma,m} Q^{-(m-1)\sigma/4}(1+|t|)^{B_1}.
\end{equation}
\end{proposition}
\begin{proof}
For each divisor $C\mid Q$ with $C\le Q^{1-\sigma}$, choose an integer $\ell\ge 0$ such that $Q^{1-\sigma}\le C'=2^\ell C<2Q^{1-\sigma}$. On $\{C(\Pi)=C\}$,~\eqref{eq:muQ-explicit} and~\eqref{eq:beta-global} give $\dd\mu_Q\le Q^{o(1)}\dd\mu_C\le Q^{o(1)}\dd\mu_{C'}$ (by inclusion of $K_1(2^e)$-fixed spaces). Every prime dividing $C'$ lies in $S_Q$, so the Hecke indices of $M_w\sD_{f_{b,t}}$ are coprime to $C'$ and bounded by $Q^{1/2+4\eta+\theta}=o(C')$ uniformly in $C$. Applying Theorem~\ref{thm:trace} at level $C'$ with $S=S_Q$ and Proposition~\ref{prop:compactmoments}(iv) gives
\[
  \int \htop^{2r}|M_w\sD_{f_{b,t}}|^2\dd\mu_{C'}(\Pi)
  = \cB_{\htop^{2r}}(g)I_m(C')\,\E_*^{(S_Q)}[|M_w\sD_{f_{b,t}}|^2]
  \ll_{r,g,\xi,w,I,m} I_m(C')(1+|t|)^{2B_0}.
\]
Since $I_m(C')\le Q^{(1-\sigma)(m-1)+o(1)}$, $I_m(Q)\ge Q^{m-1}$, and $\tau(Q)=Q^{o(1)}$, summing over $C\mid Q$ ($C\le Q^{1-\sigma}$) and taking square roots yields
\[
  \left\|\htop^r M_w\sD_{f_{b,t}}\1_{\{C(\Pi)\le Q^{1-\sigma}\}}\right\|_Q
  \ll Q^{-(m-1)\sigma/2+o(1)}(1+|t|)^{B_0},
\]
and the same holds for $\ov{\sD_{f_{b,t}}}$.

Inserting $\1_{\{C(\Pi)\le Q^{1-\sigma}\}}$ into the proof of~\eqref{eq:ms-full}, choosing $c=c(m,\eta,\sigma)$ large enough in~\eqref{eq:tail-exp} that the tails have norm $O(Q^{-(m-1)\sigma}(1+|t|)^{B_1})$, and applying the preceding short-sum bounds on $\Re u=3/L$ yields
\[
  \left\|\htop^r M_w\cL_\Pi(s)\1_{\{C(\Pi)\le Q^{1-\sigma}\}}\right\|_Q
  \ll Q^{-(m-1)\sigma/2+o(1)}(1+|t|)^{B_1}.
\]
Multiplying by $|B_\Pi(s)|\le Q^{o(1)}$ (from~\eqref{eq:ba-sum}) and absorbing $Q^{o(1)}$ into $Q^{(m-1)\sigma/4}$ proves~\eqref{eq:small-cond}.
\end{proof}

\section{Evaluation of the mollified moments and proof of Theorem~\ref{thm:main}}\label{sec:moments}

Put $Z_w(\Pi)=M_w(\Pi)L^{(2Q)}(1/2,\Pi)=M_w(\Pi)\cL_\Pi^\circ(0)$. To apply Cauchy--Schwarz to $\Re Z_w$, we evaluate the averages of $Z_w$, $Z_w^2$, and $|Z_w|^2$. For the first two averages we apply Theorem~\ref{thm:trace} with $P_2=1$; for the mean square we invoke the functional equation and apply Theorem~\ref{thm:trace} in the range $ad=o(Q^2)$.

\begin{definition}\label{def:avg}
Let $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ satisfy~\eqref{eq:Bg-pos}. Fix $P_0\ge 2$, $J\ge 1$, $0<\theta<1/2$, and $w$ as in Definition~\ref{def:mollifier}. For sufficiently large $Q$ and integrable $Y$, set
\begin{equation}\label{eq:avg-def}
  \cM_{Q;P_0,J} = \int (P_\Pi^*)^2\dd\mu_{Q;P_0,J}(\Pi), \qquad
  \langle Y\rangle_{Q;P_0,J} = \frac{1}{\cM_{Q;P_0,J}}\int (P_\Pi^*)^2 Y(\Pi)\dd\mu_{Q;P_0,J}(\Pi).
\end{equation}
\end{definition}

In this section we abbreviate $\cM=\cM_{Q;P_0,J}$, $\dd\mu=\dd\mu_{Q;P_0,J}$, $\langle Y\rangle=\langle Y\rangle_{Q;P_0,J}$, and $L=\log Q$. By~\eqref{eq:Pstar-lower}, Proposition~\ref{prop:old}(i), Corollary~\ref{cor:heightmass}, and Corollary~\ref{cor:mass},
\[
  I_m(Q) \ll_{m,g} \sum_{\Pi\in\cF_m(Q)}(P_\Pi^*)^2\omega_g(\Pi)
  \le \cM \le \int (P_\Pi^*)^2\dd\mu_Q(\Pi) \ll_{m,g} I_m(Q),
\]
with constants independent of $P_0,J$. For $Q$ sufficiently large in terms of $g,P_0,J$, Theorem~\ref{thm:trace} with $P_1=P_2=1$ gives
\begin{equation}\label{eq:M-exact}
  \cM_{Q;P_0,J} = \cB_{(P^*)^2}(g)\prod_{p\in S_Q}\cO_p\bigl(f_p^{(P_0,J)}\bigr).
\end{equation}

\begin{proposition}\label{prop:hol-moments}
With the notation of Definition~\ref{def:avg}, as $Q\to\infty$,
\begin{equation}\label{eq:hol-moments}
  \langle Z_w\rangle_{Q;P_0,J} = 1 + o(1), \qquad
  \langle Z_w^2\rangle_{Q;P_0,J} = 1 + o(1).
\end{equation}
\end{proposition}
\begin{proof}
Choose $\eta,\rho$ as in Definition~\ref{def:mollifier}. For $k=1,2$, set $a_k=k+2\eta$ and consider
\begin{equation}\label{eq:Ik-def}
  \cI_k(\Pi) = \frac{1}{2\pi i}\int_{(1/L)}
  (P_\Pi^*)^{2-k}P_\Pi(s)^k M_w(\Pi)^k \cL_\Pi^\circ(s)^k Q^{a_k s}\fL\rho(Ls)\frac{\dd s}{s}.
\end{equation}
We first prove that
\begin{equation}\label{eq:Ik-equiv}
  \int \cI_k(\Pi)\dd\mu(\Pi) = \int (P_\Pi^*)^2 Z_w(\Pi)^k\dd\mu(\Pi) + o(\cM).
\end{equation}
Write $\cL_\Pi^\circ(s)^k=B_\Pi(s)^k\cL_\Pi(s)^k$ and truncate $B_\Pi(s)^k=\sum_{d\ge 1}b_k(d)d^{-s}$ to $B_{\Pi,k}^{[\eta/2]}(s)=\sum_{d\le Q^{\eta/2}}b_k(d)d^{-s}$. On $\Re s=1/L$ ($s=(1+it)/L$), the discarded tail is $O(Q^{-\eta\delta_m/6+o(1)})$ by~\eqref{eq:ba-tail}. Choosing $r$ large enough that $|(P_\Pi^*)^{2-k}P_\Pi(s)^k|\ll_m\htop^r(1+|t|)^r$, using $\mu\le\mu_Q$,~\eqref{eq:ms-full}, Cauchy--Schwarz, Corollary~\ref{cor:heightmass}, and~\eqref{eq:Lrho-decay}, the truncation error in the $\mu$-integral is $O(I_m(Q)Q^{-\eta\delta_m/6+o(1)})=o(\cM)$.

Shifting the truncated integral to $\Re s=-c$ ($c>2$ fixed) picks up the residue $(P_\Pi^*)^2 M_w(\Pi)^k\cL_\Pi(0)^k B_{\Pi,k}^{[\eta/2]}(0)$ at $s=0$. On $\Re s=-c$, set $v=-s$ and apply~\eqref{eq:fe} to $\cL_\Pi(-v)^k$. By~\eqref{eq:ba-sum}, $|B_{\Pi,k}^{[\eta/2]}(-v)|\le Q^{\eta c/2+o(1)}$, while $|M_w|\le Q^{\theta+o(1)}$ and $|\cL_{\wt\Pi}(v)|\ll_c 1$. Lemma~\ref{lem:fe}(iii) and~\eqref{eq:Lrho-decay} bound the shifted integral (up to fixed powers of $\htop$ and $L$) by
\[
  Q^{-a_k c}Q^{\eta c}Q^{\eta c/2+o(1)}C(\Pi)^{kc}Q^{k\theta+o(1)} \le Q^{-\eta c/2+k\theta+o(1)}.
\]
Choosing $c>\max(2,4\theta/\eta)$ makes the shifted integral $o(\cM)$ in mean by Corollary~\ref{cor:heightmass}. Restoring $B_\Pi(0)^k$ at the residue costs $o(\cM)$ by~\eqref{eq:ba-tail} and~\eqref{eq:ms-full} at $s=0$, proving~\eqref{eq:Ik-equiv}.

To evaluate~\eqref{eq:Ik-def}, shift to $\Re s=c_1>2$ and expand $(P_\Pi^*)^{2-k}P_\Pi(s)^k=\sum_{j=0}^{2mk}a_{k,j}(\nu_\Pi)s^j$ (symmetric polynomials with $a_{k,0}(\nu_\Pi)=(P_\Pi^*)^2$). Expanding the Dirichlet series, setting $z=Ls$, and using~\eqref{eq:Va} yields
\[
  \cI_k(\Pi) = M_w(\Pi)^k\sum_{j=0}^{2mk}\frac{a_{k,j}(\nu_\Pi)}{L^j}
  \sum_{n_1,\ldots,n_k}'\left(\prod_{i=1}^k\frac{\lambda_\Pi(n_i)}{\sqrt{n_i}}\right)
  \left.\partial_a^j V_{a,\rho}\!\left(\sum_{i=1}^k x_{n_i}\right)\right|_{a=a_k}.
\]
The sum is finite since the cutoff vanishes for $\sum_i x_{n_i}\ge a_k+\eta$. Including $M_w^k$, the Hecke indices satisfy
\begin{equation}\label{eq:hol-index}
  d=1, \qquad a\le Q^{k+3\eta+k\theta} \le Q^{2+3\eta+2\theta} < Q^{3-5\eta} = o(Q^m)
\end{equation}
by~\eqref{eq:eta-cond} and $m\ge 4$. Since $D(\mathbf{h})$ is bounded for fixed $P_0,J$, Theorem~\ref{thm:trace} applies termwise: $j=0$ gives~\eqref{eq:M-exact} times~\eqref{eq:compact-hol}, and $j\ge 1$ contributes $O(\cM L^{-j})$ by Proposition~\ref{prop:compactmoments}(iii) and Lemma~\ref{lem:local-mass}. Combining this with~\eqref{eq:Ik-equiv} proves~\eqref{eq:hol-moments}.
\end{proof}

\begin{proposition}\label{prop:abs-moment}
With the notation of Definition~\ref{def:avg}, as $Q\to\infty$,
\begin{equation}\label{eq:abs-moment}
  \langle |Z_w|^2\rangle_{Q;P_0,J} = 1 + J_w + o(1).
\end{equation}
\end{proposition}
\begin{proof}
Fix $\eta$ as in~\eqref{eq:eta-cond} and choose $\rho$ in terms of $\eta$ as in Definition~\ref{def:mollifier}. Put
\begin{equation}\label{eq:Iabs-def}
  \cI_{\absm}(\Pi) = \frac{1}{2\pi i}\int_{(1/L)}
  P_\Pi(s)^2\cL_\Pi^\circ(s)\cL_{\wt\Pi}^\circ(s)|M_w(\Pi)|^2 Q^s\fL\rho(Ls)\frac{\dd s}{s}.
\end{equation}
Shifting to $\Re s=-1/L$, picking up the residue $(P_\Pi^*)^2|Z_w(\Pi)|^2$ at $s=0$, substituting $s\mapsto -s$, and using evenness of $\rho$ and~\eqref{eq:fe} for both factors yields
\begin{equation}\label{eq:Iabs-split}
  (P_\Pi^*)^2|Z_w(\Pi)|^2 = \cI_{\absm}(\Pi) + \cI_{\absm}^\vee(\Pi),
\end{equation}
where $\cI_{\absm}^\vee$ is~\eqref{eq:Iabs-def} with $P_\Pi(s)^2$ replaced by
\[
  \wt P_\Pi(s) = P_\Pi(-s)^2\left(\frac{C(\Pi)}{Q}\right)^{2s}
  G_\Pi(s)G_{\wt\Pi}(s)R_\Pi(s)R_{\wt\Pi}(s),
\]
using $\epsilon_\Pi\epsilon_{\wt\Pi}=1$ and $Q^{-s}C(\Pi)^{2s}=Q^s(C(\Pi)/Q)^{2s}$.

Fix $0<\sigma<1/2-\theta-4\eta$ and write $s=(1+it)/L$. Since $C(\Pi)\le Q$, $\Re(2s\log(C(\Pi)/Q))\le 0$, so $|e^z-1|\le |z|$ for $\Re z\le 0$ gives, when $C(\Pi)>Q^{1-\sigma}$,
\[
  \left|\left(\frac{C(\Pi)}{Q}\right)^{2s}-1\right|
  \le \frac{2|1+it|}{L}\log\frac{Q}{C(\Pi)} \le 2\sigma(1+|t|).
\]
By Lemma~\ref{lem:fe}(iii) and~\eqref{eq:height}, $G_\Pi(0)G_{\wt\Pi}(0)=1$ and the derivatives of $G_\Pi G_{\wt\Pi}$ and $P_\Pi(\pm s)^2$ along the segment from $0$ to $s$ are $\ll_m\htop^K(1+|t|)^K$, so their variation is $\ll_m L^{-1}\htop^K(1+|t|)^{K+1}$. Combining this with~\eqref{eq:R-prod} and $|(C(\Pi)/Q)^{2s}|\le 1$ gives (increasing $K$ if needed)
\[
  |\wt P_\Pi(s)-P_\Pi(s)^2| \ll_m \htop^K(1+|t|)^K
  \begin{cases}
    \sigma + o(1), & C(\Pi)>Q^{1-\sigma},\\
    1, & C(\Pi)\le Q^{1-\sigma},
  \end{cases}
\]
with implied constant independent of $\sigma$. Writing $|M_w|^2|\cL_\Pi^\circ(s)\cL_{\wt\Pi}^\circ(s)|=|M_w\cL_\Pi^\circ(s)|\,|M_w\cL_\Pi^\circ(\ov s)|$, for either conductor subset $\cU$ Cauchy--Schwarz and $\mu\le\mu_Q$ bound the integral against $\htop^K\dd\mu/\cM$ by $O(\|\htop^K M_w\cL_\Pi^\circ(s)\1_{\cU}\|_Q\|M_w\cL_\Pi^\circ(\ov s)\1_{\cU}\|_Q)$. Applying~\eqref{eq:ms-circ} (whose exponent is independent of $\sigma$) on $\{C(\Pi)>Q^{1-\sigma}\}$ and~\eqref{eq:small-cond} on $\{C(\Pi)\le Q^{1-\sigma}\}$, and integrating against~\eqref{eq:Lrho-decay}, we find
\[
  \frac{1}{\cM}\int|\cI_{\absm}^\vee(\Pi)-\cI_{\absm}(\Pi)|\dd\mu(\Pi)
  \ll_{g,w,\eta,m} \sigma + o(1) + O_{g,w,\eta,\sigma,m}\bigl(Q^{-(m-1)\sigma/2}\bigr).
\]
Taking $\limsup_{Q\to\infty}$ for fixed $\sigma>0$ gives
\[
  \limsup_{Q\to\infty}\frac{1}{\cM}\int|\cI_{\absm}^\vee(\Pi)-\cI_{\absm}(\Pi)|\dd\mu(\Pi)
  \ll_{g,w,\eta,m} \sigma.
\]
Since the left-hand side does not depend on $\sigma$, letting $\sigma\downarrow 0$ in~\eqref{eq:Iabs-split} yields
\begin{equation}\label{eq:Iabs-double}
  \int (P_\Pi^*)^2|Z_w(\Pi)|^2\dd\mu(\Pi) = 2\int\cI_{\absm}(\Pi)\dd\mu(\Pi) + o(\cM).
\end{equation}

Finally, shifting~\eqref{eq:Iabs-def} to $\Re s=c_1>2$, writing $P_\Pi(s)^2=\sum_{j=0}^{4m}c_j(\nu_\Pi)s^j$ ($c_0(\nu_\Pi)=(P_\Pi^*)^2$), and using~\eqref{eq:Va} gives
\[
  \cI_{\absm}(\Pi) = |M_w(\Pi)|^2\sum_{j=0}^{4m}\frac{c_j(\nu_\Pi)}{L^j}
  \sum_{n,n'}'\frac{\lambda_\Pi(n)\ov{\lambda_\Pi(n')}}{\sqrt{nn'}}
  \left.\partial_a^j V_{a,\rho}(x_n+x_{n'})\right|_{a=1}.
\]
The support forces $nn'\le Q^{1+\eta}$, so together with $|M_w|^2$ the two Hecke indices satisfy
\begin{equation}\label{eq:abs-index}
  ad \le Q^{1+\eta+2\theta} < Q^{2-7\eta} = o(Q^2)
\end{equation}
by~\eqref{eq:eta-cond}. Applying Theorem~\ref{thm:trace},~\eqref{eq:M-exact}, and Proposition~\ref{prop:compactmoments}(ii),(iii) yields $\cM^{-1}\int\cI_{\absm}\dd\mu=(1+J_w)/2+o(1)+\sum_{j=1}^{4m}O(L^{-j})$. Substituting into~\eqref{eq:Iabs-double} proves~\eqref{eq:abs-moment}.
\end{proof}

The auxiliary factor $(P_\Pi^*)^2$ also appears in Section~\ref{sec:density}; we remove it in both proofs via the next lemma.

\begin{lemma}\label{lem:deweight}
Let $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ satisfy~\eqref{eq:Bg-pos}. For every sufficiently small $\eps>0$ (depending on $g,m$), there exists $h\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ such that:

\smallskip
\textup{(i)} $\cB(g*h)>0$;

\smallskip
\textup{(ii)} $\omega_{g*h}(\Pi)=|\cS h(\nu_\Pi)|^2\omega_g(\Pi)$ for every $\Pi\in\cF_m(Q)$;

\smallskip
\textup{(iii)} with $P^*(\nu)=\prod_{j=1}^m(1/4-\nu_j^2)$,
\begin{equation}\label{eq:deweight-error}
  \bigl|P^*(\nu)^2|\cS h(\nu)|^2 - 1\bigr| \ll_m \eps P^*(\nu)^2 \qquad (\nu\in\Omega_{\sph}).
\end{equation}
\end{lemma}
\begin{proof}
On $\Omega_{\sph}$, $P^*(\nu)=\prod_{j=1}^m|1/2+\nu_j|^2$ is bounded below by $\delta_m^{2m}$ and tends to $+\infty$ as $\nu$ leaves compact subsets, so $1/P^*\in C_0(\Omega_{\sph})$ is strictly positive. By Lemma~\ref{lem:sw}, choose $h$ with $\sup_{\nu\in\Omega_{\sph}}|\cS h(\nu)-1/P^*(\nu)|<\eps$. Let $\mu_{\Wh,g}$ be the measure from Lemma~\ref{lem:no-collision}, of total mass $\cB(g)>0$. Pick a compact set $K\subset\Omega_{\sph}$ with $\mu_{\Wh,g}(K)>0$ and set $m_K=\min_{\nu\in K}1/P^*(\nu)$. For $\eps<m_K/2$,
\[
  \cB(g*h) = \int_{\Omega_{\sph}}|\cS h(\nu)|^2\dd\mu_{\Wh,g}(\nu)
  \ge \frac{m_K^2}{4}\mu_{\Wh,g}(K) > 0,
\]
proving~(i). Part~(ii) follows from $\cS(g*h)=(\cS g)(\cS h)$ and~\eqref{eq:harmonic-weight}. Finally, $|P^*(\nu)\cS h(\nu)-1|\le\eps P^*(\nu)$ implies $|P^*(\nu)^2|\cS h(\nu)|^2-1|\le 2\eps P^*(\nu)+\eps^2 P^*(\nu)^2$, and~\eqref{eq:Pstar-lower} gives~\eqref{eq:deweight-error} for $\eps<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $\theta,w$ as in Definition~\ref{def:mollifier} and put $R_w=\Re Z_w$. Since $2R_w^2=|Z_w|^2+\Re(Z_w^2)$, Propositions~\ref{prop:hol-moments} and~\ref{prop:abs-moment} give $\langle R_w\rangle=1+o(1)$ and $\langle R_w^2\rangle=1+J_w/2+o(1)$ for fixed $P_0,J$. Write $\cC_Q^*=\{\Pi\in\cF_m(Q):L(1/2,\Pi)\neq 0\}$. Given $\eps_1>0$, using~\eqref{eq:old-tail} with $(P^*)^2$,~\eqref{eq:eis-zero} with a sufficiently high power of $\htop$, and $\cM\asymp_{m,g}I_m(Q)$, we may fix $P_0$ and then $J$ so that $\langle\1_{\cF_m(Q)^c}\rangle<\eps_1$ for all sufficiently large $Q$. By Cauchy--Schwarz,
\begin{align*}
  \langle\1_{\cF_m(Q)}R_w\rangle
  &\ge \langle R_w\rangle - \langle\1_{\cF_m(Q)^c}\rangle^{1/2}\langle R_w^2\rangle^{1/2}
   \ge 1 - O_w(\sqrt{\eps_1}) - o(1),\\
  \langle\1_{\cF_m(Q)}R_w^2\rangle
  &\le \langle R_w^2\rangle = 1 + J_w/2 + o(1).
\end{align*}
By~\eqref{eq:lrs}, $B_\Pi(0)$ is finite and nonzero; since $\cL_\Pi^\circ(0)=B_\Pi(0)L(1/2,\Pi)$, we have $R_w(\Pi)=0$ on $\cF_m(Q)\setminus\cC_Q^*$. Since $\mu(\{\Pi\})=\omega_g(\Pi)$ for $\Pi\in\cF_m(Q)$ and $\langle\1_{\cF_m(Q)}\rangle\le 1$, Cauchy--Schwarz yields, for $\eps_1$ small,
\begin{equation}\label{eq:aux-prop}
  \frac{\sum_{\Pi\in\cC_Q^*}(P_\Pi^*)^2\omega_g(\Pi)}
       {\sum_{\Pi\in\cF_m(Q)}(P_\Pi^*)^2\omega_g(\Pi)}
  = \frac{\langle\1_{\cC_Q^*}\rangle}{\langle\1_{\cF_m(Q)}\rangle}
  \ge \frac{\langle\1_{\cF_m(Q)}R_w\rangle^2}{\langle\1_{\cF_m(Q)}R_w^2\rangle}
  \ge \frac{(1-O_w(\sqrt{\eps_1})-o(1))^2}{1+J_w/2+o(1)}.
\end{equation}
Taking $\liminf_{Q\to\infty}$ and letting $\eps_1\downarrow 0$ shows that for every $g$ satisfying~\eqref{eq:Bg-pos},
\begin{equation}\label{eq:aux-liminf}
  \liminf_{Q\to\infty}
  \frac{\sum_{\Pi\in\cC_Q^*}(P_\Pi^*)^2\omega_g(\Pi)}
       {\sum_{\Pi\in\cF_m(Q)}(P_\Pi^*)^2\omega_g(\Pi)}
  \ge \frac{1}{1+J_w/2}.
\end{equation}

Choose $h$ as in Lemma~\ref{lem:deweight} and apply~\eqref{eq:aux-liminf} to $g*h$. By~\eqref{eq:deweight-error} and Corollary~\ref{cor:mass},
\[
  \sum_{\Pi\in\cC_Q^*}(P_\Pi^*)^2\omega_{g*h}(\Pi)
  = \sum_{\Pi\in\cC_Q^*}\omega_g(\Pi) + O_{g,m}\bigl(\eps I_m(Q)\bigr),
\]
and the same estimate holds with $\cF_m(Q)$ in place of $\cC_Q^*$. Since $\sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)\asymp_{m,g}I_m(Q)$, taking $\liminf_{Q\to\infty}$ and letting $\eps\downarrow 0$ yields
\begin{equation}\label{eq:final-w}
  \liminf_{Q\to\infty}
  \frac{\sum_{\Pi\in\cC_Q^*}\omega_g(\Pi)}{\sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)}
  \ge \frac{1}{1+J_w/2}.
\end{equation}
Finally, pick nonnegative $q_j\in C_c^\infty(0,\theta)$ of integral $1$ converging in $L^2(0,\theta)$ to $\theta^{-1}\1_{(0,\theta)}$, and set $w_j(x)=\int_x^\infty q_j(y)\dd y$. Then $w_j$ satisfies the conditions of Definition~\ref{def:mollifier} with $J_{w_j}=\int_0^\theta q_j(y)^2\dd y\to\theta^{-1}$. Applying~\eqref{eq:final-w} to $w_j$, letting $j\to\infty$, and then letting $\theta\uparrow 1/2$ gives the lower bound $\sup_{0<\theta<1/2}2\theta/(1+2\theta)=1/2$, proving Theorem~\ref{thm:main}.
\end{proof}

\section{One-level density under GRH and proofs of Theorem~\ref{thm:density} and Corollaries~\ref{cor:order}--\ref{cor:grh-nonvanishing}}\label{sec:density}

Let $\Pi=\pi_1\boxplus\cdots\boxplus\pi_k$ be as in~\eqref{eq:isobaric}, spherical at infinity with $C(\Pi)\mid Q$. We define $\cZ_\Pi$ in~\eqref{eq:zero-stat} by summing over the nontrivial zeros of the standard $L$-functions $L(s,\pi_r)$, counted with multiplicity, keeping the same scale $L=\log Q$ for every $\Pi$. If $\pi_r=\sigma_r|\det|^{it_r}$, these zeros are obtained from the nontrivial zeros of $L(s,\sigma_r)$ by translation by $-it_r$; in degree one, $\sigma_r$ corresponds to an even primitive Dirichlet character (possibly the trivial character of conductor $1$). In Lemmas~\ref{lem:explicit} and~\ref{lem:prime-power-avg} we use the entire extension of the test function, without assuming GRH.

\begin{definition}\label{def:zero-test}
For $Q\ge 2$ ($L=\log Q$) and a real even Schwartz function $\phi\in\sS(\R)$, define
\begin{equation}\label{eq:zero-test}
  h_{\Pi,\phi}(x) = \phi(x)P_\Pi\!\left(\frac{2\pi ix}{L}\right)P_\Pi\!\left(-\frac{2\pi ix}{L}\right),
  \qquad x\in\R.
\end{equation}
For each prime $p$ and integer $j\ge 1$, set $t_{\Pi,j}(p)=\sum_{i=1}^m\alpha_i(\Pi_p)^j$ using the parameters of Definition~\ref{def:conductor-newform}(iii). If $\wh\phi$ has compact support, put
\begin{equation}\label{eq:good-prime-sum}
  \cP_\Pi(\phi) = \frac{1}{L}\sum_{p\notin S_Q}\sum_{j\ge 1}\frac{\log p}{p^{j/2}}
  t_{\Pi,j}(p)\,\wh{h_{\Pi,\phi}}\!\left(\frac{j\log p}{L}\right),
\end{equation}
which is a finite sum by~\eqref{eq:h-fourier} below.
\end{definition}

\begin{lemma}\label{lem:explicit}
Let $\phi\in\sS(\R)$ be real and even with $\supp\wh\phi\subset(-\sigma,\sigma)$ for some fixed $\sigma>0$.

\smallskip
\textup{(i)} Writing $P_\Pi(s)P_\Pi(-s)=\sum_{r=0}^{2m}c_{2r}(\nu_\Pi)s^{2r}$ (where each $c_{2r}$ is a symmetric polynomial with $c_0(\nu_\Pi)=(P_\Pi^*)^2$), we have
\begin{equation}\label{eq:h-fourier}
  \wh{h_{\Pi,\phi}}(u) = \sum_{r=0}^{2m} c_{2r}(\nu_\Pi)L^{-2r}\wh\phi^{(2r)}(u),
\end{equation}
and in particular $\supp\wh{h_{\Pi,\phi}}\subset(-\sigma,\sigma)$.

\smallskip
\textup{(ii)} We have
\begin{align}
  \cZ_\Pi(h_{\Pi,\phi})
  &= \frac{\log C(\Pi)}{L}\,\wh{h_{\Pi,\phi}}(0)
   + \frac{2}{L}\int_{\R} h_{\Pi,\phi}(x)\,\Re\sum_{i=1}^m
     \frac{\gr'}{\gr}\!\left(\frac{1}{2}+\nu_i+\frac{2\pi ix}{L}\right)\dd x \notag\\
  &\quad - \frac{2}{L}\Re\sum_p\sum_{j\ge 1}\frac{\log p}{p^{j/2}}
     t_{\Pi,j}(p)\,\wh{h_{\Pi,\phi}}\!\left(\frac{j\log p}{L}\right). \label{eq:explicit-formula}
\end{align}

\smallskip
\textup{(iii)} There exists an integer $K_0=K_0(m)\ge 1$ such that uniformly in $\Pi$,
\begin{equation}\label{eq:explicit-approx}
  \cZ_\Pi(h_{\Pi,\phi})
  = \frac{\log C(\Pi)}{L}(P_\Pi^*)^2\wh\phi(0) - 2\Re\cP_\Pi(\phi)
    + o_\phi(1)\,\htop(\nu_\Pi)^{K_0}.
\end{equation}
\end{lemma}
\begin{proof}
Since $(-2\pi ix)^{2r}=(2\pi ix)^{2r}$, differentiating the Fourier integral $2r$ times proves~\eqref{eq:h-fourier}.

By Fourier inversion, $\phi$ and $h_{\Pi,\phi}$ extend to entire functions of exponential type, rapidly decaying in every horizontal strip. Each constituent $\pi_r$ in~\eqref{eq:isobaric} satisfies~\eqref{eq:lrs}, so the hypotheses of~\cite[(4.4), Proposition~4.4]{ST} hold for each constituent. We apply~\cite[Proposition~4.4]{ST} to each constituent with test function $t\mapsto h_{\Pi,\phi}(Lt/(2\pi))$ in the variable $s=1/2+it$ and sum the resulting identities. Polar terms arise only from degree-one constituents $|\cdot|^{it_r}$, which contribute poles at $s-1/2=\pm 1/2-it_r$; these are canceled (with multiplicity) by $P_\Pi(s-1/2)$ and $P_\Pi(1/2-s)$ because $it_r$ occurs among the $\nu_i$. The conductor terms add to $\log C(\Pi)$ by Lemma~\ref{lem:reeder}(ii). Unitarity ($t_{\wt\Pi,j}(p)=\ov{t_{\Pi,j}(p)}$ and $\{\ov{\nu_i}\}=\{-\nu_i\}$), reality and evenness of $h_{\Pi,\phi}$, and shifting the integrals involving $\gr'/\gr$ to $\Re s=1/2$ (allowed by~\eqref{eq:lrs}) produce~\eqref{eq:explicit-formula}.

For~(iii),~\eqref{eq:height} and~\eqref{eq:h-fourier} give $\wh{h_{\Pi,\phi}}(0)=(P_\Pi^*)^2\wh\phi(0)+O_{\phi,m}(\htop(\nu_\Pi)^{K_0}L^{-2})$. By Stirling's formula and~\eqref{eq:lrs}, $|\frac{\gr'}{\gr}(\frac{1}{2}+\nu_i+\frac{2\pi ix}{L})|\ll_m\log(2+|\nu_i|+|x|)$, so the archimedean integral is $O_{\phi,m}(\htop(\nu_\Pi)^{K_0}/L)$. Finally,~\eqref{eq:lrs} and Lemma~\ref{lem:primebound} bound the terms with $p\mid 2Q$ by
\[
  \ll_{\phi,m}\frac{\htop(\nu_\Pi)^{K_0}}{L}\sum_{p\mid 2Q}\sum_{j\ge 1}\frac{\log p}{p^{j\delta_m}}
  \ll_{\phi,m}\frac{\htop(\nu_\Pi)^{K_0}}{L}\sum_{p\mid 2Q}\frac{\log p}{p^{\delta_m}}
  = o_\phi(1)\,\htop(\nu_\Pi)^{K_0},
\]
establishing~\eqref{eq:explicit-approx}.
\end{proof}

\begin{lemma}\label{lem:prime-power-avg}
\textup{(i)} For every integer $j\ge 1$,
\begin{equation}\label{eq:hook-haar}
  \tr(U^j) = \sum_{v=0}^{\min(j-1,m-1)}(-1)^v s_{(j-v,1^v)}(U), \qquad
  \kappa_j := \int_{\SU(m)}\tr(U^j)\dd U = (-1)^{m-1}\1_{j=m}.
\end{equation}

\smallskip
\textup{(ii)} Let $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$ and fix $P_0\ge 2$ and $J\ge 1$. For every real even $\phi\in\sS(\R)$ with $\supp\wh\phi\subset(-\sigma,\sigma)$ and $0<\sigma<m$, as $Q\to\infty$,
\begin{equation}\label{eq:zero-mean}
  \int\left\{\cZ_\Pi(h_{\Pi,\phi}) - \frac{\log C(\Pi)}{\log Q}(P_\Pi^*)^2\wh\phi(0)\right\}
  \dd\mu_{Q;P_0,J}(\Pi) = o(I_m(Q)).
\end{equation}
\end{lemma}
\begin{proof}
Setting $F_1(x)=\det(1-xU)^{-1}=\sum_{r\ge 0}h_r(U)x^r$ and $F_1(x)^{-1}=\sum_{v=0}^m(-1)^v e_v(U)x^v$, comparing coefficients of $x^j$ in $xF_1'(x)/F_1(x)$ gives
\[
  \tr(U^j) = \sum_{v=0}^{\min(j-1,m)}(-1)^v(j-v)h_{j-v}(U)e_v(U).
\]
By Pieri's rule, each product $h_{j-v}(U)e_v(U)$ is a sum of at most two Schur polynomials indexed by hook partitions, namely $s_{(j-v,1^v)}(U)+s_{(j-v+1,1^{v-1})}(U)$ (omitting the second term when $v=0$, with the convention that $s_\lambda(U)=0$ if $\ell(\lambda)>m$). Collecting the two contributions to $s_{(j-v,1^v)}(U)$ gives the coefficient $(-1)^v(j-v)+(-1)^{v+1}(j-v-1)=(-1)^v$ (the second term being absent when $v=j-1$), yielding the first identity of~\eqref{eq:hook-haar}. On $\SU(m)$, $s_\lambda$ integrates to $1$ precisely when all $m$ parts of $\lambda$ are equal (a power of $\det U=1$) and to $0$ otherwise; among hooks of positive size, only $(1^m)$ has $m$ equal parts, giving the second identity.

For~(ii), by~\eqref{eq:h-fourier} every nonzero term in~\eqref{eq:good-prime-sum} has $p^j\le Q^\sigma=o(Q^m)$, each $c_{2r}$ is a symmetric polynomial, and $D(\mathbf{h})$ is bounded for fixed $P_0,J$. Applying Theorem~\ref{thm:trace} with $a=p^j$ and $d=1$ replaces $t_{\Pi,j}(p)$ by $\kappa_j$. Since $0\le\cO_\ell(f_\ell^{(P_0,J)})\le I_{m,\ell}(v_\ell(Q))$ by~\eqref{eq:local-inv} and $m\ge 4$,
\[
  \int\cP_\Pi(\phi)\dd\mu_{Q;P_0,J}(\Pi)
  \ll_{g,\phi} \frac{I_m(Q)}{L}\sum_p\frac{\log p}{p^{m/2}}
  \ll_{g,\phi} \frac{I_m(Q)}{L}.
\]
Integrating~\eqref{eq:explicit-approx} against $\mu_{Q;P_0,J}\le\mu_Q$ and invoking Corollary~\ref{cor:heightmass} proves~\eqref{eq:zero-mean}.
\end{proof}

From this point on we assume GRH as in Theorem~\ref{thm:density}; in particular, for every cuspidal constituent the arguments of the test functions in~\eqref{eq:zero-stat} are real. To pass from~\eqref{eq:zero-mean} to $\cF_m(Q)$ for test functions $\phi$ that need not be nonnegative, we majorize $|\phi|$ by a nonnegative Schwartz function $\Psi$ with $\supp\wh\Psi\subset(-1,1)$ and estimate the second moment of $\cZ_\Pi(\Psi)$ on the full generic spectrum.

\begin{lemma}\label{lem:zero-second}
Assume GRH as in Theorem~\ref{thm:density}. For $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$, $\Phi\in\sS(\R)$, and every fixed integer $r\ge 0$,
\begin{equation}\label{eq:zero-second}
  \int\htop(\nu_\Pi)^r\cZ_\Pi(|\Phi|)^2\dd\mu_Q(\Pi) \ll_{r,\Phi,g} I_m(Q).
\end{equation}
\end{lemma}
\begin{proof}
Fix $0<b<1$ and choose a real even $\psi_0\in C_c^\infty(-b/2,b/2)$ of integral $1$. Since $\check\psi_0(0)=1$, choose $0<\alpha<1$ with $|\check\psi_0(\alpha x)|\ge 1/2$ for $|x|\le 1$, and set
\[
  \Psi_0(x) = 4|\check\psi_0(\alpha x)|^2, \qquad
  d_n = \sup_{|x-n|\le 1}\bigl(|\Phi(x)|+|\Phi(-x)|\bigr), \qquad
  \Psi(x) = \sum_{n\in\Z} d_n\Psi_0(x-n).
\]
Rapid decay of $(d_n)$ gives convergence in $\sS(\R)$; $\Psi$ is real, even, satisfies $\Psi\ge|\Phi|$, and has $\supp\wh\Psi\subset(-\alpha b,\alpha b)\subset(-b,b)$.

Applying~\eqref{eq:explicit-approx} to $\Psi$ (with $C(\Pi)\mid Q$) yields $\cZ_\Pi(h_{\Pi,\Psi})=-2\Re\cP_\Pi(\Psi)+O_\Psi(\htop(\nu_\Pi)^{K_0})$. Let $\kappa_j=(-1)^{m-1}\1_{j=m}$ as in~\eqref{eq:hook-haar}, and let $\wt\cP_\Pi(\Psi)$ denote~\eqref{eq:good-prime-sum} with $t_{\Pi,j}(p)$ replaced by $t_{\Pi,j}(p)-\kappa_j$. Since $m\ge 4$, $|\cP_\Pi(\Psi)-\wt\cP_\Pi(\Psi)|\ll_\Psi\htop(\nu_\Pi)^{K_0}/L$, so by Corollary~\ref{cor:heightmass} it suffices to bound $\int\htop(\nu_\Pi)^r|\wt\cP_\Pi(\Psi)|^2\dd\mu_Q(\Pi)$.

Expand the square using~\eqref{eq:h-fourier}, applying Theorem~\ref{thm:trace} separately to the terms of degrees $j$ and $0$ in $t_{\Pi,j}(p)-\kappa_j$. In each application the indices $a,d$ satisfy $a\le p_1^{j_1}\le Q^b$ and $d\le p_2^{j_2}\le Q^b$, whence $ad\le Q^{2b}=o(Q^2)$. After recombining the terms, the contribution from $p_1\neq p_2$ vanishes since $\E_*^{(S_Q)}[\tr(U_p^j)-\kappa_j]=0$, while for $p_1=p_2=p$ we use $|\tr(U_p^j)-\kappa_j|\le m+1$ on $\SU(m)$. Hence
\begin{align*}
  \int\htop(\nu_\Pi)^r|\wt\cP_\Pi(\Psi)|^2\dd\mu_Q(\Pi)
  &\ll_{r,\Psi,g} \frac{I_m(Q)}{L^2}\sum_{p\le Q^b}(\log p)^2\left(\sum_{j\ge 1}p^{-j/2}\right)^2\\
  &\ll_{r,\Psi,g} \frac{I_m(Q)}{L^2}\sum_{p\le Q^b}\frac{(\log p)^2}{p}
   \ll_{r,\Psi,g} I_m(Q),
\end{align*}
giving $\int\htop(\nu_\Pi)^r\cZ_\Pi(h_{\Pi,\Psi})^2\dd\mu_Q(\Pi)\ll_{r,\Psi,g}I_m(Q)$. By GRH, every argument of $\Psi$ in the sum over zeros is real, and for $x\in\R$, Lemma~\ref{lem:fe}(i) yields $h_{\Pi,\Psi}(x)=\Psi(x)|P_\Pi(2\pi ix/L)|^2\gg_m\Psi(x)\ge|\Phi(x)|\ge 0$, whence~\eqref{eq:zero-second} follows by positivity.
\end{proof}

\begin{proposition}\label{prop:weighted-density}
Assume GRH as in Theorem~\ref{thm:density}. Let $g\in C_c^\infty(K_\infty\backslash G(\R)/K_\infty)$, and let $\phi\in\sS(\R)$ be real and even with $\supp\wh\phi\subset(-m,m)$. As $Q\to\infty$,
\begin{equation}\label{eq:zero-weighted}
  \sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)(P_\Pi^*)^2\bigl(\cZ_\Pi(\phi)-\wh\phi(0)\bigr) = o(I_m(Q)).
\end{equation}
\end{proposition}
\begin{proof}
Choose $0<\sigma<m$ with $\supp\wh\phi\subset(-\sigma,\sigma)$ and put $\Phi(x)=(1+x^{4m})\phi(x)\in\sS(\R)$. By Lemma~\ref{lem:explicit}(i), for some $K_1=K_1(m)$,
\[
  \bigl|P_\Pi(2\pi ix/L)P_\Pi(-2\pi ix/L)-(P_\Pi^*)^2\bigr|
  \ll_m \htop(\nu_\Pi)^{K_1}L^{-2}(1+x^{4m}) \qquad (x\in\R),
\]
so by GRH, $|\cZ_\Pi(h_{\Pi,\phi})-(P_\Pi^*)^2\cZ_\Pi(\phi)|\ll_m L^{-2}\htop(\nu_\Pi)^{K_1}\cZ_\Pi(|\Phi|)$. Integrating against $\dd\mu_{Q;P_0,J}\le\dd\mu_Q$ yields $O_{g,\phi}(I_m(Q)/L^2)$ by Cauchy--Schwarz, Corollary~\ref{cor:heightmass}, and Lemma~\ref{lem:zero-second}. Setting
\[
  Y_\Pi = (P_\Pi^*)^2\left(\cZ_\Pi(\phi)-\frac{\log C(\Pi)}{L}\wh\phi(0)\right),
\]
Lemma~\ref{lem:prime-power-avg}(ii) gives $\int Y_\Pi\dd\mu_{Q;P_0,J}(\Pi)=o(I_m(Q))$, while Lemma~\ref{lem:zero-second} and Corollary~\ref{cor:heightmass} give $\int|Y_\Pi|^2\dd\mu_Q(\Pi)\ll_{g,\phi}I_m(Q)$. Applying Cauchy--Schwarz on $\cF_m(Q)^c$ with~\eqref{eq:old-tail} and~\eqref{eq:eis-zero} gives
\[
  \left|\int_{\cF_m(Q)^c}Y_\Pi\dd\mu_{Q;P_0,J}(\Pi)\right|
  \ll_{g,\phi} I_m(Q)\sqrt{E(P_0,J)} + o(I_m(Q)).
\]
Since $C(\Pi)=Q$ and $\mu_{Q;P_0,J}(\{\Pi\})=\omega_g(\Pi)$ on $\cF_m(Q)$,
\[
  \limsup_{Q\to\infty}\frac{1}{I_m(Q)}
  \left|\sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)(P_\Pi^*)^2\bigl(\cZ_\Pi(\phi)-\wh\phi(0)\bigr)\right|
  \ll_{g,\phi}\sqrt{E(P_0,J)}.
\]
Letting $J\to\infty$ and then $P_0\to\infty$ establishes~\eqref{eq:zero-weighted}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
Let $g$ satisfy~\eqref{eq:Bg-pos} and take $h$ from Lemma~\ref{lem:deweight} for small $\eps>0$. Applying~\eqref{eq:zero-weighted} with $g*h$ in place of $g$ yields
\[
  \sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)(P_\Pi^*)^2|\cS h(\nu_\Pi)|^2
  \bigl(\cZ_\Pi(\phi)-\wh\phi(0)\bigr) = o(I_m(Q)).
\]
By~\eqref{eq:deweight-error}, replacing $(P_\Pi^*)^2|\cS h(\nu_\Pi)|^2$ by $1$ introduces an error of at most
\[
  \ll_{m,\phi}\eps\sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)(P_\Pi^*)^2\bigl(1+\cZ_\Pi(|\phi|)\bigr)
  \ll_{g,\phi}\eps I_m(Q),
\]
by Cauchy--Schwarz, Corollary~\ref{cor:heightmass}, and Lemma~\ref{lem:zero-second} for $g$. Dividing by $\sum_{\Pi\in\cF_m(Q)}\omega_g(\Pi)\asymp_{m,g}I_m(Q)$ (Corollary~\ref{cor:mass}) gives $\limsup_{Q\to\infty}|\E_{Q,g}[\cZ_\Pi(\phi)]-\wh\phi(0)|\ll_{g,\phi}\eps$. Letting $\eps\downarrow 0$ proves~\eqref{eq:one-level}.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:order} and~\ref{cor:grh-nonvanishing}]
Fix $0<\sigma<m$, choose a real even $f\in C_c^\infty(-\sigma/2,\sigma/2)$ of integral $1$, and set $\phi(x)=|\check f(x)|^2$. Then $\phi\in\sS(\R)$ is real, even, and nonnegative, $\phi(0)=1$, $\supp\wh\phi=\supp(f*f)\subset(-\sigma,\sigma)$, and $\wh\phi(0)=\int_{\R}|f(u)|^2\dd u$ by Plancherel's theorem. By GRH and the nonnegativity of $\phi$, each central zero contributes $1$ to $\cZ_\Pi(\phi)$ and every other zero contributes a nonnegative term, so $\ord_{s=1/2}L(s,\Pi)\le\cZ_\Pi(\phi)$, and Theorem~\ref{thm:density} gives
\[
  \limsup_{Q\to\infty}\E_{Q,g}\!\left[\ord_{s=1/2}L(s,\Pi)\right]
  \le \lim_{Q\to\infty}\E_{Q,g}[\cZ_\Pi(\phi)] = \int_{\R}|f(u)|^2\dd u.
\]
Approximating $\sigma^{-1}\1_{[-\sigma/2,\sigma/2]}$ in $L^2(\R)$ by such $f$ yields the bound $1/\sigma$, and letting $\sigma\uparrow m$ proves Corollary~\ref{cor:order}. Finally, $\1_{L(1/2,\Pi)=0}\le\ord_{s=1/2}L(s,\Pi)$ implies
\[
  \liminf_{Q\to\infty}\E_{Q,g}[\1_{L(1/2,\Pi)\neq 0}]
  = 1 - \limsup_{Q\to\infty}\E_{Q,g}[\1_{L(1/2,\Pi)=0}]
  \ge 1 - \frac{1}{m},
\]
proving Corollary~\ref{cor:grh-nonvanishing}.
\end{proof}


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt plus 1pt}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\bibitem{Anon}
Anonymous, \emph{constantterm/gln}, Lean repository (commit \texttt{2e2c0bfdd88e}),
December 2026, \url{https://github.com/constantterm/gln}.

\bibitem{Blo}
V.~Blomer, \emph{Density theorems for $\GL(n)$},
Invent. Math. \textbf{232} (2023), 683--711.

\bibitem{BBM}
V.~Blomer, J.~Buttcane and P.~Maga,
\emph{Applications of the Kuznetsov formula on $\GL(3)$ II: the level aspect},
Math. Ann. \textbf{369} (2017), 723--759.

\bibitem{BHM}
V.~Blomer, G.~Harcos and P.~Maga,
\emph{Analytic properties of spherical cusp forms on $\GL(n)$},
J. Anal. Math. \textbf{140} (2020), 483--510.

\bibitem{CS}
W.~Casselman and J.~Shalika,
\emph{The unramified principal series of $p$-adic groups. II. The Whittaker function},
Compositio Math. \textbf{41} (1980), 207--231.

\bibitem{Duk}
W.~Duke, \emph{The critical order of vanishing of automorphic $L$-functions with large level},
Invent. Math. \textbf{119} (1995), 165--174.

\bibitem{GJ}
R.~Godement and H.~Jacquet,
\emph{Zeta Functions of Simple Algebras},
Lecture Notes in Math., vol.~260, Springer, Berlin, 1972.

\bibitem{GK}
D.~Goldfeld and A.~Kontorovich,
\emph{On the $\GL(3)$ Kuznetsov formula with applications to symmetry types of families of $L$-functions},
Automorphic Representations and $L$-Functions,
Tata Inst. Fundam. Res. Stud. Math., vol.~22, Tata Inst. Fund. Res., Mumbai, 2013, pp.~263--310.

\bibitem{Hu18}
Y.~Hu, \emph{Sup norm on $\PGL_n$ in depth aspect},
\arxivref{1809.00617} (2018).

\bibitem{Hu24}
Y.~Hu, \emph{The Petersson/Kuznetsov trace formula with prescribed local ramifications},
Amer. J. Math. \textbf{146} (2024), no.~5, 1193--1252.

\bibitem{HN23}
Y.~Hu and P.~D.~Nelson,
\emph{Subconvex bounds for $U_{n+1}\times U_n$ in horizontal aspects},
\arxivref{2309.06314} (2023).

\bibitem{HN25}
Y.~Hu and P.~D.~Nelson,
\emph{The subconvexity bound for standard $L$-function in level aspect},
\arxivref{2503.12310} (2025).

\bibitem{HLX}
B.~Huang, S.~Liu and Z.~Xu,
\emph{Mollification and non-vanishing of automorphic $L$-functions on $\GL(3)$},
Israel J. Math. \textbf{227} (2018), 597--622.

\bibitem{Hum}
P.~Humphries,
\emph{Archimedean newform theory for $\GL_n$},
J. Inst. Math. Jussieu \textbf{24} (2025), 41--116.

\bibitem{HT}
P.~Humphries and J.~Thorner,
\emph{Zeros of Rankin--Selberg $L$-functions in families},
Compositio Math. \textbf{160} (2024), 1041--1072.

\bibitem{IS}
H.~Iwaniec and P.~Sarnak,
\emph{The non-vanishing of central values of automorphic $L$-functions and Landau--Siegel zeros},
Israel J. Math. \textbf{120} (2000), 155--177.

\bibitem{Jan}
S.~Jana, \emph{Applications of analytic newvectors for $\GL(n)$},
Math. Ann. \textbf{380} (2021), nos.~3--4, 915--952.

\bibitem{JN}
S.~Jana and R.~Nunes,
\emph{Spectral reciprocity for $\GL(n)$ and simultaneous non-vanishing of central $L$-values},
Amer. J. Math. \textbf{148} (2026), no.~1, 247--311.

\bibitem{JL}
D.~Jiang and B.~Liu,
\emph{On Fourier coefficients of automorphic forms of $\GL(n)$},
Int. Math. Res. Not. IMRN \textbf{2013} (2013), no.~17, 4029--4071.

\bibitem{LM}
E.~Lapid and Z.~Mao,
\emph{A conjecture on Whittaker--Fourier coefficients of cusp forms},
J. Number Theory \textbf{146} (2015), 448--505.

\bibitem{LRS}
W.~Luo, Z.~Rudnick and P.~Sarnak,
\emph{On the generalized Ramanujan conjecture for $\GL(n)$},
Automorphic Forms, Automorphic Representations, and Arithmetic (Fort Worth, TX, 1996),
Proc. Sympos. Pure Math., vol.~66, Part~2, Amer. Math. Soc., Providence, RI, 1999, pp.~301--310.

\bibitem{MV}
P.~Michel and J.~VanderKam,
\emph{Non-vanishing of high derivatives of Dirichlet $L$-functions at the central point},
J. Number Theory \textbf{81} (2000), 130--148.

\bibitem{Miy}
M.~Miyauchi,
\emph{Whittaker functions associated to newforms for $\GL(n)$ over $p$-adic fields},
J. Math. Soc. Japan \textbf{66} (2014), 17--24.

\bibitem{MW}
C.~M{\oe}glin and J.-L.~Waldspurger,
\emph{Spectral Decomposition and Eisenstein Series: A Paraphrase of the Scriptures},
Cambridge Tracts in Math., vol.~113, Cambridge University Press, Cambridge, 1995.

\bibitem{OAI}
OpenAI, \emph{The grand Riemann hypothesis and the generalized Ramanujan conjecture},
The arithmetic tensor curve, Paper~VII, preprint, December 30, 2026,
\url{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/VII/README.md}.

\bibitem{Ree}
M.~Reeder, \emph{Old forms on $\GL_n$},
Amer. J. Math. \textbf{113} (1991), 911--930.

\bibitem{ST}
S.~W.~Shin and N.~Templier,
\emph{Sato--Tate theorem for families and low-lying zeros of automorphic $L$-functions},
Invent. Math. \textbf{203} (2016), 1--177.

\bibitem{Tsu}
M.~Tsuzuki,
\emph{Hecke--Maass cusp forms on $\PGL_n$ of large levels with non-vanishing $L$-values},
J. Funct. Anal. \textbf{281} (2021), no.~10, Paper No.~109215.

\bibitem{Wal}
J.-L.~Waldspurger,
\emph{La formule de Plancherel pour les groupes $p$-adiques. D'apr\`es Harish-Chandra},
J. Inst. Math. Jussieu \textbf{2} (2003), 235--333.

\bibitem{Wall}
N.~R.~Wallach,
\emph{The spherical Whittaker Plancherel theorem and the quantum non-periodic Toda lattice},
J. Lie Theory \textbf{36} (2026), 307--338.

\bibitem{WW}
H.~Wang and S.~Wang,
\emph{Non-vanishing of central $\GL_3$ $L$-values in the level aspect},
\arxivref{2611.17891} (2026).

\bibitem{WXW}
H.~Wang and X.~Wang,
\emph{Non-vanishing of Maass form $L$-functions of cubic level at the central point},
Forum Math. \textbf{37} (2025), no.~6, 1809--1833.

\bibitem{Yang26}
L.~Yang,
\emph{A non-split Motohashi formula for toric periods over number fields},
\arxivref{2610.22728} (2026).

\end{thebibliography}
\end{document}